\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Kefeng Liu and Hao Xu},
  pdftitle={Uniform positive pinching and the finiteness question of Kapovitch, Petrunin and Tuschmann},
  bookmarksnumbered=true,bookmarksdepth=2}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Uniform positive pinching and the finiteness question\\
of Kapovitch--Petrunin--Tuschmann}
\author{Kefeng Liu \and Hao Xu}
\date{}

\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
We construct infinitely many pairwise nonhomeomorphic closed simply
connected nine-manifolds of one homotopy type with smooth metrics satisfying
$\delta\leq\sec\leq1$ for a single $\delta>0$. This gives a negative
answer to the finiteness question of Kapovitch, Petrunin and Tuschmann
with a strictly positive lower curvature bound. We first construct a
positively curved metric on a circle bundle over
$\mathbb{CP}^2\times\mathbb{CP}^2$ that is invariant under a second
circle. Varying the quotient circle in a fixed metric on
$S^5\times S^5$ preserves uniform positive pinching while the first
Pontryagin class distinguishes the quotients.
\end{abstract}

\vspace*{-0.65\baselineskip}
\begingroup
\linespread{0.76}\selectfont
\tableofcontents
\endgroup
\vspace*{-0.55\baselineskip}

\section{Introduction}\label{sec:1}

Kapovitch, Petrunin and Tuschmann~\cite[Question~1.1]{KPT} ask whether,
for fixed $n\in\mathbb N$, $D>0$ and $c,C\in\mathbb R$, there are only
finitely many diffeomorphism types among pairwise homotopy equivalent
closed Riemannian $n$-manifolds satisfying
\[
                  c\leq\sec\leq C,\qquad \operatorname{diam}\leq D.
\]
We give a negative answer in dimension nine for a choice of bounds
with $c>0$. Throughout, $\sec$ denotes sectional curvature.

\subsection{The manifolds and the main result}\label{sub:statements}

Let $L_1,L_2$ be the pullbacks of the tautological complex line bundles
from the two factors of $B=\mathbb{CP}^2\times\mathbb{CP}^2$. Denote the
unit circle bundle of $L_1^{\otimes a}\otimes L_2^{\otimes b}$ by $X_{a,b}$.
We write $p^a q^b$ for the corresponding tensor of unit vectors.
For coprime positive integers $a,b$ there is a natural presentation
\[
 X_{a,b}=(S^5\times S^5)/\{(z^b,z^{-a}): |z|=1\}.
\]
Indeed, the map $(p,q)\mapsto p^a q^b$ is onto and its fibers are the
orbits of the kernel of $(z,w)\mapsto z^a w^b$ on the two-torus.
Coprimality makes this kernel the connected circle displayed above.

For a positive integer $r$ define the weights
\begin{equation}\label{eq:1}
 \begin{gathered}
  d=(2,5,-7),\qquad r\equiv 1\pmod {210},\\
  \alpha_i=2r+6d_i,\qquad \beta_i=-r+6d_i\qquad (1\leq i\leq3).
 \end{gathered}
\end{equation}
Let $M_r$ be the quotient of $P=S^5\times S^5\subset
\mathbb C^3\times\mathbb C^3$ by
\[
 z\cdot(p,q)=\big((z^{\alpha_i}p_i)_{i=1}^3,
                    (z^{\beta_i}q_i)_{i=1}^3\big),\qquad |z|=1 .
\]

\begin{theorem}\label{main}
There are constants $\delta>0$ and $r_0>0$ such that, for every
$r>r_0$ satisfying \eqref{eq:1}, the action is free and $M_r$ is a
closed simply connected nine-manifold admitting a smooth metric $g_r$ with
\[
  \delta\leq\sec_{g_r}\leq1,\qquad
  \operatorname{diam}(M_r,g_r)\leq\pi/\sqrt{\delta}.
\]
All these manifolds are homotopy equivalent to $X_{1,2}$ and are
pairwise nonhomeomorphic. For either generator $u$ of $H^2(M_r;\mathbb Z)$
one has
\[
 H^4(M_r;\mathbb Z)=\mathbb Zu^2,\qquad
                  p_1(TM_r)=(15r^2+5616)u^2.
\]
\end{theorem}

Proposition~\ref{prop:numerical} in Section~\ref{sec:effective} gives
the explicit choices $\delta=10^{-10^{14}}$ and $r_0=10^{10^{14}}$.
In particular, one can fix all four data
$(n,c,C,D)=(9,\delta,1,\pi/\sqrt\delta)$ and a single homotopy type.
The same bounds apply to each sufficiently large term of the progression. The proof of the
explicit homotopy type uses Shen and Su~\cite[Theorem~1.8]{ShenSu}.
We also give a separate proof of finiteness of the homotopy types, so
that the negative answer itself is independent of this classification.
An explicit subsequence is diffeomorphic to circle bundles from
our earlier work on Yau's question~\cite{LXFin}.

The geometric part of the proof concerns a single manifold. Put
\[
   M=X_{1,2}=P/K,\qquad K=\{(z^2,z^{-1}):|z|=1\}.
\]
The circle
\begin{equation}\label{eq:2}
 H=\{\operatorname{diag}(z^2,z^5,z^{-7}):|z|=1\}
                                  \subset\mathrm{SU}(3)
\end{equation}
acts simultaneously on $p,q$ and therefore acts on $M$.

\begin{theorem}\label{invariant}
The manifold $X_{1,2}$ admits a smooth $H$-invariant Riemannian metric
$g$ of strictly positive sectional curvature.
\end{theorem}

Write $m_g$ and $M_g$ for the least and greatest sectional curvatures
of this metric. We may take $\delta=m_g/(4M_g)$ in Theorem~\ref{main}.
The key point is that the infinitesimal generator in \eqref{eq:1},
divided by $r$, tends to the generator of $K$. Invariance under $H$
allows us to vary the quotient direction while keeping the metric
on $P$ fixed. The resulting bound is independent of $r$.
Section~\ref{sec:effective} estimates $m_g$, $M_g$ and the change
of the quotient curvature with the slope.

The circle $H$ has finite stabilizers on $M$, as shown in
Section~\ref{sub:2.1}. The tensor circle, which
rotates $pq^2$ over a fixed point of $B$, plays a different role in the
construction. Several of our perturbations depend on its angular variable.

\subsection{Finiteness and collapse}\label{sub:history}

In 1959 Klingenberg~\cite{Kli} obtained an injectivity radius estimate
for even-dimensional orientable manifolds with positive sectional
curvature. For a closed simply connected even-dimensional manifold
with $0<c\leq\sec\leq C$ the estimate gives
$\operatorname{inj}\geq\pi/\sqrt C$. Together with volume comparison
on a ball and Cheeger's finiteness theorem~\cite{Cheeger}, this gives
diffeomorphism finiteness under the bounds in Question~1.1 in this case.
More generally Cheeger's theorem applies in any dimension if the
two-sided curvature and upper diameter bounds are supplemented by
a positive lower volume bound. Thus the volumes of any sequence of
pairwise nondiffeomorphic examples with the prescribed bounds must
tend to zero.

The seven-dimensional homogeneous spaces of Aloff and
Wallach~\cite{AW} illustrate how a sequence can collapse under
uniform positive pinching. They are quotients of $\mathrm{SU}(3)$ by
circles with weights $(k,l,-k-l)$. The order of the fourth integral
cohomology group is $k^2+kl+l^2$. When primitive directions approach a
suitable limiting direction, one can retain a common pinching estimate
while this order tends to infinity. See Huang~\cite{Huang} and
Petrunin, Rong and Tuschmann~\cite[\S2.8]{PRT}. In this example the
fourth cohomology group already detects a change in homotopy type.
In Theorem~\ref{main} the fourth cohomology group is always infinite
cyclic. Its distinguished element $p_1$ can vary even when the
homotopy type stays fixed.

Yau~\cite[Problem~11]{Yau} asked in 1993 whether only finitely many
diffeomorphism types of closed positively curved manifolds can be
homotopy equivalent to a given positively curved manifold. This
formulation allows the pinching constant to depend on the manifold.
In 1999 Fang and Rong~\cite{FR} and Petrunin and Tuschmann~\cite{PT}
proved important noncollapse and finiteness results under hypotheses
on the second homotopy group. In particular, for fixed dimension and
positive pinching, closed simply connected manifolds with finite
second homotopy group satisfy a uniform lower injectivity radius
estimate~\cite[Theorems~0.3 and~0.4]{PT}. Here $\pi_2(M_r)\cong\mathbb Z$.

The distinction between pointwise and uniform bounds is also visible
in nonnegative curvature. The metrics of Grove and Ziller~\cite{GZ}
on sphere bundles over $S^4$ give families of nonnegatively curved
manifolds with infinitely many homeomorphism types and only finitely many homotopy types.
For $S^3$-bundles one takes the Euler class to be zero. In fiber
dimension at least three the total spaces are $2$-connected. Thus the finiteness theorem
of Petrunin and Tuschmann precludes simultaneous upper curvature
and diameter bounds on such a family of distinct homeomorphism types.
See the discussion in~\cite[\S1]{KPT}.

In 2005 Kapovitch, Petrunin and Tuschmann separated these issues in
Questions~1.1 and~1.3 of~\cite{KPT}. Their Proposition~1.2 gives
counterexamples to Question~1.1 with $|\sec|\leq1$ and bounded diameter
in every dimension at least seven. Their Theorem~A gives, in every
dimension at least ten, homotopy equivalent, pairwise nonhomeomorphic
closed simply connected manifolds with $0\leq\sec\leq1$, positive Ricci
curvature and uniformly bounded diameter. This answers their
Question~1.3 on nonnegative pinching. A strictly positive lower bound
in Question~1.1 changes the problem. Even a sequence with
$0<\sec\leq1$ and bounded diameter may have $\inf\sec$ tending to zero.

Ottenburger's work on circle bundles over $S^2\times S^2$ produced
five-dimensional examples of simple and tangential homotopy equivalence
with distinct homeomorphism types~\cite{OttTop}. In~\cite[Corollary~1.2
and Theorem~1.3]{Ott} he reports positively curved metrics in this
family with a fixed nontrivial finite cyclic fundamental group, a
uniform upper curvature bound and a uniform diameter bound. The
estimates there allow the lower curvature bound to tend to zero.
His subsequent paper~\cite{OttAct} discusses a conflict between the
positivity assertion for certain equivariant deformations and a theorem
of Fang and Rong~\cite{FR5} about finite fundamental groups in dimension
five. Our proof uses neither of these assertions about five-manifolds.
For simply connected manifolds our earlier construction~\cite{LXFin}
gives positive sectional curvature on the bundles
$X_{\ell+3,4\ell-3}$ for $\ell\geq2$ and $\gcd(\ell+3,15)=1$.
The parameters in that construction depend on $\ell$. Section~\ref{sub:2.3}
will furnish a common pinching bound on a specific infinite subsequence.

\subsection{The role of the circle action}\label{sub:role}

Klingenberg and Sakai~\cite{KS86} asked whether, on a \emph{fixed}
closed simply connected manifold $N$, metrics with
$\delta\leq\sec\leq1$ have injectivity radius bounded below by a
positive number depending only on $N$ and $\delta$. The work of
Petrunin, Rong and Tuschmann~\cite{PRT} clarified the constraints on
collapse under these bounds. More recently, Alattar, Corro and
Harvey~\cite{ACH} and Ge, Jiang, Qian and Tuschmann~\cite{GJQT}
constructed sequences on $S^2\times S^3$ with uniform positive
pinching and injectivity radius tending to zero. The former construction
starts with the metric of Jiang~\cite{Jiang} and uses its free
$\mathrm{Sp}(1)$ action. The latter uses a second variation calculation
for circle bundles, building on Fang and Wu~\cite{FW}.

A useful feature of these constructions is the distinction between
the direction of a circle in a torus and the period of its primitive
generator. The quotient curvature depends continuously on the
direction, whereas the length of a full orbit can grow without bound.
For earlier uses of continuity of horizontal spaces see
Huang~\cite{Huang}, Eschenburg~\cite[Proposition~22]{Esc} and
Kapovitch, Petrunin and Tuschmann~\cite[Lemma~A.2]{KPT}.
In our setting the two circles together act only locally freely.
We give the estimate directly, and verify freeness of each circle
used to take a quotient. In dimension nine we will arrange that the quotient manifolds
change homeomorphism type while their homotopy type stays fixed.

\subsection{Outline of the proof}\label{sub:outline}

Section~\ref{sec:2} deduces Theorem~\ref{main} from
Theorem~\ref{invariant}. Lift a single metric from $M$ to $P$ so that
both $K$ and $H$ act isometrically. The circles of \eqref{eq:1} have
directions approaching that of $K$. O'Neill's formula gives a common
positive lower bound and a common upper bound. Arithmetic of the
weights then yields the topological conclusions.

The starting point for Theorem~\ref{invariant} is the deformation
of the projective square in Liu and Xu~\cite{LXSquare} and its
circle-bundle version in~\cite{LXFin}. This line of work follows
the affirmative answer of Brendle and Hung~\cite{BH} to Hopf's question
on $S^2\times S^2$. Li and Petersen~\cite{LiPetersen} also constructed
positive sectional curvature on $\mathbb{CP}^2\times\mathbb{CP}^2$
by deforming the Fubini--Study product. On $X_{1,2}$ we must control
planes with a vertical component and retain the particular circle
\eqref{eq:2}. Averaging a positively curved metric over that circle
would give no general control of the sign of sectional curvature.

In Section~\ref{sec:3} a submersion from a product of Berger spheres
and $\mathrm{SU}(3)$ gives a nonnegatively curved metric. Its zero
planes are described by two commuting matrices, the moments of the
two projective directions. Their kernels are either distinct or equal.
In each case we estimate the Hessian in all fourteen transverse
directions. The relevant second variation is the one obtained after
minimizing over those directions.

Section~\ref{sec:4} removes the planes with distinct kernels by
two invariant tensors on the regular orbits. Section~\ref{sec:5}
shows that the remaining planes still integrate to parallel flats
when we change the metric on the group. Section~\ref{sec:6} uses two
determinants to vary the metric in the directions normal to the
supporting complex projective line. The resulting minimum is positive
wherever the common moment has nonzero diagonal.

On the zero-diagonal set the motion of the moment reduces to Euler's
equation on a two-sphere. Section~\ref{sec:7} uses three invariant
functions whose averages give polynomials of different degrees along
this motion. Section~\ref{sec:8} realizes the required entries by
smooth tensors across the two singular orbits. The last step in
Section~\ref{sec:9} estimates the effect of the short tensor circle
on the full transverse minimum. This proves Theorem~\ref{invariant}
and completes the argument.

\medskip
\noindent\textbf{Disclosure of AI assistance.}
GPT assisted with the literature search, development of the proof,
symbolic calculations and preparation of the manuscript. The authors take full responsibility for all content of this paper.

\section{From one invariant metric to a family of quotients}\label{sec:2}

\subsection{Uniform curvature bounds for nearby quotient circles}\label{sub:2.1}

\begin{proposition}\label{prop:quotients}
Suppose that Theorem~\ref{invariant} holds. The quotients in~\eqref{eq:1}
are smooth and carry the metrics of Theorem~\ref{main} for every
sufficiently large $r$ in the indicated progression. Their volumes
and injectivity radii tend to zero.
\end{proposition}

\begin{proof}
Write $P=S^5\times S^5$, let $p_K:P\to M$ be the quotient, and denote the
infinitesimal generators of $K,H$ on $P$ by $\xi,\eta$. The circles commute.
Choose the connection form $\omega$ of $p_K$ given by the orthogonal complement
of $\xi$ for the round product metric, normalized by $\omega(\xi)=1$. Both
circles preserve this form. If $g$ is the metric of Theorem~\ref{invariant},
set
\[
                      G=p_K^*g+\omega^2.
\]
This is a fixed smooth metric invariant under both circles. The map to $(M,g)$
is a Riemannian submersion.

For real $s$ sufficiently close to zero define
\[
       U_s=\frac{\xi+s\eta}{|\xi+s\eta|_G},
       \qquad \lambda_s=G(U_s,\cdot).
\]
The denominator is bounded away from zero by compactness. On $G$-orthonormal
pairs $v,w$ perpendicular to $U_s$, consider
\begin{equation}\label{eq:3}
       F(s,v,w)=\sec_G(v,w)+\frac34\,d\lambda_s(v,w)^2.
\end{equation}
For a free circle in this direction,~\eqref{eq:3} is the quotient sectional
curvature. Indeed, for horizontal extensions the vertical component of their
bracket pairs with $U_s$ to give $-d\lambda_s(v,w)$. The vertical part of the
integrability tensor is one half of this
vertical bracket. O'Neill's submersion formula~\cite{ONeill} therefore
gives~\eqref{eq:3}. Even if the direction has nonclosed orbits, the right side
of~\eqref{eq:3} is a smooth function on the indicated set of frames. Only the
unit vertical direction and its spatial derivative enter this formula.

Write $m_g=\min\sec_g>0$ and $M_g=\max\sec_g$ on the compact plane bundle of
the initial quotient. Choose $s_0>0$ so small that $G(U_0,U_s)>0$ for $|s|\le
s_0$. Compare all the curvatures on the same frame bundle using the following
fiberwise isometry $T_s:U_0^\perp\to U_s^\perp$,
\[
 T_s v=v-\frac{G(v,U_s)}{1+G(U_0,U_s)}(U_0+U_s).
\]
Pairing the right side with $U_s$ gives zero. Taking inner products and using
$|U_0+U_s|^2=2(1+G(U_0,U_s))$ shows that it preserves the inner product on
$U_0^\perp$. The two spaces have the same dimension, so this isometry is onto.

The derivative in $s$ of $F(s,T_s v,T_s w)$ has bounded absolute value, with
maximum $L_g$ on $[-s_0,s_0]$ times the compact bundle of orthonormal pairs in
$U_0^\perp$. At $s=0$ the function is exactly the sectional curvature of the
plane projected to $(M,g)$. Thus every sectional curvature of any free quotient
in this range is between $m_g-L_g|s|$ and $M_g+L_g|s|$. In particular, whenever
$|s|\le s_0$ and $L_g|s|\le m_g/2$, we have the common bounds
\[
 c_0=m_g/2,\qquad C_0=2M_g.
\]
Scale every quotient metric by $C_0$. Then one may take
\[
                 \delta=\frac{m_g}{4M_g}>0 .
\]
This choice specifies the common bound in terms of just the initial metric.
Bonnet--Myers gives the diameter bound. For a prescribed lower bound $c>0$,
multiplying all these
normalized metrics by $\delta/c$ gives upper bound $c/\delta$
and diameter bound $\pi/\sqrt c$.

The generator in~\eqref{eq:1} is $r\xi+6\eta$.
Here both original circles are parametrized with period $2\pi$. To check freeness, a prime
common to $\alpha_i,\beta_j$ divides $6(d_i+2d_j)$. The matrix of the nine
numbers $d_i+2d_j$ is
\[
 \begin{pmatrix}6&12&-12\\9&15&-9\\-3&3&-21\end{pmatrix}.
\]
All nine entries are nonzero and the only possible common primes
are $2,3,5,7$. At
$r=1$ the two weight triples are $(14,32,-40)$ and $(11,29,-43)$, and direct comparison shows that every cross-pair is coprime.
The six weights have the same residues modulo each of the four
possible primes whenever $r\equiv1\pmod{210}$. Thus no cross-pair
has a common prime divisor. A stabilizer element $z$ at $(p,q)$
satisfies $z^{\alpha_i}=z^{\beta_j}=1$ for any $i,j$ with
$p_iq_j\ne0$, so $z=1$. Now $s=6/r\to0$. For
example it suffices to take $r>\max\{6/s_0,12L_g/m_g\}$.
Section~\ref{sub:num-quotient} gives $s_0=1/4$ and an upper bound
for $L_g$ in terms of the geometry of $(P,G)$.

\smallskip
\noindent\textbf{Volume and injectivity radius.}
Question~1.1 of~\cite{KPT} imposes no lower bound on volume. In the unscaled
quotient each fiber has length $2\pi r\,|\xi+(6/r)\eta|_G=2\pi r(1+O(1/r))$,
since $|\xi|_G=1$ and the circle acts freely. This estimate is uniform on $P$.
Denote the unscaled quotient
metric by $\bar g_r$. Integrating the orbit length against its volume
form gives $\operatorname{vol}(P,G)$. Dividing by the uniform leading
term in the length yields
\[
  \operatorname{vol}(M_r,\bar g_r)=\frac{\operatorname{vol}(P,G)}{2\pi r}\bigl(1+O(1/r)\bigr).
\]
The common rescaling multiplies all these volumes by $C_0^{9/2}$.

We next exhibit short closed geodesics. The fields $\xi,\eta$ are
everywhere linearly independent. Dependence at a point with $p_i q_j\ne0$ would force
$d_i+2d_j=0$, contradicting the displayed matrix. It follows
that $H$ acts locally freely on $P/K$. Its ineffective kernel
has order three. Indeed, acting trivially on the base forces
$z^{d_i}$ to be independent of $i$, hence $z^3=1$.
Conversely each of these three scalar matrices acts trivially
on the degree-three tensor.

On $M_r$ the projected field $\bar\xi$ is therefore a
nowhere zero Killing field whose time-$2\pi$ flow is the identity and
$\bar\xi=-(6/r)\bar\eta$. Its length is at most $(6/r)\sup_P|\eta|_G$ before
scaling. At a minimum of its length the Killing equation gives
$\nabla_{\bar\xi}\bar\xi=-\tfrac12\operatorname{grad}|\bar\xi|^2=0$, and the
entire orbit is a geodesic by invariance. At a point $x$ on this orbit the exponential map
takes the two distinct vectors $\pi\bar\xi_x$ and $-\pi\bar\xi_x$
to the same point. This holds even when the least period is smaller than
$2\pi$. Hence the injectivity radius is $O(1/r)$, also after the fixed
rescaling. In particular this collapse takes place on the varying manifolds
of Theorem~\ref{main}.
\end{proof}

\subsection{Characteristic classes and homotopy type}\label{sub:2.2}

\begin{proposition}\label{prop:topology}
For positive $r$ in~\eqref{eq:1} the manifolds $M_r$ are closed, simply
connected and pairwise nonhomeomorphic. They have the characteristic
classes of Theorem~\ref{main} and the homotopy type of $X_{1,2}$.
\end{proposition}

\begin{proof}
Each quotient is smooth and closed. The long exact homotopy sequence gives
$\pi_1 M_r=0$, $\pi_2 M_r=\mathbb Z$ and $\pi_j M_r=\pi_j P$ for $j\geq3$. The
classifying map $M_r\to BS^1=\mathbb{CP}^{\infty}$ has homotopy fiber $P$,
which is 4-connected. Let $u_\infty$ denote the first Chern class of the
universal line
for the weight-one character, and let $u$ be its pullback. In the
cohomology spectral sequence of this fibration, the only nonzero
fiber row in degrees zero through four is row zero. No differential
can reach a class of degree at most four in that row. The edge map is
a ring map, giving $H^2(M_r;\mathbb Z)=\mathbb Zu$ and $H^4(M_r;\mathbb Z)=\mathbb Zu^2$.

Let $\mathcal L$ be the associated line for the weight-one
character. Use dual powers for negative exponents. The two radial normal lines
on $P$ and the orbit direction are equivariantly trivial. An invariant
complement of the orbit direction identifies
the remaining tangent summand with the pullback of $TM_r$. Passing to
the quotient therefore gives an isomorphism of real bundles
\[
 TM_r\oplus\underline{\mathbb R}^{\,3}
 \cong
 \bigoplus_{i=1}^3
 \bigl(\mathcal L^{\otimes\alpha_i}\oplus
              \mathcal L^{\otimes\beta_i}\bigr)_{\mathbb R}.
\]
A complex line of first Chern class $m u$ contributes $m^2u^2$ to
$p_1$ and $mu\bmod 2$ to $w_2$. The mixed terms in $r$ cancel in the
sum because $\sum_i d_i=0$. Consequently
\[
 \begin{aligned}
 \Lambda_r&=\sum_i(\alpha_i^2+\beta_i^2)
       =15r^2+72(4+25+49)=15r^2+5616,\\
 p_1(TM_r)&=\Lambda_r u^2,\qquad
 w_2(TM_r)=\Lambda_r u\bmod 2.
 \end{aligned}
\]
In the formula for $w_2$ use $m\equiv m^2\bmod2$. A homeomorphism must preserve
the square of a generator of $H^2$. Novikov's theorem on the topological
invariance of rational Pontryagin classes~\cite{Novikov} now distinguishes all
the homeomorphism types for positive $r$. The same calculation with integral
Pontryagin classes suffices to distinguish diffeomorphism types.

Since $r$ is odd, $15(r^2-1)$ is divisible by $24$. Also $5616=24\cdot234$.
Thus $\Lambda_r\equiv 15\bmod24$, the value for $X_{1,2}$, whose two weight
triples are $(2,2,2)$ and $(-1,-1,-1)$.
Shen and Su~\cite[Theorem~1.8(i)]{ShenSu} prove that two free
diagonal linear circle quotients of $S^5\times S^5$ are homotopy
equivalent if and only if their squared-weight sums agree modulo
$24$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:postnikov}
Among the free diagonal linear circle quotients of $S^5\times S^5$
there are only finitely many homotopy types.
\end{lemma}

\begin{proof}
We adapt the Postnikov argument of~\cite[\S1.1]{LXFin}. Write
$M'$ for any such quotient, with weights $\alpha_i,\beta_j$ in
the two factors. Each cross-pair is coprime, as one sees by looking
at a point with only those two coordinates nonzero. In the fibration $P\to
M'\to BS^1$ the transgression of the two degree-five generators is, up to
signs, $\alpha_1\alpha_2\alpha_3\,u_\infty^3$ and
$\beta_1\beta_2\beta_3\,u_\infty^3$. This follows by the two projections to the
Borel sphere bundles, whose Euler classes are their top Chern classes. The
products are coprime by cross-pair freeness. The only differential into
bidegree $(6,0)$ is
$d_6$ from $(0,5)$ and it is surjective. All other terms of total
degree six vanish already on the second page. Hence $H^6(M';\mathbb Z)=0$.

Let $P_jM'$ denote the $j$th Postnikov section. The map
$M'\to P_jM'$ induces isomorphisms on $\pi_i$ for $i\leq j$, and
the target has zero homotopy groups in higher degrees.
The circle homotopy sequence gives the same homotopy groups as
above for $M'$. In particular $\pi_3=\pi_4=0$ and
$\pi_5\cong\mathbb Z^2$.

The fourth Postnikov section is $K(\mathbb Z,2)$. The fifth section is an
extension by $K(\mathbb Z^2,5)$ classified by a vector in $H^6(K(\mathbb
Z,2);\mathbb Z^2)=\mathbb Z^2$. It is primitive. Indeed $H^6$ of the fifth
section injects into $H^6(M')$ because the homotopy fiber of the section map is
5-connected. The only differential in the fifth-stage fibration that can kill the base
generator in bidegree $(6,0)$ is $d_6$ from
$H^5(K(\mathbb Z^2,5);\mathbb Z)$. Pairing the invariant with
each element of the dual of $\mathbb Z^2$ gives this differential.
Its image is all of $\mathbb Z$, so the greatest common divisor of
the two coordinates is one. The group $\mathrm{GL}(2,\mathbb Z)$
acts transitively on primitive vectors. A change of basis identifies
all such fifth sections.

For degrees six through nine the homotopy groups are fixed finite groups by
Serre's theorem for odd spheres~\cite{Serre}. Each preceding stage has finitely
generated integral homology in every degree, by the finite-type property of the
Eilenberg--Mac Lane spaces involved and the homology spectral sequence. At
stage $j$ the next invariant lies in
$H^{j+1}(P_{j-1}M';\pi_jM')$. For a fixed preceding stage the
universal coefficient theorem makes this a finite group, since
the homology groups are finitely generated and the coefficients
are finite. Induction gives only finitely many possibilities.

It remains to show that two of the manifolds with equivalent ninth sections are homotopy
equivalent. Compose the section map of the first with the equivalence and lift
to the second manifold. The fiber of the second section map is 9-connected and
the domain has a nine-dimensional CW structure. All obstructions
to the lift therefore vanish. Here, as usual, the section map can
be replaced by a fibration. The lift induces isomorphisms on homotopy groups through degree
nine, since the maps to the two ninth sections do. Relative Hurewicz gives homology
isomorphisms below degree nine and a surjection in degree nine. Both manifolds are closed, connected and orientable by simple
connectivity. The surjection in degree nine is therefore a surjective
endomorphism of $\mathbb Z$, hence an isomorphism. Homological Whitehead finishes the argument.
\end{proof}

By Lemma~\ref{lem:postnikov} an infinite subsequence of
\eqref{eq:1} has one homotopy type. This suffices to answer
\cite[Question~1.1]{KPT} even without the classification theorem.

\subsection{An explicit subsequence of the earlier circle bundles}\label{sub:2.3}

We now relate our sequence to the nine-manifolds
of~\cite[Theorem~1.1]{LXFin}. Their squared-weight sums are
$3((\ell+3)^2+(4\ell-3)^2)$. To match these to $\Lambda_r$,
complete the square by putting $v=17\ell-9$. The equation becomes
$v^2-85r^2=31599$, with initial solution $(v,r)=(178,1)$. Define
\begin{equation}\label{eq:4}
 \begin{gathered}
 v_j+r_j\sqrt{85}=(178+\sqrt{85})(285769+30996\sqrt{85})^{10j},\\
 \ell_j=(v_j+9)/17,\qquad j=0,1,2,\ldots .
 \end{gathered}
\end{equation}
\begin{corollary}\label{cor:pell}
For every $j\geq0$ one has $\ell_j\equiv11\pmod{60}$ and
$r_j\equiv1\pmod{210}$. For all sufficiently large $j$ the bundles
$X_{\ell_j+3,4\ell_j-3}$ admit the common bounds of Theorem~\ref{main}.
\end{corollary}

\begin{proof}
The equality $285769^2-85\cdot30996^2=1$ gives a unit of norm one. For the congruence, use
$(a,b)(c,d)=(ac+85bd,ad+bc)$ on coefficient pairs.
The unit is $(169,2436)$ modulo $7140$. Its square, fourth power
and eighth power are respectively $(1,2268)$, $(1,4536)$ and
$(1,1932)$ modulo $7140$. The tenth power is therefore $(1,4200)$.
Since $85\cdot4200$ is divisible by $7140$, induction gives
\[
  (v_j,r_j)\equiv (178,1+178\cdot4200j)\pmod{7140}.
\]
In particular $v_j\equiv178\pmod{1020}$ and $r_j\equiv1\pmod{210}$.
Thus $\ell_j\equiv11\bmod60$, and $\gcd(\ell_j+3,15)=1$. Both $v_j$ and $r_j$ tend to infinity, since multiplication by the
tenth power of the unit increases each positive coefficient by at
least the factor $285769^{10}$. Taking norms yields
\[
 \begin{aligned}
 v_j^2-85r_j^2&=31599,\\
 17\big((\ell_j+3)^2+(4\ell_j-3)^2\big)
       &=v_j^2+225=85r_j^2+31824.
 \end{aligned}
\]
The repeated-weight presentation of $X_{a,b}$ has weights $(b,b,b)$ and
$(-a,-a,-a)$ when $a,b$ are coprime, by the kernel of $(z,w)\mapsto z^a w^b$.
Its squared-weight sum for $a=\ell_j+3,\ b=4\ell_j-3$ is therefore
$15r_j^2+5616$. This integer is odd, so the formula for $w_2$ shows that
both quotients are non-spin. For such quotients,
Shen and Su~\cite[Theorem~1.8(ii)]{ShenSu} identify equality of the
squared-weight sums with diffeomorphism. We obtain
\begin{equation}\label{eq:5}
                    M_{r_j}\cong_{\mathrm{diff}}
                    X_{\ell_j+3,\,4\ell_j-3}.
\end{equation}
Pulling back the quotient metrics along the inverse
diffeomorphisms in~\eqref{eq:5} proves the uniform bounds for
all sufficiently large
$j$ in~\eqref{eq:4}. This assertion concerns new metrics on these bundles. It
requires no uniform lower bound on the original family of perturbations
in~\cite{LXFin}.
\end{proof}

Propositions~\ref{prop:quotients} and~\ref{prop:topology}
give Theorem~\ref{main} once Theorem~\ref{invariant} has been proved.
The remaining sections establish this geometric assertion.

\section{The reference metric and its zero planes}\label{sec:3}

\subsection{Submersions and the metric operator}\label{sub:3.1}

We specialize the construction of~\cite[\S\S2--3]{LXFin} to
$(a,b)=(1,2)$ and the group $\mathrm{SU}(3)$. All inner products of
tangent vectors are real. A star on a complex matrix denotes the
conjugate transpose. On the two unit spheres use $\alpha_p=-i p^*dp,\,
\alpha_q=-i q^*dq$. The form $\theta=\alpha_p+2\alpha_q$ descends through $K$
because it is invariant and has value $2-2=0$ on the generator of $K$. It takes
value one on the vector $V_\phi$ rotating the tensor $p q^2$ at unit speed. Let
\[
 g_\tau=\pi^*g_B+\tau\theta^2,\qquad 0<5\tau<1,
 \qquad B=\mathbb{CP}^2\times\mathbb{CP}^2 ,
\]
where $\pi:M\to B$ is projection and both Fubini--Study metrics have
holomorphic sectional curvature four. The horizontal tangent at $[p]$ is
$p^\perp\subset\mathbb C^3$, with real inner product $\operatorname{Re}(x^*y)$.
Write a tangent vector as $(x,y,z)$, where $x\in p^\perp$, $y\in q^\perp$, and
the
\emph{vertical momentum} is $z=\tau\theta(\cdot)$. Thus the squared norm
is $|x|^2+|y|^2+z^2/\tau$.

The metric $g_\tau$ is the quotient by $K$ of two Berger spheres with Hopf
coefficient $5\tau$. Indeed, the minimum of $5\tau(v_1^2+v_2^2)$ under
$v_1+2v_2=h$ is $\tau h^2$, attained at $(h/5,2h/5)$. A Berger sphere with coefficient $0<b_0<1$ is the quotient of a round sphere and a circle of
coefficient $b_0/(1-b_0)$ by multiplication. Indeed, for a requested Hopf speed
$h$, minimizing
$v^2+b_0(h-v)^2/(1-b_0)$ gives $v=b_0h$ on the round factor and
the minimum $b_0h^2$. The horizontal component orthogonal to the
Hopf direction is unchanged. This gives positive sectional curvature on each
Berger sphere by O'Neill, since horizontal projection to the round factor is
injective. In the combined lift the two round components are
\begin{equation}\label{eq:6}
                          x+izp,\qquad y+2izq .
\end{equation}

Use $\langle A,B'\rangle=-\operatorname{tr}(AB')/2$ on $\mathfrak{su}(3)$. For
the simultaneous action on the two factors,
let $\rho:\mathfrak{su}(3)\to T_m M$ be the infinitesimal action at
$m\in M$, and let $\mu$ denote its adjoint for $g_\tau$.
We call $\mu$ the moment map on tangent vectors. If $L_0$ means the traceless part of $L$, then
\[
 \mu(x,y,z)=\mu_p x+\mu_q y+
                 \big(2iz(pp^*+2qq^*)\big)_0,\qquad
 \mu_p x=xp^*-px^*.
\]
Pairing the right side with a traceless skew-Hermitian $A$ gives exactly
$g_\tau((x,y,z),\rho A)$. For instance,
$-\operatorname{tr}((xp^*-px^*)A)/2=\operatorname{Re}(x^*Ap)$,
while the last summand pairs to $-iz(p^*Ap+2q^*Aq)$.
On a single factor $|\mu_p x|=|x|$.

For a positive self-adjoint $E$ on $\mathfrak{su}(3)$ use the operator and metric
\begin{equation}\label{eq:7}
 C_E=I+\rho E\mu,\qquad
 g_{\tau,E}(C_EU,V)=g_\tau(U,V).
\end{equation}
We call $U$ the source of $C_EU$. The operator is positive self-adjoint for
$g_\tau$. To verify the quotient description, take the map
$(v,O)\mapsto O^{-1}v$ from the $g_\tau$-product with $\mathrm{SU}(3)$ carrying
the left-invariant metric with inner product
$\langle E^{-1}\cdot,\cdot\rangle$ at the identity.
The fibers are the orbits of the free isometric action
$A\cdot(v,O)=(Av,AO)$ of $\mathrm{SU}(3)$. At $O=I$ the lift $(U,-E\mu U)$ is
perpendicular to every $(\rho A,A)$, and maps to $C_EU$. Its pairing with the
analogous lift for $V$ is $g_\tau(U,C_EV)$. This proves~\eqref{eq:7}. For $E=I$
all factors in the submersion description are nonnegatively curved.

The corresponding base operator $C_E^B$ uses the two projective moments only.
For the original $\theta$-horizontal lift $H_0$, the new horizontal lift is
\begin{equation}\label{eq:8}
                  C_E H_0 (C_E^B)^{-1}.
\end{equation}
Indeed, pairing in~\eqref{eq:7} with a vertical field gives zero on such
columns and projection gives the requested base vector. This lift is
independent of $\tau$, since $H_0$ has zero momentum. It is invariant under
phase rotation. We call a symmetric two-tensor \emph{horizontal} if it
annihilates the vertical direction in either argument. Its coefficients
may depend on the tensor phase.

We transport any tensor $B_1$ specified at $E=I$ by the rule
\begin{equation}\label{eq:9}
       B_1^E(C_EU,C_EV)=B_1(C_IU,C_IV).
\end{equation}
In particular, its entries on fixed source columns do not vary with $E$. If $E$
commutes with $\operatorname{Ad}H$, transport preserves $H$-invariance.
Whenever we require a perturbing tensor to annihilate the vertical line, we
impose this at $E=I$. Transport need not preserve that line. In
Section~\ref{sub:9.1} we use horizontality only at $E=I$.
For fixed $\tau>0$,~\eqref{eq:9} is smooth in the tensor and in $E$, since
$C_E$ is everywhere invertible.

\subsection{All zero planes}\label{sub:3.2}

A flag means a point and a real two-plane in its tangent space. We can label
the latter by its source via $C_E$. The term \emph{zero flag} refers to a plane
of zero
sectional curvature with its base point.

\begin{lemma}\label{lem:zeros}
At $E=I$, a flag has zero curvature if and only if it has a
basis of sources of the form
\begin{equation}\label{eq:10}
 \begin{gathered}
 U=(x,0,0),\qquad V=(0,y,0),\qquad |x|=|y|=1,\\
 A=\mu_p x,\qquad B'=\mu_q y,\qquad [A,B']=0.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
All numerator contributions from the factors and from
the submersion tensor are nonnegative. If their sum vanishes,
the two projections of a horizontal lift to the two Berger spheres must have
rank at most one, since each sphere has positive curvature. The projection of
the lifted plane to the Berger product has rank two because $C_I$ is invertible
and the first component of the lift is its source. Hence the two projections
have combined rank two, so a basis can be taken with one column in each factor.
Perpendicularity to the generator $(2ip,-iq)$ makes each such column
Hopf-horizontal. The group numerator is $|[A,B']|^2/4$.

Conversely, at a split commuting pair the surface
\[
 (s,t)\longmapsto
 \left(e^{sA}p,\ e^{tB'}q,\ \exp(-sA-tB')\right)
\]
in the Berger product times $\mathrm{SU}(3)$ is horizontal for the combined
quotient. The sphere curves are horizontal great circles and the two moments
are constant. Commutation gives the required cancelling group momentum. Every
affine line in this surface is a geodesic of the total space. Its projection
has independent columns by~\eqref{eq:7}, and is a totally geodesic flat with
parallel columns, as follows. The vanishing of the covariant derivative
of each constant combination along itself makes the symmetric part
of the matrix of covariant derivatives zero. The two coordinate
fields commute, so torsion freeness makes its skew part zero as well.
Thus both columns are parallel along the surface.
\end{proof}

\smallskip
\noindent\textbf{The two families.} Put $c=|p^*q|^2$. For a single unit tangent $x$ we have
$Ap=x$, $Ax=-p$, and $A$ vanishes on the orthogonal complex
line. Its eigenvalues are $i,-i,0$, with unit eigenvectors for the
first two eigenvalues given by $(p-ix)/\sqrt2,(p+ix)/\sqrt2$. Conversely the two nonzero
lines and a vector $p$ having components of equal modulus on them and no kernel
component recover the tangent $Ap$. The possible lines $[p]$ form a circle. Commuting moments have simultaneous eigenlines. There are just two
possibilities.

\begin{itemize}
\item In $\mathcal C$ their kernels agree. Choose the signs so that $B'=A$. Both signs may then
be reversed together. Both points lie on the same projective geodesic.

\item In $\mathcal D$ the kernels differ. Choose both signs to give eigenvalue $i$ on the shared nonzero line. In a unitary frame the data are
\begin{equation}\label{eq:11}
 \begin{array}{ll}
 A_1=i\operatorname{diag}(1,-1,0),&
 p_*=(e_1+e_2)/\sqrt2,\\
 A_2=i\operatorname{diag}(1,0,-1),&
 q_*=(e_1+e_3)/\sqrt2.
 \end{array}
\end{equation}
  Relative phases of the frame give the two projective positions. In particular $c=|p^*q|^2=1/4$.
\end{itemize}

A \emph{mark} specifies the data at a zero flag,
including these choices of directions. We speak of a common mark
in $\mathcal C$ and a distinct mark in $\mathcal D$. Both families are disjoint
compact smooth embedded submanifolds of the flag space, of dimension $6+2+1=9$.
There are six parameters for the ordered eigenlines, two for the
positions and one for the tensor phase. To see smoothness and the inverse
descriptions, the spectral projections are polynomials in the moment matrices,
and the two source lines are recovered by rank-one projections of the split
plane. Unit representatives are smooth locally up to signs. The simultaneous
reversal on $\mathcal C$ is free on the signed marks. This description stays
regular also when the two projective points coincide or are orthogonal.

\subsection{Transverse Hessian and minimization}\label{sub:3.3}

Write the unnormalized curvature as
\[
             N_g(X,Y)=g(R(X,Y)Y,X),\qquad
             R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}.
\]
Local bases may be chosen smoothly. The squared area of an ordered basis $X,Y$ is
$g(X,X)g(Y,Y)-g(X,Y)^2$. It is positive throughout each basis
chart. Hence the numerator and sectional curvature have the same
sign there.

Near~\eqref{eq:10} take columns $U=(x,v,z_1),\ V=(u,y,z_2)$ with $|x|=|y|=1,\,
u\perp_{\mathbb R}x,\ v\perp_{\mathbb R}y$. Infinitesimal changes of basis at a
split plane change the two norms and two orthogonality conditions
independently. Thus these normalizations are valid by the implicit function
theorem. Relative to the eigenlines of $\mu_p x$, let the eigenlines of $\mu_q
y$ near the marked order be rotated by $\exp L$, where $L$ is skew-Hermitian
with zero diagonal. Here the ordered eigenlines form the flag manifold
$\mathrm{SU}(3)/T^2$. The exponential from the six-dimensional
space of off-diagonal skew-Hermitian matrices is a local coordinate
map at the identity coset. We keep the two projective positions
and the tensor phase as separate coordinates on the zero family. Transverse
coordinates can be taken to be
\[
                    (u,v,z_1,z_2,L)\in\mathbb R^{14}.
\]
Indeed the full flag space has dimension $9+2(9-2)=23$. These coordinates are
used locally, with finitely many charts by compactness.

\begin{lemma}\label{lem:hessian}
For the source columns just chosen, the quadratic Taylor term $Q_0$
of the curvature numerator of $g_{\tau,I}$ in the transverse
coordinates is positive definite at every zero flag. It admits a
common positive lower bound times the Euclidean squared norm of these
coordinates for $0<\tau<1/5$.
\end{lemma}

\begin{proof}
By~\eqref{eq:6}, the first variations of the round exterior products are
$x\wedge(u+iz_2p)$ and $(v+2iz_1q)\wedge y$.
The squared norm of each wedge gives the quadratic term of the corresponding round curvature numerator. All the other submersion contributions are nonnegative
squares that vanish at the center. Keeping also the group term in
O'Neill's formula gives
\begin{equation}\label{eq:12}
 Q_0\ \geq\ |u|^2+|v|^2+z_2^2+4z_1^2+
                         \tfrac14 |d[\mu U,\mu V]|^2.
\end{equation}
With $u=v=0$ and $z_1=z_2=0$ the last differential is $[A,[L,B']]$. On each
off-diagonal entry both eigenvalue differences have absolute value at least
one. The other summands in the differential are uniformly bounded linear maps
in the first four variables, since the moment uses $z$ without a negative power
of $\tau$. More explicitly, with $m'=(u,v,z_1,z_2)$ one has $|L|\le |d[\mu
U,\mu V]|+C|m'|$ in the off-diagonal matrix norm, with $C$ independent of the
mark and $\tau$. Squaring and using~\eqref{eq:12} shows $Q_0\ge
c_1(|m'|^2+|L|^2)$ for a single $c_1>0$ as $\tau\downarrow0$. The same
conclusion holds on $0<\tau<1/5$ since none of
these estimates deteriorates as $\tau$ increases. A fixed invertible
change of the central basis multiplies the quadratic term by the
square of its determinant.
\end{proof}

\smallskip
\noindent\textbf{Minimizing a variation.} Fix $\tau$ for the moment. In a coordinate disk normal
to the zero family, write $Q_0$ also for the symmetric matrix of its
quadratic term. A transverse complement need not be orthogonal. If an additive
variation by $sH_1+s^2K_1$ has zero linear term along a family of critical zero
planes, the degree-two expansion in a transverse disk with coordinate $\zeta$
has the form
\[
       \zeta^t Q_0\zeta+2s b^t\zeta+s^2 c_2.
\]
The implicit function theorem gives a unique nearby minimum on a sufficiently
small disk, at $-sQ_0^{-1}b+O(s^2)$. Its coefficient of $s^2$ is
\begin{equation}\label{eq:13}
                         c_2-b^tQ_0^{-1}b .
\end{equation}
Indeed, differentiation of the critical point equation gives
$2Q_0\zeta'(0)+2b=0$. Substitution into the quadratic expression
gives~\eqref{eq:13}. Differentiating the vanishing background differential
along the zero family shows that the Hessian annihilates its tangent
space. The derivative of the first variation also annihilates that
space, since the first variation is zero everywhere on the family. Thus the
coefficient is intrinsic to the chosen central basis and independent of the
transverse complement. A change of the local extension of that basis multiplies
by a smooth factor equal to one at the center. This leaves~\eqref{eq:13}
unchanged. For example, adding a tangent vector to a transverse vector changes
neither the quadratic form nor the mixed derivative. The coefficient is smooth
in the mark. Uniform Taylor estimates at fixed parameters follow by finite
coverings and strict convexity on small disks. In particular a calculation at
regular pairs of points, where the plane fiber is transverse to $\mathcal C$,
can be continued to endpoint marks \emph{after} minimization.

\smallskip
\noindent\textbf{First variation on a flat.}
For a family of parallel totally geodesic flats, write $Z_1,Z_2$ for the
commuting derivatives along their two columns. Put $h_{ij}=H_1(X_i,X_j)$ on
these flats. The linear numerator variation is
\begin{equation}\label{eq:14}
              \mathcal G_{Z_1,Z_2}h
       =Z_1Z_2h_{12}-\tfrac12Z_1^2h_{22}-\tfrac12Z_2^2h_{11}.
\end{equation}
In the two flat coordinates this is obtained by differentiating the intrinsic
curvature formula. Indeed the background induced metric is constant, so all
products of the intrinsic Christoffel symbols have order at least two in the
perturbation. More explicitly, the lowered Christoffel variation in commuting
coordinates is
$\dot\Gamma_{ij,k}=(Z_i h_{jk}+Z_j h_{ik}-Z_k h_{ij})/2$.
The difference $Z_1\dot\Gamma_{22,1}-Z_2\dot\Gamma_{12,1}$
gives exactly~\eqref{eq:14}. The Gauss equation has no extra linear term since
the initial second fundamental form is zero. Thus $K_1$ contributes
to~\eqref{eq:13} only by~\eqref{eq:14} applied to its entries.

\section{Removing the zero planes with distinct kernels}\label{sec:4}

This section uses $g_{\tau,I}$ with the normalization in~\eqref{eq:7}. A later
factor of two will simplify the calculation for $\mathcal C$.

\subsection{Tensors on the regular orbits}\label{sub:4.1}

At $0<c<1$ put $t=\arccos\sqrt c\in(0,\pi/2)$. Choose unit representatives with
$p^*q=\cos t$ and with the prescribed tensor equal to $p q^2$. There are three
choices differing by a simultaneous cube root of unity. Write
\[
 p=\cos(t/2)e-\sin(t/2)f,\qquad
 q=\cos(t/2)e+\sin(t/2)f .
\]
Complete $e,f$ to a unitary frame $e,f,w$ of determinant one. The three choices
change this frame by the center of $\mathrm{SU}(3)$. This gives regular
coordinates $\mathrm{SU}(3)/\mathbb Z_3\times(0,\pi/2)$. In these coordinates
the group acts on the left.

Write $R_{ij}=e_{ij}-e_{ji}$, $S_{ij}=e_{ij}+e_{ji}$ with $e_{ij}$ the matrix
units. Use the left-invariant frame
\[
\begin{aligned}
 E_1,E_2,E_3&=\sqrt3R_{12},\ \sqrt2R_{13},\ \sqrt6R_{23},\\
 E_4,E_5,E_6&=i\operatorname{diag}(1,-1,0),\,
           i\operatorname{diag}(1,1,-2),\ i\sqrt3 S_{12},\\
 E_7,E_8&=i\sqrt2 S_{13},\ i\sqrt6 S_{23},\qquad
 E_9=\sqrt3\,\partial_t.
\end{aligned}
\]
Set $\sigma=(t-\pi/3)/\sqrt3$. Thus $E_9=\partial_\sigma$. A vector $v$ in this
frame has components $v_j$.

Define an $\mathrm{SU}(3)$-invariant symmetric tensor $H_D$ by its block of
rows $4,5,6$ and columns $7,8$, its transpose, and zero elsewhere. Its block
near $\sigma=0$ is
\begin{equation}\label{eq:15}
          \begin{pmatrix}
            0&1\\ -5&1\\1-18\tau&30\tau
          \end{pmatrix}
     +\sigma\begin{pmatrix}4&0\\0&0\\0&-7\end{pmatrix}.
\end{equation}
The second tensor is given near $\sigma=0$ by
\begin{equation}\label{eq:16}
                    K_D(v,v)=-4(6/5)^2(v_7^2-v_2^2).
\end{equation}
Multiply both tensors by a smooth cutoff equal to one near zero and supported
inside the regular interval. This defines global $\mathrm{SU}(3)$-invariant
tensors.

Over a regular pair the common plane for $E=I$ is spanned by $E_1,E_9$. Indeed
the common projective geodesic is the real rotation of the pair $e,f$, and
changing its two positions amounts to rotating $e,f$ together and varying $t$.
After~\eqref{eq:7} the additional group velocity is a multiple
of the simultaneous rotation, so the plane is unchanged.
Both tensors vanish whenever either argument belongs to this
plane, by~\eqref{eq:15} and~\eqref{eq:16}. The exact preservation assertion, also after~\eqref{eq:9},
will be proved in Section~\ref{sec:5}.

\subsection{The angle of a mark}\label{sub:4.2}

Represent a mark in $\mathcal D$ by $g\in \mathrm{SU}(3)$ taking~\eqref{eq:11}
to the given data, and by the tensor $e^{i\phi}(gp_*)(gq_*)^2$. The center acts
trivially. The corresponding regular frame is
\[
 g B_0\operatorname{diag}(z,z,z^{-2}),\qquad z^3=e^{i\phi},\qquad
 B_0=
 \begin{pmatrix}
 2/\sqrt6&0&1/\sqrt3\\
 1/\sqrt6&-1/\sqrt2&-1/\sqrt3\\
 1/\sqrt6&1/\sqrt2&-1/\sqrt3
 \end{pmatrix}.
\]
Here $B_0$ has columns the normalized sum, normalized difference and their
oriented cross product for $p_*,q_*$. The freedom of $\phi$ at fixed regular
frame parametrizes exactly the circle of marks over that point. Indeed, once a
regular frame $R$ and $\phi$ are fixed,
$g=R\operatorname{diag}(z^{-1},z^{-1},z^2)B_0^{-1}$ is determined modulo the
center. Conversely, an element fixing the two moments in~\eqref{eq:11} must be
diagonal, and fixing the two projective positions then forces all three
diagonal entries to be equal. Thus the parametrization introduces no further
identifications.

Use the central columns $X=C_IU,\ Y=C_IV$ of~\eqref{eq:10}. At $\phi=0$ the
only nonzero slots are among $4,\ldots,8$, with values
\begin{equation}\label{eq:17}
        X=\tfrac16(5,-2,3,5,-3),\qquad
        Y=\tfrac16(5,0,-3,5,3).
\end{equation}
At a general angle $\phi$, replace the component $v_j$
of either column for $j=7,8$ by the pair
$v_j\cos\phi$ in slot $j$ and $v_j\sin\phi$ in slot $j-5$. The other slots stay
fixed. On the marked flat $X\phi=-1,\ Y\phi=0$.

For a direct verification, the separate first motion of $p_*$ can be
implemented in the frame of~\eqref{eq:11} by $i\operatorname{diag}(2,-4,2)/3$.
Relative to its required Hopf-horizontal motion this adds the phases
$(-1/3,2/3)$ on the two representatives, so the tensor needs the compensating
phase $-1$. The second motion similarly uses $i\operatorname{diag}(2,2,-4)/3$
and needs no compensation. The group deformation adds $A_1,A_2$, respectively,
with no change of $\phi$. These four diagonal matrices commute. Conjugating by
$B_0$ into the regular frame and adding the frame correction $-E_5/3$ for the
first column gives~\eqref{eq:17}. Finally conjugation by
$\operatorname{diag}(z,z,z^{-2})^{-1}$ gives the sine and cosine rule. This
also verifies that the two marked derivatives just described give the parallel
columns on the flat of Section~\ref{sec:3}.

In particular $H_D(Y,Y)=0$ for every $\phi$, by~\eqref{eq:15}
and~\eqref{eq:17}, and $K_D(Y,Y)=-4\cos(2\phi)$. For the first identity it suffices to multiply the row
$(5,0,-3)$ by the block in~\eqref{eq:15} at $\sigma=0$ and by
the column $(5,3)^t$, omitting a common factor. This gives
$15-3(5(1-18\tau)+90\tau)=0$. For the second identity use
$(6/5)^2(Y_7^2-Y_2^2)=\cos(2\phi)$. All angular entries depend
on $\phi$ alone. Formula~\eqref{eq:14} gives the respective linear terms
\begin{equation}\label{eq:18}
                              0,\qquad -8\cos(2\phi).
\end{equation}

\subsection{The exact minimized coefficient}\label{sub:4.3}

\begin{lemma}\label{lem:distinct}
 At all sufficiently small fixed $\tau>0$, the minimum of the numerator on each
small transverse disk to $\mathcal D$ for
\[
                 g_{\tau,I}+b H_D+b^2 K_D
\]
has a strictly positive quadratic coefficient in $b$, uniformly in the central mark.
\end{lemma}

\begin{proof}
First use just $bH_D$. Pull the calculation back to the mark $\phi=0$ by
rotating the tensor phase and using left translation. This preserves the
background. In regular frames this rotates the slots just described. In fact
phase rotation is right multiplication of the regular frame by
$\operatorname{diag}(z,z,z^{-2})$. Its differential in the left-invariant frame
is the adjoint of the inverse. In the $13,23$ entries it multiplies by
$e^{-i\phi}$. Hence the pulled-back tensor is the linear combination with
coefficients $\cos\phi,-\sin\phi$ of~\eqref{eq:15} and the same block in
columns $2,3$.

By left translation we may use the real frame $B_0$ at the
central mark. Complex conjugation fixes the point and the central plane, acting by $-1$ on both its columns. It preserves the first block and
negates the second block. The minimized second-order coefficient, a quadratic
form in the perturbation, has no cross term. In fact~\eqref{eq:13} is unchanged
by this
isometry, while the product of the two amplitudes changes sign. Write it as
\begin{equation}\label{eq:19}
                         m_+(\tau)\cos^2\phi+m_-(\tau)\sin^2\phi.
\end{equation}

We describe transverse coordinates at~\eqref{eq:17}. The eight orbit directions
are tangent to the marked family, so only the position $\sigma$ is needed. For
each column use the components in slots $4,5,6$ and $1,2,3,9$ as plane
variations. They are complementary to the two central vectors because the $7,8$
projections of the latter are independent. Omit slot 2 of the first column to
remove the mark-circle tangent, which has first-column component $5/6$ in that
slot.

The remaining thirteen tilts and $\sigma$ give the
fourteen transverse coordinates. They split under complex
conjugation. More precisely, conjugation on the frame leaves slots $1,2,3,9$
unchanged and negates $4,\ldots,8$. Both central columns have changed sign, so
we negate them again to work in the same graph chart for planes. This leaves
tilts in $4,5,6$ even and makes those in $1,2,3,9$ odd. The point coordinate
$\sigma$ is even. In the plus block use $\sigma$ and the two triples in
$4,5,6$. In the minus block use the first column in $1,3,9$ and the second in
$1,2,3,9$.

The Hessian respects these blocks and the linear term in the
perturbation pairs only with its own block. In the plus block the new coordinates for the two slot-$5$
tilts are $\tau$ times the original components. Thus in a unit
coordinate direction one inserts a component $1/\tau$ before
taking the limit. This is an invertible change
for every $\tau>0$.

\smallskip
\noindent\textbf{Curvature in the moving frame.}
To evaluate~\eqref{eq:13} we use a formula involving matrices of order nine.
All derivatives below are in $\sigma$. For a metric with matrix $G$ depending
on $\sigma$ only, use constant frame columns $x,y$, $j=[x,y]$, $r=x_9,\ s=y_9$,
and define
\[
 \begin{aligned}
 B_G(x,y)&=\tfrac12\big(rG'y+sG'x-e_9(x^tG'y)\\
                       &\hspace{8mm}{}-\operatorname{ad}_x^tGy-\operatorname{ad}_y^tGx\big).
 \end{aligned}
\]
Here $e_9$ is the ninth coordinate vector. The brackets are the ordinary brackets of the eight listed
matrices, with $E_9$ central. In particular the matrix of
$\operatorname{ad}_{E_i}$ has entries
\[
  (\operatorname{ad}_{E_i})_{kj}
    =-\frac{\operatorname{tr}([E_i,E_j]E_k)}
               {2\langle E_k,E_k\rangle},\qquad 1\leq i,j,k\leq 8.
\]
Every entry with an index $9$ vanishes. The lowered
connection is $G\nabla_x y=B_G(x,y)+Gj/2$. The numerator is
\begin{equation}\label{eq:20}
\begin{aligned}
 N={}&rs\,x^tG''y-\tfrac12(r^2y^tG''y+s^2x^tG''x)
       +\tfrac32(ry-sx)^tG'j\\
 &+\tfrac12\big(y^tG[j,x]-x^tG[j,y]\big)-\tfrac34 j^tGj\\
 &+B_G(x,y)^tG^{-1}B_G(x,y)
       -B_G(x,x)^tG^{-1}B_G(y,y).
\end{aligned}
\end{equation}
To derive this formula, metric compatibility gives the derivative terms
$x\langle\nabla_y y,x\rangle-y\langle\nabla_x y,x\rangle$, the products
$-\langle\nabla_y y,\nabla_x x\rangle+\langle\nabla_x y,\nabla_y x\rangle$, and
the final term $-\langle\nabla_j y,x\rangle$. The differentiated pairings are
$s x^tG'y-r y^tG'y/2+y^tGj$ and $s x^tG'x/2+x^tGj$. Substituting the connection
yields~\eqref{eq:20}.

\smallskip
\noindent\textbf{The metric and its derivatives.}
Write $D(a_1,\ldots,a_9)$ for a diagonal matrix. Before~\eqref{eq:7}, the
matrix and its first two derivatives at zero are
\[
\begin{aligned}
 L&=D(6,3,3,3/2,0,3/2,3,3,3/2)+\tau vv^t,\\
 L'&=D(0,-3,9,3,0,-9,-3,9,0)+\tau(v'v^t+v(v')^t),\\
 L''&=D(0,-3,9,-6,0,18,-3,9,0)
        +\tau(v''v^t+v(v'')^t+2v'(v')^t).
\end{aligned}
\]
Only slots $4,5,6$ occur in $v,v',v''$, respectively
\[
 (3/2,3,3/2),\qquad(-9/2,0,3/2),\qquad(-9/2,0,-9/2).
\]
Indeed the general diagonal entries of the projective part in the same order are
\[
 (6,\ 2(1+\cos t),\ 6(1-\cos t),\ 2\sin^2 t,\ 0,\,
        6\cos^2t,\ 2(1+\cos t),\ 6(1-\cos t),\ 3/2)
\]
with $v=(3\cos t,3,\sqrt3\sin t)$ in the three slots. These follow by applying
each generator to $p,q$ and subtracting the two complex radial projections in
the projective metrics. The radial column has equal opposite angular speeds and
is orthogonal to the orbit.

The update~\eqref{eq:7} at $E=I$ adds a diagonal matrix $P$ to the inverse
metric. In this basis we have
\[
 P=D(1/3,1/2,1/6,1,1/3,1/3,1/2,1/6,0).
\]
Its first eight entries are the reciprocal squared norms of the generators and
its radial entry vanishes. Put $F=(I+LP)^{-1}$. The new matrix and derivatives
are
\begin{equation}\label{eq:21}
 G=FL,\qquad G'=FL'F^t,\qquad
 G''=F(L''-2L'PF L')F^t .
\end{equation}
Indeed $F'= -FL'PF$ and $I-PG=F^t$, so
$(FL)'=FL'(I-PG)=FL'F^t$. Differentiating once more
and using $PF=F^tP$ gives the formula for $G''$. For an explicit rational expansion
let $L_* = L-\tau vv^t$, $S=(I+L_*P)^{-1}$, $w=Sv$. The rank-one inverse
formula gives
\begin{equation}\label{eq:22}
 \begin{aligned}
 G&=SL_*+\frac{\tau ww^t}{1+\tau v^tPw},\qquad F=I-GP,\\
 G^{-1}&=P+\frac{e_5e_5^t}{9\tau}
          +\sum_{i\ne5}\frac{(e_i-v_i e_5/3)(e_i-v_i e_5/3)^t}{(L_*)_{ii}} .
 \end{aligned}
\end{equation}

\smallskip
\noindent\textbf{Extraction of the quadratic term.}
In~\eqref{eq:20}, retain the following terms through degree two. Let $h,k$ be
the value and derivative of the block~\eqref{eq:15} with its transpose, placed
in the appropriate parity sector. Use an auxiliary variable $z$, put $x=X+zu,\,
y=Y+zv_1,\ \sigma=z l$, and multiply the perturbation by $z b$. Through degree
two the matrix data needed are
\[
 \begin{array}{ll}
 G(z)=G+zG_1+z^2G_2,&G_1=lG'+bh,\quad G_2=l^2G''/2+lbk,\\
 G'(z)=G'+z(lG''+bk),&G''(z)=G''.
 \end{array}
\]
Here $X_9=Y_9=0$. The unspecified second-order part of $G'(z)$ could enter only
in the radial component of the second-order $B_G$, paired with a central
connection vector. The latter has zero radial component, since
$X^tG'X=X^tG'Y=Y^tG'Y=0$ by~\eqref{eq:21}. The other appearances of $G'$ and
$G''$ already have factors of orders one and two. For two lowered connection
expressions $B=\sum z^j B_j,\ C=\sum z^j C_j$, put $u_0=G^{-1}B_0,\,
v_0=G^{-1}C_0$. The coefficient of $z^2$ in $B^tG(z)^{-1}C$ is
\begin{equation}\label{eq:23}
 (B_1-G_1u_0)^tG^{-1}(C_1-G_1v_0)
           +u_0^t C_2+B_2^t v_0-u_0^tG_2v_0.
\end{equation}
For example, expand $G(z)^{-1}$ through degree two as
\[
 G^{-1}-zG^{-1}G_1G^{-1}
  +z^2G^{-1}(G_1G^{-1}G_1-G_2)G^{-1}.
\]
Multiplication by the two series gives~\eqref{eq:23}.

Order the variables with $b$ first and then the seven transverse variables in
the orders specified above. For plus these are $l,u_4,\tau
u_5,u_6,(v_1)_4,\tau(v_1)_5,(v_1)_6$. For minus they are
$u_1,u_3,u_9,(v_1)_1,(v_1)_2,(v_1)_3,(v_1)_9$ and $l=0$.

The limiting matrices for the degree-two forms are displayed below. Symmetry supplies the lower
triangles. More precisely, if $q$ is the coefficient of $z^2$,
use $q(e_i)$ for the diagonal and
$(q(e_i+e_j)-q(e_i)-q(e_j))/2$ for entry $ij$. Equivalently do this before the
two rescalings, multiply by $\tau$, and extract the coefficient of
$\tau^{1+s_i+s_j}$, where $s_i=1$ for the two rescaled coordinates and zero
otherwise. All lower coefficients vanish in each entry.
Formulas~\eqref{eq:20}--\eqref{eq:23} require only the degrees through three
in~\eqref{eq:22} after multiplying by $\tau$, since $B_0,C_0$ have zero fifth
component. For instance, to compute the first columns take first $b=1$
and all tilts zero, then add each separate tilt and subtract the two
individual values before dividing by two. In the even block this
gives $M_{+,11}=35453/486$ and
$M_{+,12}=559/24$. The odd block gives $M_{-,11}=5767/324$
and $M_{-,12}=-8/9$. The resulting matrices are

\begingroup
\small
\setlength{\arraycolsep}{2.1pt}
\[
48600\,M_+=
\begin{pmatrix}
3545300&1131975&172845&-3359340&-319725&232830&-2031885&369000\\
 &672624&59292&-1532844&-176580&59292&-881604&176580\\
 &&30132&63666&-25920&7290&-262440&17010\\
 &&&10365408&387990&-349920&-639090&-439020\\
 &&&&58860&-17010&260820&-45090\\
 &&&&&30132&-28674&25920\\
 &&&&&&3979368&-282690\\
 &&&&&&&58860
\end{pmatrix},
\]
\[
16200\,M_-=
\begin{pmatrix}
288350&-14400&186075&-12600&16650&-147420&165150&4050\\
 &99360&-65340&-74520&-57240&-19440&50760&-38880\\
 &&174960&55080&50760&-65610&65610&34020\\
 &&&68040&38880&14580&-34020&29160\\
 &&&&99360&50220&-65340&74520\\
 &&&&&110808&-131220&38880\\
 &&&&&&174960&-55080\\
 &&&&&&&68040
\end{pmatrix}.
\]
\endgroup

For $Q_\pm$ obtained by deleting the first row and column of $M_\pm$, the
successive leading minors are
\[
\begin{aligned}
 Q_+:\ &346/25,\ 17731/2500,\ 3856717/5000,\ 1088861/9375,\\
       &103278/3125,\ 2147583/3125,\ 39936/625,\\
 Q_-:\ &92/15,\ 1799/36,\ 2197/60,\ 6434/45,\\
       &74729/375,\ 116644/1125,\ 672/25 .
\end{aligned}
\]
Both transverse limits $Q_+$ and $Q_-$ are positive definite. The limiting
minima are their Schur complements in the full matrices, equivalently the
determinant ratios
\[
 \begin{aligned}
 \lim_{\tau\downarrow0}m_+(\tau)&=\det M_+/\det Q_+
      =2582799491/194088960>8,\\
 \lim_{\tau\downarrow0}m_-(\tau)&=\det M_-/\det Q_-
      =-35045569/9797760>-8 .
 \end{aligned}
\]
By~\eqref{eq:18} and~\eqref{eq:19} the corrected coefficient is
\[
                  (m_+(\tau)-8)\cos^2\phi+
                  (m_-(\tau)+8)\sin^2\phi.
\]
This is uniformly positive for all sufficiently small $\tau>0$, as asserted.
\end{proof}

\subsection{The coefficient at positive fiber size}\label{sub:positive-fiber}
The preceding limits suffice for Lemma~\ref{lem:distinct}.
We also give a calculation at positive $\tau$ that retains all
powers of the fiber parameter. In fact both corrected coefficients exceed $3$
throughout $0<\tau\le1/100$. The explicit formulas are
\[
\begin{aligned}
 m_+(\tau)-8&=\frac{1030087811+8749484136\tau-1499507848656\tau^2}{194088960},\\
 m_-(\tau)+8&=\frac{866730220-9246903029\tau-738219052422\tau^2+1599459999831\tau^3}
                  {388800(504-1583\tau)} .
\end{aligned}
\]
To see the inequalities, subtract three times the respective positive
denominators from the numerators. Retain the constant terms, discard positive
terms of higher degree, and replace $\tau$ by $1/100$ in the negative terms.
The resulting lower bounds are greater than $297000000$ and
$131000000$, respectively.

We give details for verifying the formulas without a series limit.
In~\eqref{eq:22}, $v^tPw=22/5$. Set
\[
 T=\frac{\tau}{1+22\tau/5},\qquad d_0=1-22T/5,\qquad \tau=T/d_0 .
\]
In the quadratic calculation replace $b$ by $d_0 b$, and use $T$ times each
slot-5 tilt as its new coordinate. The matrix $G$ in~\eqref{eq:22} is now
$SL_*+Tww^t$, and the inverse has pole $e_5e_5^t/(9T)$ with constant part
obtained by subtracting $(22/5)e_5e_5^t/9$ from its previous constant part.
In~\eqref{eq:21} the exact numerators of $G',G''$ obtained with derivatives
$d_0 L',d_0 L''$ are
\[
 F(d_0 L')F^t,\qquad
 F\big(d_0(d_0 L'')-2(d_0 L')PF(d_0 L')\big)F^t .
\]
Divide these by $d_0,d_0^2$, respectively. To see that these divisions are
exact in the polynomial
ring, write $G(\sigma)=S(\sigma)L_*(\sigma)+
T(\sigma)w(\sigma)w(\sigma)^t$, where
$T(\sigma)=\tau/(1+\tau v(\sigma)^tP w(\sigma))$.
For fixed $\tau$, if $a(\sigma)=v(\sigma)^tP w(\sigma)$, then
$T'=-T^2a'$ and $T''=2T^3(a')^2-T^2a''$. Thus $G'$ and $G''$ at
zero are polynomials in $T$. Use~\eqref{eq:20} and~\eqref{eq:23} with these data and include
$\mp8d_0^2$ in the upper left entry for the correction. Call the
resulting matrices $\widetilde M_\pm$ and their transverse blocks
$\widetilde Q_\pm$. We give the full dependence on $T$ in a form
that reduces the determinants to computations with constant matrices.

Let $p_\pm$ be the first column of $M_\pm$ below its top entry,
and put $p_\pm(T)=p_\pm+T r_\pm$, where
\[
\begin{aligned}
 2700\,r_+^t&=(-80955,-85451,100947,48005,-65014,1255383,-138350),\\
 900\,r_-^t&=(-11330,-27485,54380,30580,73836,-56120,34785).
\end{aligned}
\]
The two corrected top entries are
\[
 \begin{aligned}
 a_+(T)&=\frac{31565}{486}-\frac{610597}{972}T
                             +\frac{4358915}{1944}T^2,\\
 a_-(T)&=\frac{8359}{324}-\frac{351163}{810}T
                             +\frac{4673854}{2025}T^2.
 \end{aligned}
\]
In the seven transverse coordinates let $E_*$ have all rows zero
except for rows three and six, given in that order by
\[
  \begin{pmatrix}
    -1/5&1/5&0&1/3&0&0&0\\
    -6/5&0&0&0&1/5&0&1/3
  \end{pmatrix}.
\]
Set $S_T=I+TE_*$ and $w_*=(52,-133,-54,2,75,-83,9)^t$.
The two matrices obtained by polarization are
\[
\begin{aligned}
 \widetilde M_+
   &=\begin{pmatrix}1&0\\0&S_T^t\end{pmatrix}
     \begin{pmatrix}a_+(T)&p_+(T)^t\\p_+(T)&Q_+\end{pmatrix}
     \begin{pmatrix}1&0\\0&S_T\end{pmatrix},\\[3pt]
 \widetilde M_-
   &=\begin{pmatrix}a_-(T)&p_-(T)^t\\p_-(T)&Q_--(T/300)w_*w_*^t\end{pmatrix}.
\end{aligned}
\]
Here is a direct procedure for checking the entries. Before scaling
the two tilts, let $q_T(v)$ be $T$ times the degree-two coefficient
obtained with the amplitude $d_0b$. Use the eight variables in the
order above. For $i\ne j$ divide
$q_T(e_i+e_j)-q_T(e_i)-q_T(e_j)$ by
$2T^{1+s_i+s_j}$, where $s_4=s_7=1$ in the plus block and all other
$s_i$ vanish. On the diagonal divide $q_T(e_i)$ by $T^{1+2s_i}$.
These divisions give polynomials of degree at most two. In the
plus transverse block their linear and quadratic parts are
$E_*^tQ_++Q_+E_*$ and $E_*^tQ_+E_*$, respectively.
For example, the entry in transverse row two and column three
has linear coefficient $(Q_+)_{33}/5$, since the third column
of $E_*$ vanishes and its second column is $e_3/5$.
In the minus transverse block the quadratic parts vanish and the
linear part in row $i$ and column $j$ is
$-(w_*)_i(w_*)_j/300$. The first columns below the top entries
are $S_T^tp_+(T)$ and $p_-(T)$, respectively.

Since $E_*^2=0$, the shear $S_T$ has determinant one. Hence the
first matrix reduces by congruence to a constant transverse block.
For the second use
\[
 w_*^tQ_-^{-1}w_*=\frac{95015}{42},\qquad
 \widetilde Q_-^{-1}=Q_-^{-1}
    +\frac{T Q_-^{-1}w_*w_*^tQ_-^{-1}}{300-Tw_*^tQ_-^{-1}w_*}.
\]
The determinant lemma gives
$\det\widetilde Q_-=\det Q_-(1-19003T/2520)$. For the full
determinants the scalar factors multiplying the transverse
determinants are
\[
 a_+(T)-p_+(T)^tQ_+^{-1}p_+(T),\qquad
 a_-(T)-p_-(T)^t\widetilde Q_-^{-1}p_-(T).
\]
Inserting the indicated columns gives
\[
\begin{aligned}
 \det\widetilde Q_+&=39936/625,\qquad
 \det\widetilde Q_-=4(2520-19003T)/375,\\
 \det\widetilde M_+&=\frac{25752195275-7882215020T-37951576970836T^2}{75937500},\\
 \det\widetilde M_-&=\frac{21668255500-517193548325T-15162665364730T^2+114869306019647T^3}{182250000}.
\end{aligned}
\]
The two ratios $\det\widetilde M_\pm/(d_0^2\det\widetilde Q_\pm)$ give the
displayed formulas after substitution. The factor $d_0^2$ removes the amplitude
rescaling. The transverse forms are positive by~\eqref{eq:12} throughout the
interval. The formulas also recover the two limits used in
Lemma~\ref{lem:distinct}.

We finally record how the omitted direction fits into
the quadratic form. Let $u_0,v_0$ be independent amplitudes for the two blocks
of~\eqref{eq:15}, substituting for $\cos\phi,-\sin\phi$ including the overall
amplitude. In the correction replace $v_7,v_2$ by $u_0v_7+v_0v_2,\,
u_0v_2-v_0v_7$ and apply the same amplitude rescaling as above. Restore the
missing tilt by adding the vector
\[
             \big(5E_2-3E_3,\ 5E_2+3E_3\big)
\]
to the list of directions. This is six times the angle derivative
of~\eqref{eq:17} at zero. There are then two amplitudes, one point coordinate
and fourteen plane tilts. Before deleting the angle direction the quadratic
form, in the order of the two eight-variable lists and this last vector, is
$\operatorname{diag}(\widetilde M_+,\widetilde M_-,0)$. This follows from
conjugation and criticality along the mark circle. In detail, the transverse
Hessian kills the angle tangent
because the whole circle consists of critical zeros. Its coupling
to either amplitude vanishes because the corresponding first
variation vanishes for every angle. Conjugation fixes the first group of eight variables and
negates the second group as well as the null angle direction. Hence the direct sum accounts
for the full quadratic form, including the omitted angle direction.

\section{Common flats and the motion of their moments}\label{sec:5}

\subsection{Signed marks and their fields}\label{sub:5.1}

We use signed data for a common mark, with
$t\in\mathbb R/\pi\mathbb Z$ and $\phi\in\mathbb R/2\pi\mathbb Z$.
More precisely the representatives are
\begin{equation}\label{eq:24}
 \begin{gathered}
 x=Ap,\qquad A=xp^*-px^*,\qquad y=Aq,\\
 q=\cos t\,p+\sin t\,x,\qquad e^{i\phi}p q^2 .
 \end{gathered}
\end{equation}
The unit vectors $p,x$ are complex orthogonal. The identifications are common
multiplication of $p,x$ by $e^{i\gamma}$ with $\phi$ decreased by $3\gamma$,
the shift $t\mapsto t+\pi$ (the square of $q$ is unchanged), and reversal
$(x,t)\mapsto(-x,-t)$. Until stated otherwise, we keep the sign, imposing the
first
two identifications only. The quotient by reversal then gives the
family of common flags. The signed space is compact and smooth, as
is seen also from its presentation as the quotient of the complex
Stiefel manifold of two-frames times the $t$ and $\phi$ circles by
the free common phase action.

At a regular point the common moment, for the
choice $0<t<\pi/2$, is
\[
                    A=\frac{[qq^*,pp^*]}{\sqrt{c(1-c)}} .
\]
Indeed $Ap$ moves the first line along the projective geodesic toward the
second. A common moment has to be supported on their complex span, and the
representative of the second line with positive real inner product with the
first fixes the direction up to sign. In fact $[qq^*,pp^*]=\sin t\cos t\,A$ by
direct multiplication.
Conversely the displayed matrix is a unit moment, since
it maps $p$ to the unit vector proportional to $q-\cos t\,p$
for the representatives with $p^*q=\cos t$. It gives the same
projective geodesic direction at $q$. Thus the common flag
defines a smooth section over the regular points. Over $c=0$ or $c=1$ different common flags may have the
same base point.

Fix the self-adjoint operator $D$ on $\mathfrak{su}(3)$ which vanishes on the
diagonal and multiplies the real root plane of slots $ij,ji$ by $\lambda_l=l$,
where $\{i,j,l\}=\{1,2,3\}$. Thus $D$ commutes with the diagonal torus. Set
\[
                       E=I+\epsilon D.
\]
On the common flat choose the actual columns
\[
              X=C_E(U+V)/6,\qquad Y=C_E(-U+V)/2 .
\]
Let $Z_0$ rotate $p,x$ with $p'=x,\ x'=-p$ and keep $\phi,t$ fixed. On marks define
\begin{equation}\label{eq:25}
      \begin{gathered}
      Z=Z_0/2,\qquad Y=-Z_0/2+\partial_t,\\
      W(p,x)=\tfrac13\big((DA)p,(DA)x\big),\qquad Wt=W\phi=0 .
      \end{gathered}
\end{equation}
We use the same symbol $Y$ for the projecting field. If $\mathfrak p$ sends a mark to its point in $M$, then
\[
  d\mathfrak p(Z+\epsilon W)=X,\qquad d\mathfrak p(Y)=Y.
\]
Indeed the separate first motion rotates both
representatives at speed $1/6$ and the group adds $EA/3$. The second motion has
zero combined moment. The real frame rotation fixes $A$ and commutes with the
simultaneous left action of a fixed unitary matrix on $p,x$.
Consequently it preserves the field $W$, even though $DA$ depends
on the mark. Since $W$ is independent of $t$ as well, the three
fields $Z,Y,W$ commute. Each reverses sign under reversal. They all commute with
$\partial_\phi$. In particular
\begin{equation}\label{eq:26}
                            WA=[DA,A]/3 .
\end{equation}

\begin{lemma}\label{lem:commonflat}
For $E=I+\epsilon D$ positive definite the two commuting fields
$Z+\epsilon W$ and $Y$ on the signed marks project to parallel
columns of totally geodesic immersed flats for $g_{\tau,E}$.
\end{lemma}

\begin{proof}
For any constant combination of the two columns let $L$ be its initial combined
moment on the sphere product. For the combination $c_1X+c_2Y$, the two sphere
components of the lifted geodesic are the separate horizontal great circles
with initial speeds $c_1/6-c_2/2$ and $c_1/6+c_2/2$ in the marked directions.
Their combined moment is constant and equals $L=c_1 A/3$. In the group start
the geodesic with velocity $-EL$ at the identity. Invariance under left
translations gives the conserved momentum
\[
              \operatorname{Ad}_{O}E^{-1}(O^{-1}\dot O)=-L .
\]
Indeed, a fundamental field at $O$ for left multiplication by
$\exp(sB)$ is $BO$. Pairing it with $\dot O$ for the left-invariant
metric gives
$\langle\operatorname{Ad}_{O}E^{-1}(O^{-1}\dot O),B\rangle$.
This pairing is conserved by the Killing equation. It cancels
the pairing on the two spheres with the same generator $B$.
The product geodesic therefore stays horizontal. Under projection the two
moments are conjugated by $O^{-1}$. To identify the projected path explicitly, put
$a_1=c_1/6-c_2/2$, $a_2=c_1/6+c_2/2$ and let $u$ be geodesic time.
The new representatives and moment are
\[
 \begin{aligned}
 p(u)&=O(u)^{-1}e^{u a_1 A}p,\qquad
 q(u)=O(u)^{-1}e^{u a_2 A}q,\\
 A(u)&=O(u)^{-1} A O(u),\qquad x(u)=A(u)p(u).
 \end{aligned}
\]
Their separation parameter is $t+c_2u$ and the tensor phase in
these representatives stays fixed. The added velocity is
$-O^{-1}\dot O=E\operatorname{Ad}_{O^{-1}}L=c_1EA(u)/3$.
Thus the velocity of the signed mark is exactly
$c_1(Z+\epsilon W)+c_2Y$ in~\eqref{eq:25}. Its projected integral
curve is a geodesic, since it is the image of the horizontal
geodesic just constructed. The projections have independent velocities, by the invertibility
of $C_E$. As in Lemma~\ref{lem:zeros}, commutation and polarization
now imply parallelism and total geodesy.
\end{proof}

\subsection{Preservation of the common flats}\label{sub:5.2}

\begin{proposition}\label{prop:preserve}
For small $b$ the doubled metric
\begin{equation}\label{eq:27}
            \widehat g_{\epsilon,b}
          =2\big(g_{\tau,E}+bH_D^E+b^2K_D^E\big)
\end{equation}
has the same common parallel flats for $E$ close to $I$.
They remain critical zero flags and, for fixed $\tau$, their
transverse Hessian remains positive when $b,\epsilon$ are small.
\end{proposition}

\begin{proof}
Write $\nabla$ for the connection of $g_{\tau,E}$. Then the perturbation
$\Delta$ inside parentheses kills either common column in one argument, by
Section~\ref{sub:4.1} and transport~\eqref{eq:9}. At regular points the columns
extend by the common section. Differentiating $\Delta(X_i,X_j)=0$ gives
$(\nabla_L\Delta)(X_i,X_j)=0$ in every direction. Also
$(\nabla_{X_i}\Delta)(X_j,L)=0$ along the flat since the columns are parallel.
In fact, if the perturbed connection is $\nabla'$, then
\[
\begin{aligned}
 2(g_{\tau,E}+\Delta)((\nabla'-\nabla)_{X_i}X_j,L)
   ={}&(\nabla_{X_i}\Delta)(X_j,L)
      +(\nabla_{X_j}\Delta)(X_i,L)\\
     &-(\nabla_L\Delta)(X_i,X_j)=0 .
\end{aligned}
\]
The outer constant factor $2$ in~\eqref{eq:27} has no effect on the
connection. Thus all tangent pairs have the same covariant derivative. The
tensors are supported away from the endpoints, so preservation holds there too.

The common flags remain critical zeros. Their plane differential is zero since
$R(X,Y)X=R(X,Y)Y=0$ on a totally geodesic flat. On regular points the numerator
vanishes along the entire section, so its point differential also vanishes.
Continuity on the signed marks proves the assertion at the endpoints. At each
fixed $\tau$ the transverse Hessian remains positive for sufficiently small
$b,\epsilon$ by compactness.
\end{proof}

In particular, after fixing sufficiently small $\tau$ and then sufficiently
small $b>0$, the metric $\widehat g_{0,b}$ has positive curvature off $\mathcal
C$. To see this uniformly, use disjoint neighborhoods of the
two compact zero families. Near $\mathcal D$ the transverse
minimum before doubling is $b^2 d(\mathfrak m)+O_\tau(b^3)$,
where Lemma~\ref{lem:distinct} gives
$\inf_{\mathcal D} d>0$. Near $\mathcal C$ the numerator and its
first differential vanish at the center of every transverse disk
by Proposition~\ref{prop:preserve}. On sufficiently small disks
the transverse Hessian has a common positive lower bound for
all small $b$, by continuity and a finite covering. Integration
twice on each radial segment gives a positive multiple of the
squared transverse distance as a lower bound. On the compact
remainder positivity persists by smooth convergence to
$2g_{\tau,I}$.

\section{A variation detecting the diagonal of the common moment}\label{sec:6}

\subsection{Two determinant forms}\label{sub:det}
We work for now with $\widehat g_{0,0}=2g_{\tau,I}$. Use the orthonormal basis
\[
 F_1=i\operatorname{diag}(1,-1,0),\qquad
 F_2=i\operatorname{diag}(1,1,-2)/\sqrt3
\]
of the diagonal subalgebra. Put
\[
                    a=\langle F_1,A\rangle,\qquad
                    b_1=\langle F_2,A\rangle.
\]
Then $a^2+b_1^2=|\operatorname{diag}A|^2$ in the Lie algebra norm. For a fixed
$F\in\mathfrak{su}(3)$ define real one-forms on $M$ by
\[
 \begin{aligned}
 l_F(V')&=3\langle F,\mu_p u+\mu_q v\rangle,\\
 m_F(V')&=\langle F,\mu_q v-\mu_p u\rangle,\qquad
              (u,v)=(C_I^B)^{-1}d\pi V'.
 \end{aligned}
\]
On $X,Y$ at $\epsilon=0$ their rows are $(\langle F,A\rangle,0)$ and
$(0,\langle F,A\rangle)$. Define two complex one-forms on $P$ by
\begin{equation}\label{eq:28}
             \beta_1=(p^*q)\det(p,q,dp),\qquad
             \beta_2=\det(p,q,dq).
\end{equation}
The determinant has the indicated three columns. Both forms kill the two phase
directions, and transform under independent constant phases $z,w$ by $zw^2$.
Indeed the determinant in $\beta_1$ has weight $z^2w$ and
$p^*q$ has weight $z^{-1}w$. The product $zw^2$ is trivial on
$K$. Thus the two forms descend to horizontal complex one-forms on
$M$, and the determinant-one condition gives simultaneous
$\mathrm{SU}(3)$-invariance. They are smooth also at $c=0,1$.

Write
\[
       \beta_X=\beta_1/15-\beta_2/4,\qquad
       \beta_Y=-4\beta_1/5+\beta_2,\qquad
       \mathcal L=l_{F_1}-i l_{F_2},\quad
       \mathcal M=m_{F_1}-i m_{F_2}.
\]
For one-forms write $\alpha\odot\beta=\alpha\otimes\beta+\beta\otimes\alpha$. Define
\begin{equation}\label{eq:29}
 \begin{aligned}
 H_o&=\operatorname{Re}\big(\mathcal L\odot\beta_X+
                              \mathcal M\odot\beta_Y\big),\\
 K_o&=-\tfrac1{16}(2c-1)\big(l_{F_1}^2+l_{F_2}^2\big).
 \end{aligned}
\end{equation}
Since the diagonal matrices $F_1,F_2$ commute with $H$,
both tensors in~\eqref{eq:29} are $H$-invariant. At $E=I$ the three vectors in each determinant lie in a
complex two-plane when either angular column is inserted.
Hence $H_o$ has zero angular block. The transport rule~\eqref{eq:9}
keeps that block zero on the two columns at every $E$.
By~\eqref{eq:14} and Proposition~\ref{prop:preserve}, the first
numerator variation is therefore zero also on the background
\eqref{eq:27}.

\begin{lemma}\label{lem:diagonal}
 The coefficient~\eqref{eq:13} at $\mathcal C$ for the additive variation
$sH_o+s^2K_o$ of $2g_{\tau,I}$, with the columns in Section~\ref{sec:5}, is
\begin{equation}\label{eq:30}
                         (a^2+b_1^2)\,\mathcal R(\tan(t/2)),
\end{equation}
where we choose the representative with $0\le t\le\pi/2$.
The function $\mathcal R$ is independent of $\tau$ and satisfies
$\mathcal R\geq 853/19200$.
\end{lemma}

\begin{proof}
 At a regular point the plane fiber gives a transverse complement. To see this,
the map from the common family to the
regular part of $M$ is locally a diffeomorphism, by the formula
for $A$ in Section~\ref{sub:5.1}. The fiber of the Grassmann bundle then
has tangent space complementary to the tangent space of $\mathcal C$.
We compute~\eqref{eq:13} in this complement.

\smallskip
\noindent\textbf{The normal spaces.} In the regular frame of
Section~\ref{sec:4} take the real orbit generator $X=(e_{21}-e_{12})/2$ and
$Y=\partial_t$. These are exactly the columns of Section~\ref{sec:5}, for the
sign with $0<t<\pi/2$. For $j=1,2$ let
\[
          N_j=(e_{3j}-e_{j3})/2,\qquad
          \widetilde N_j=i(e_{3j}+e_{j3})/2 .
\]
These four vectors give the normal directions which move
the supporting complex plane. The remaining three normal directions are tangent to the
inverse image of $\mathbb{CP}^1\times\mathbb{CP}^1$ for this fixed
complex two-plane. We call these the internal normals and
$N_j,\widetilde N_j$ the external normals. Reflection in the supporting complex
plane is an isometry of $2g_{\tau,I}$, since the simultaneous $\mathrm{U}(3)$
action preserves this background. It fixes $X,Y$ and the three internal
directions and negates the four external ones. Complex conjugation in the
chosen frame separates the two real external pairs, fixing the first and
negating the second. The same symmetries hold along the flat, with the
supporting plane and the real structure constant. In particular these are
isometries of a neighborhood fixing every point of the flat, so covariant
differentiation along it commutes with their differentials. Thus the background
tilt form and the normal connection along the two tangent vectors preserve
these three blocks. Multiplication by $i$ in the orthogonal complex line
identifies the two external blocks.

Since the angular block of $H_o$ vanishes on the common section, the derivative
of the pairing on tangent fields is zero in every direction when those fields
are extended by that section. The lowered Koszul formula on two tangent fields
and a normal field therefore uses only derivatives along the flat of the mixed
entries, and brackets of tangent and normal fields. For an internal normal
field these entries and the corresponding bracket terms vanish,
since~\eqref{eq:28} kills all internal directions. In the regular frame the
internal tangent directions come from the subalgebra preserving
$\operatorname{span}_{\mathbb C}\{e,f\}$, together with $Y$. Their brackets
with $X,Y$ are again internal. The derivative of the second fundamental form
has no internal part. The Codazzi equation differentiated at a totally geodesic
flat expresses this mixed curvature variation in terms of tangential
covariant derivatives of the variation of the second fundamental
form. The normal connection preserves the internal bundle, so those
derivatives still have no internal component. Consequently the minimum in those
directions contributes zero. This accounts in particular for planes tilted
towards the tensor circle.

\smallskip
\noindent\textbf{One external pair.} Put $x=\tan(t/2)$ in the following
calculation, $C=\cos t,\ S=\sin t,\ c_0=\cos(t/2),\ s_0=\sin(t/2)$. In the
order $X,Y,N_1,N_2$ the doubled metric is block diagonal with entries
\[
       l=1/3,\quad 1,\quad
       G=\operatorname{diag}\left(\frac1{3+x^2},
                                    \frac{x^2}{1+3x^2}\right).
\]
The two normal entries before deformation and doubling are
$c_0^2/2,s_0^2/2$, and the generator norms squared in $\mathfrak{su}(3)$ are
$1/4$. A generator of squared norm $1/4$ adds $4$ to the corresponding
inverse entry. Doubling the deformed metric then gives
$c_0^2/(1+2c_0^2)$ and $s_0^2/(1+2s_0^2)$, as displayed.
The $X$ entry follows in the same way from $1/2$ before deformation,
and the $Y$ entry is twice its original value $1/2$. The brackets are
$[X,N_1]=N_2/2,\ [X,N_2]=-N_1/2,\ [N_1,N_2]=X/2$, with $Y$ commuting with all
three.

By evaluating~\eqref{eq:28} in the frame $e,f,w$, the mixed covectors
$H_o(X,N_j)$ and $H_o(Y,N_j)$, written as columns, are $a\alpha,a\gamma$, where
\begin{equation}\label{eq:31}
 L=\tfrac12\begin{pmatrix} c_0&c_0\\-s_0&s_0\end{pmatrix},
 \qquad
 \alpha=L\binom{SC/15}{-S/4},\qquad
 \gamma=L\binom{-4SC/5}{S}.
\end{equation}
Indeed $\det(p,q,w)=S$, and the $w$ components of $N_jp,N_jq$ are the two
columns of $L$, with the index $j$ labeling the row. Replacing $N_j$ by $\widetilde N_j$ multiplies the $w$
components by $i$. Since $\operatorname{Re}(i(a-ib_1))=b_1$,
the second external pair gives the same expressions with
$b_1$ in place of $a$. The moment $A$ is
constant along the entire marked flat for $E=I$. Thus $a,b_1$ can be treated as
constants in every tangential derivative, even when they vary from flat to
flat.

Use primes for $\partial_t$ and put
\[
 J=\tfrac12\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 D_t=G'/2,\qquad P_t=(GJ+JG-lJ)/2,\qquad B_t=P_t-GJ.
\]
Here the subscript $t$ merely distinguishes these matrices from earlier
operators. For constant external columns $u,v$ the lowered normal connection
along $X,Y$ is respectively $P_t,D_t$. The lowered derivatives $\nabla_u
X,\nabla_u Y$ are $B_t u,D_tu$. For example, twice the pairing of $\nabla_X u$
with $v$ is $v^t(GJ+JG-lJ)u$ by Koszul. The torsion identity then gives $B_t$.
Metric compatibility gives $\langle\nabla_u v,X\rangle=-v^t B_tu$ and
$\langle\nabla_u v,Y\rangle=-v^tD_tu$.

Let $Q$ be the cost matrix for the plane $X+su,Y+sv$, with $u,v$ in this
external pair. Thus the quadratic term of the background numerator is
$u^tQ_{11}u+2u^tQ_{12}v+v^tQ_{22}v$. Its four blocks are
\begin{equation}\label{eq:32}
 \begin{aligned}
 Q_{11}&=-D_t'+D_tG^{-1}D_t,\\
 Q_{22}&=B_tJ-P_tG^{-1}B_t,\\
 Q_{12}&=2P_tG^{-1}D_t+D_tG^{-1}P_t-D_t J-P_t',\qquad Q_{21}=Q_{12}^t .
 \end{aligned}
\end{equation}
For the first block compute $R(u,Y)Y=-\nabla_Y\nabla_uY$. For the second use
$R(v,X)X=-\nabla_X\nabla_v X+\nabla_{Jv}X$. For the cross term one must include
both
$\langle R(u,Y)v,X\rangle$ and $\langle R(u,v)Y,X\rangle$. The first has matrix
$P_tG^{-1}D_t+JD_t-P_t'$, using $-B_t^tG^{-1}D_t+(B_t')^t$. The second has
matrix $P_tG^{-1}D_t-JD_t+D_tG^{-1}P_t-D_tJ$. In the second calculation
$\nabla_{[u,v]}Y=0$ since $[u,v]$ is a multiple of $X$. Adding the two matrices
cancels $JD_t$ and gives the
displayed $Q_{12}$. The curvature symmetries give the transpose
block. This proves~\eqref{eq:32}.

For unit amplitude of the mixed entries in~\eqref{eq:31}, the lowered
derivatives of the second fundamental form on $XX,XY,YY$ are
\[
                A_0=J\alpha,\qquad B_0=(\alpha'+J\gamma)/2,
                       \qquad C_0=\gamma'.
\]
Indeed, in Koszul the tangential entries of $H_o$ vanish identically, the
$X$-derivative of the mixed entries is zero, and the two bracket terms come
from $[X,u]=Ju$.

The induced metric on the flat has no first variation. The
extrinsic contribution from Gauss is $B_0^tG^{-1}B_0-A_0^tG^{-1}C_0$.
Differentiating Codazzi gives the mixed covector in~\eqref{eq:13} as
\[
 \begin{aligned}
 r_1&=P_tG^{-1}C_0-B_0'+D_tG^{-1}B_0,\\
 r_2&=A_0'-D_tG^{-1}A_0-P_tG^{-1}B_0 .
 \end{aligned}
\]
These are respectively the lowered expressions for
$\nabla_X^\perp \dot{\mathrm{II}}_{YY}-\nabla_Y^\perp\dot{\mathrm{II}}_{XY}$ and
$\nabla_Y^\perp\dot{\mathrm{II}}_{XX}-\nabla_X^\perp\dot{\mathrm{II}}_{XY}$.
For clarity, the derivative of a normal covector with
component column $\xi$ is $X\xi+P_tG^{-1}\xi$ along $X$ and
$\xi'-D_tG^{-1}\xi$ along $Y$. This follows by transposing the
two connection matrices acting on vectors and using
$P_t^t=-P_t$, $D_t^t=D_t$. The entries of $A_0,B_0,C_0$ are
constant in the $X$ direction. The two Codazzi expressions
therefore give exactly $r_1,r_2$. For each unit height the only nonzero entry of $K_o$ on
the flat is $-\cos(2t)/16$ on $XX$. Its contribution in~\eqref{eq:14} is
$-\tfrac12\partial_t^2(-\cos(2t)/16)=-\cos(2t)/8$. Thus for $r=(r_1,r_2)^t$,
interpreted as the stacked column, the scalar in~\eqref{eq:30} is
\begin{equation}\label{eq:33}
         \mathcal R=B_0^tG^{-1}B_0-A_0^tG^{-1}C_0-r^tQ^{-1}r
                                     -\tfrac18\cos(2t).
\end{equation}

\smallskip
\noindent\textbf{Evaluation of the minimum.} The two nontrivial blocks of $Q$
in the order $(u_1,v_2),(u_2,v_1)$ have determinants
\[
 \frac{x^4(1+x^2)(5x^2+3)}
 {36(x^2+3)^3(3x^2+1)^2},\qquad
 \frac{x^2(1+x^2)(3x^2+5)}
 {36(x^2+3)^2(3x^2+1)^3}.
\]
Set $z=x^2$. The first block and its covector are
\[
 \begin{pmatrix}
 \frac{(z+1)(7z+3)}{4(z+3)^3}&-\frac{x(z+1)(13z+3)}{12(z+3)^2(3z+1)}\\
 -\frac{x(z+1)(13z+3)}{12(z+3)^2(3z+1)}
 &\frac{z(27z^2+34z+3)}{36(z+3)(3z+1)^2}
 \end{pmatrix},
 \qquad
 \binom{-\frac{x(131z^2+173z+2)}{240(1+z)^{5/2}(z+3)}}
       {\frac{z(145z^2+148z-13)}{360(1+z)^{5/2}(3z+1)}} .
\]
For the second block, express the first matrix and covector
entirely in $x$ using $z=x^2$, and then substitute $1/x$ for $x$.
This gives the matrix and covector for $(u_2,v_1)$. The extrinsic
contribution before subtraction is
\[
          \frac{10543z^4+23348z^3-57398z^2+23348z+10543}
               {57600(1+z)^4}.
\]
More explicitly, if the first block has entries $A,B,B,C$
in row order and covector $(u,v)^t$, put
\[
        L(x)=\frac{Cu^2-2Buv+Av^2}{AC-B^2}.
\]
The term $r^tQ^{-1}r$ in~\eqref{eq:33} equals $L(x)+L(1/x)$.
Subtract this sum and
$\cos(2t)/8=(1-6z+z^2)/(8(1+z)^2)$ from the extrinsic
contribution. On bringing the terms to a common denominator
and canceling common factors we obtain
\begin{equation}\label{eq:34}
 \mathcal R(x)=
 \frac{38385(1+z^8)+856715(z+z^7)+2536278(z^2+z^6)
       +1983605(z^3+z^5)+556914z^4}
      {57600(1+z)^6(3z+5)(5z+3)} .
\end{equation}
All coefficients in the numerator are positive. One can give the exact minimum
as well. If $N(z),D(z)$ denote the numerator and denominator of~\eqref{eq:34},
then for $z>0$ and $w=(1-z)^2/z$ expansion gives
\[
 N(z)-\frac{853}{19200}D(z)
   =z^4\big(539399w^3+4636476w^2+10135424w+905216\big).
\]
Thus $\mathcal R\ge853/19200$ with equality at $z=0$ alone. Adding the two
independent external contributions proves~\eqref{eq:30}. To justify the
endpoint values, observe that~\eqref{eq:13}
extends smoothly on the full marked family by Section~\ref{sub:3.3}. Indeed the
full transverse coordinates of that section stay nonsingular at $c=0,1$, and at
$0<c<1$ their minimized coefficient equals the plane-fiber coefficient by
complement independence. For each endpoint mark, hold its frame and phase fixed and
vary $t$ through regular values. The coefficient agrees with~\eqref{eq:30}
on that arc and hence at its endpoint by continuity. This avoids
inversion of a singular plane-fiber matrix at the endpoint.
\end{proof}

\subsection{A second calculation with all fourteen plane variations}\label{sub:alltilts}
We verify the reduction in Lemma~\ref{lem:diagonal} directly from the
connection. Order the regular frame as $X,Y,N_1,N_2,\widetilde N_1,\widetilde
N_2,E_4,E_5,E_6/\sqrt3$. Write $G_f$ for the full doubled background matrix,
with successive blocks $1/3,1,G,G$ and a three-by-three internal block. Let
$u,v$ range over all seven normal slots, and put $j_1=[X,v],\ j_2=[u,v]$. Let
$H_f$ consist solely of the mixed angular and normal entries in~\eqref{eq:31}
and their transposes, with the two amplitudes $a,b_1$. Use $B$
from~\eqref{eq:20} with radial direction $Y$ and primes denoting
$Y$-derivatives. Set
\[
\begin{aligned}
 A_f&=2B_{G_f}(X,u)+B_{H_f}(X,X),\\
 B_f&=B_{G_f}(X,v)+B_{G_f}(u,Y)+B_{H_f}(X,Y),\\
 C_f&=2B_{G_f}(Y,v)+B_{H_f}(Y,Y).
\end{aligned}
\]
The entire degree-two coefficient for $X+su,Y+sv$, including the correction, is
\[
\begin{aligned}
 &-\tfrac12\big(G_f''(u,u)+2H_f''(X,u)+(a^2+b_1^2)\cos(2t)/4\big)\\
 &-\tfrac32\big(G_f'(u,j_1)+G_f'(X,j_2)+H_f'(X,j_1)\big)\\
 &+\tfrac12\big(G_f(v,[j_1,X])+H_f(Y,[j_1,X])\\
 &\hspace{35mm} +G_f(Y,[j_1,u]+[j_2,X])-G_f(X,[j_1,v])\big)\\
 &-\tfrac34G_f(j_1,j_1)+B_f^tG_f^{-1}B_f-A_f^tG_f^{-1}C_f .
\end{aligned}
\]

Here is why this calculation uses just the indicated entries even though $H_o$
need not be left-invariant. In the derivation of~\eqref{eq:20} for a general
frame metric $G_*$, write $D_x$ for differentiation of its entries along the
constant frame column $x$. The first term becomes
$\tfrac12(D_xD_y+D_yD_x)G_*(x,y)$, and $r^2G_*'',s^2G_*''$ become
$D_x^2G_*,D_y^2G_*$. The derivative term with the bracket becomes
$\tfrac32((D_xG_*)(y,j)-(D_yG_*)(x,j))$ for $j=[x,y]$. In $2B$ the first three
terms become $(D_xG_*)y+(D_yG_*)x-d(G_*(x,y))$, with $d$ denoting the column of
all frame derivatives. These replacements follow from the same three
differentiated and bracket pairings as in~\eqref{eq:20}, using
$D_xD_y-D_yD_x=D_j$.

Now $H_o(X_i,X_j)$ vanishes identically on the regular region. In the second
derivatives of the first variation a single tilt in a differentiating slot
therefore gives zero. A tilt in a metric slot leaves only angular derivatives
of a mixed entry. The bracket starts at order one, so its contribution also
uses only the mixed entries and their angular derivatives. The $X$-derivative
of each such entry is zero. Finally the three initial $B$'s vanish by
parallelism and commutation, so their products need only first derivatives in
the perturbation parameter. This proves the displayed formula. Polarizing in
the sixteen scalar variables $a,b_1,u,v$ gives two identical five-by-five
blocks and the remaining six internal tilts. Each five-by-five block is
\[
 \begin{pmatrix}
 B_0^tG^{-1}B_0-A_0^tG^{-1}C_0-\cos(2t)/8 & r^t\\
 r & Q
 \end{pmatrix}.
\]
The six internal tilts have no coupling to either block and have positive cost
by~\eqref{eq:12} at every regular point. For the decoupling, one can keep the
internal metric block and
its first two $t$ derivatives symbolic. The terms quadratic in $u,v$ respect reflection in the
supporting plane and conjugation.
In the terms linear in $H_f$ the sole bracket involving one tilt is
$[X,v]$ or $[X,u]$. Bracketing with $X$ preserves the internal
subalgebra and each external pair. The mixed entries vanish on the
internal directions. In the last two products the angular variation
of the connection has only external components, while $G_f^{-1}$
is block diagonal. These observations leave precisely the two
displayed blocks.

\section{Invariant phase functions on the zero-diagonal set}\label{sec:7}

Let
\[
       \mathcal Z=\{\mathfrak m\in\mathcal C:\operatorname{diag} A(\mathfrak m)=0\}
\]
denote the marked set where both heights vanish. We use the same symbol for its
preimage on the signed cover. We need smooth $H$-invariant functions even under
reversal. A dot from now on denotes $\partial_\phi$ in~\eqref{eq:24}. Let
$\mathcal P$ be the average under $Z_0$, equivalently under $Z$. All the fields
in~\eqref{eq:25} commute with this average.

\subsection{Lifts of the averages at the endpoints}\label{sub:7.1}

For the three unordered pairs of indices take the data in the following table.
In the table $m,n$ are signed exponents. We use $p_i^{[m]}$
to mean $p_i^m$ for $m\geq0$ and $\overline{p_i}^{\,|m|}$ for $m<0$.
\[
\begin{array}{crrrc}\toprule
 (i,j)&k&m&n&c_{ij}\\\midrule
 (1,2)&2&10&-4&i\\
 (1,3)&6&14&4&1\\
 (2,3)&8&14&10&1
\\\bottomrule
\end{array}
\]
Here $c_{12}=\sqrt{-1}$, the imaginary unit. With this exponent
convention $p_2^{[-4]}$ stands for $\overline{p_2}^{\,4}$ and extends
smoothly at $p_2=0$. Set
\begin{equation}\label{eq:35}
     U_{ij}=\mathcal P\big(e^{ik\phi}p_i^{[m]}p_j^{[n]}\big),\qquad
     f=\operatorname{Im}\sum_{i<j}c_{ij}U_{ij},\qquad
     g_1=\operatorname{Re}\sum_{i<j}c_{ij}U_{ij}.
\end{equation}
Since $m+n=3k$, the common phase in~\eqref{eq:24} cancels. Since $md_i+nd_j=0$,
the functions are invariant under~\eqref{eq:2}. Their averages are independent
of $t$, and invariant under
$Z$ by construction. Since $Y=-Z+\partial_t$, they are also
$Y$-invariant. Reversing $x$ negates the integration variable for
the real rotation, which proves evenness.

\begin{lemma}\label{lem:lifts}
On each of the two submanifolds of $M$ given by $c=1$ and $c=0$
there are smooth $H$-invariant real functions $\varphi,\psi$ whose
pullbacks to the signed marks at that endpoint satisfy
$\mathcal P\varphi=f$ and $\mathcal P\psi=g_1$.
\end{lemma}

\begin{proof}
We use the term \emph{endpoint} for $t\in(\pi/2)\mathbb Z$.
At a fixed endpoint the map that forgets the direction of the
mark need not be one-to-one. We must therefore lift the averages
by functions of the point in $M$ alone. It suffices to do this
separately for each $U_{ij}$. At $t=0$ take the expression inside the average.
Here $q=p$ and the phase is that of $p^3$. The relation $m+n=3k$
gives exactly the transformation law needed for descent.

At $t=\pi/2$ one has
$q=x$, and the independent phases of $p,x$ are compensated in $\phi$ by their
weights $1,2$. For a row with positive exponents take the symmetric complex
$3k$-linear polarization $F$ of $z_i^m z_j^n$. The function $e^{ik\phi}
F(p^{[k]},x^{[2k]})$, with brackets denoting repeated arguments, is a physical
scalar there. Indeed, the two multiplicities $k,2k$ cancel the two phase
changes, and the weight condition $md_i+nd_j=0$ gives $H$-invariance.
Its average is a nonzero multiple of $U_{ij}$. To see the constant, test the
linear identity in $F$ on pure powers of linear functionals, which span the
symmetric tensors. For a pure power of a linear functional $\lambda$, put
$u=\lambda(p)$, $v=\lambda(x)$.

In the variables $u+iv,u-iv$
a real frame rotation acts by opposite weights. In degree $3k$ the
only weight-zero monomial is their product to power $3k/2$.
Thus both averages are multiples of $(u^2+v^2)^{3k/2}$. Evaluate at $(1,0)$.
The relevant integrals are the means of $\cos^k v\,\sin^{2k}v$ and
$\cos^{3k}v$, both positive. Dividing the endpoint scalar by the ratio of these means
gives the desired lift. The ratio is $1/221$ for $k=6$ and
$5/7429$ for $k=8$. For example, the mean of $\cos^{2u}v\,\sin^{2w}v$ is
$(2u)!(2w)!/(4^{u+w}u!w!(u+w)!)$.

For the conjugate row use the physical scalar
\begin{equation}\label{eq:36}
 e^{2i\phi}\sum_{j=0}^{2}a_j\,
          p_1^{6-j}x_1^{4+j}\overline{p_2}^{\,4-j}\overline{x_2}^{\,j},
      \qquad (a_0,a_1,a_2)=(12,186/5,27).
\end{equation}
In every summand of~\eqref{eq:36} the net powers of $p,x$
are $2,4$, respectively. The corresponding total
coordinate weights $10,-4$ also give $H$-invariance. To check the average, use
the variables $p_1\mp i x_1,\overline{p_2}\mp i\overline{x_2}$, of weights
$\pm1$ for the real rotation. Only terms using seven occurrences of each weight
survive. After suppressing $2^{-14}$, the five coefficients indexed by the
number of negative-weight occurrences in the second pair are the columns of
\[
             \begin{pmatrix}
             -8&0&8\\8&20&0\\72&0&24\\8&20&0\\-8&0&8
             \end{pmatrix}.
\]
For instance the entry in row $h=0,\ldots,4$ and column $j=0,1,2$ equals
$(-1)^j$ times the product of the coefficients of $z^{7-h}$ in
$(1+z)^{6-j}(1-z)^{4+j}$ and of $z^h$ in $(1+z)^{4-j}(1-z)^j$. Multiplication
by $(a_0,a_1,a_2)^t$ gives $(120,840,1512,840,120)^t$, the coefficients for
$p_1^{10}\overline{p_2}^{\,4}$. This proves the required identity. Combining
the three scalars with the coefficients $c_{ij}$
and taking imaginary and real parts gives $\varphi,\psi$.
They are even in the signed mark because they descend to the
endpoint submanifolds of $M$.
\end{proof}

\subsection{Euler motion on the zero-diagonal set}\label{sub:7.2}

We first show that $\mathcal Z$ is invariant under the
$W$-flow. In fact for $A\in\mathcal Z$ there are a diagonal unitary matrix
$S_1=\operatorname{diag}(e^{i\theta_j})$ and a real unit vector $n\in S^2$ such
that
\begin{equation}\label{eq:37}
                 A=S_1 [n]_\times S_1^{-1},\qquad
                 [n]_\times v=n\times v.
\end{equation}
To see this, a skew-Hermitian zero-diagonal matrix has determinant
$2i\operatorname{Im}(A_{12}A_{23}A_{31})$. For the moment $A$ this determinant
vanishes, since its
spectrum is $\{i,-i,0\}$. By diagonal phases make two entries on a spanning
tree real. If all three entries are nonzero the product condition makes the
third real. If an entry is zero the remaining graph has no cycle and its
entries can all be made real. A real skew matrix of norm one for
$-\operatorname{tr}/2$ has the indicated form. Moreover $p,x$ can be written
$S_1$ times a real oriented orthonormal pair $p_0,x_0$ in $n^\perp$ with
$x_0=n\times p_0$. Indeed $p$ lies in the complexification of the plane after
applying $S_1^{-1}$. Writing $S_1^{-1}p=u+iv$, the equality $p^*Ap=0$ gives
$2i\,u^t[n]_\times v=0$. On the real plane $n^\perp$ this form
is its signed area form up to sign, so $u,v$ are collinear. A common phase
absorbed into $S_1$ makes it real.

Put $\Lambda=\operatorname{diag}(1,2,3)$. The operator $D$ sends~\eqref{eq:37}
to $S_1[\Lambda n]_\times S_1^{-1}$. Thus along the $W$-motion $S_1$ may be
held fixed, $\phi$ stays fixed, the real frame rotates with angular velocity
$\Lambda n/3$, and
\begin{equation}\label{eq:38}
                             n'=(\Lambda n)\times n/3 .
\end{equation}
The prime here means flow time for $W$. This follows directly by taking
brackets of cross-product matrices and by uniqueness of the differential
equation. This proves that the diagonal phases remain constant and that $A$
stays in $\mathcal Z$. The argument uses a diagonalization at just
one point of the trajectory. Taking the inner product of~\eqref{eq:38} with $n$
and then with $\Lambda n$ proves that both $\sum n_j^2$ and
$\sum \lambda_j n_j^2$ are conserved. The only stationary values of $n$ are the
six points $\pm e_1,\pm e_2,\pm e_3$. On any nonstationary trajectory
$(n_1^2,n_2^2,n_3^2)$ varies on an affine line with direction $(1,-2,1)$, by
the two independent linear conservation equations. It varies on every open time
interval. Indeed, constant squared coordinates would leave only finitely many
choices of signs, hence a constant $n$ by continuity. Uniqueness
in~\eqref{eq:38} would then make the entire trajectory stationary.

\begin{lemma}\label{lem:motion}
For every nonstationary solution of~\eqref{eq:38} the corresponding
$W$-trajectory meets $\{\dot f\ne0\}$ in every open time interval.
\end{lemma}

\begin{proof}
On such a trajectory the three functions~\eqref{eq:35} are
\begin{equation}\label{eq:39}
 \begin{aligned}
        U_{ij}&=
        e^{i(k\phi+m\theta_i+n_{\mathrm{exp}}\theta_j)}
                    P_{ij}(n),
        \\ P_{ij}(n)&=\underset{v\in S^1\subset n^\perp}{\operatorname{avg}}\,
                              v_i^{|m|}v_j^{|n_{\mathrm{exp}}|}.
\end{aligned}
\end{equation}
Here $n_{\mathrm{exp}}$ is the third exponent in the table, to distinguish it
from the unit vector.

The moment $P_{ij}$ is a polynomial in the three squared
coordinates. Its degree along the affine line of~\eqref{eq:38} is exactly
$(|m|+|n_{\mathrm{exp}}|)/2$. For a proof, project a standard real Gaussian
onto $n^\perp$. Its covariance is $I-nn^t$, and the angular moment differs from
its ordinary moment by a positive radial factor depending only on total degree.
The latter moment is the sum over pairings of products of covariance entries,
by differentiating the exponential moment generating function. Each variable
has even exponent, so all resulting powers of each $n_i$ are even. The
highest-degree term is a nonzero constant times
$n_i^{|m|}n_j^{|n_{\mathrm{exp}}|}$, because taking $-nn^t$ from every pair
gives identical terms with the same sign. More explicitly write
$d_*=(|m|+|n_{\mathrm{exp}}|)/2$ and parametrize the line by adding $u\,h$ to a
fixed point in the squared coordinates, where $h=(1,-2,1)$. The coefficient of
$u^{d_*}$ in the Gaussian moment is
\[
 (-1)^{d_*}(2d_*-1)!!\,h_i^{|m|/2}h_j^{|n_{\mathrm{exp}}|/2}\ne0.
\]
Division by the radial moment $2^{d_*}d_*!$ gives the angular moment.

The three degrees are $7,9,12$, all distinct. Write
$\Theta_{ij}=k\phi+m\theta_i+n_{\mathrm{exp}}\theta_j+\arg c_{ij}$
with the exponents of the corresponding row. Along a trajectory
\[
       \dot f=\sum_{i<j} k_{ij}\cos(\Theta_{ij})P_{ij}(n),
       \qquad (k_{12},k_{13},k_{23})=(2,6,8).
\]
Here the angles are fixed, and the dot means $\partial_\phi$. If $\dot f$ vanished on
any open time interval along a nonstationary solution, the line
parameter would sweep out a nondegenerate interval on which this
polynomial vanishes. Comparing its leading coefficients in descending
order forces
\[
       \cos(k\phi+m\theta_i+n_{\mathrm{exp}}\theta_j+\arg c_{ij})=0
               \quad\text{for all three rows}.
\]
On the other hand, the table gives
\[
  7\Theta_{12}-5\Theta_{13}+2\Theta_{23}
     \equiv 7\pi/2\pmod{2\pi}.
\]
The coefficient of $\phi$ is $14-30+16=0$. Those of the three
$\theta$'s are $70-70$, $-28+28$ and $-20+20$, respectively. If all three
cosines vanished, this combination would equal
$(7-5+2)\pi/2=2\pi$ modulo $\pi$, a contradiction.
\end{proof}

\subsection{A second function for stationary axes}\label{sub:7.3}

At a stationary point $n=\pm e_l$ exactly the row omitting
$l$ has nonzero $P_{ij}$. Indeed $v_l=0$ on the averaging circle
in~\eqref{eq:39}, and for the remaining row the average of the
even powers is strictly positive. Denote it by $p_{ij}^*$. The phases
in~\eqref{eq:39} are constant along~\eqref{eq:38}. We need a smooth global real
function $m_0$, invariant under $H,Z,Y$ and reversal, with
\begin{equation}\label{eq:40}
        Wm_0=0\ \text{on }\mathcal Z,\qquad
        m_0=-g_1\ \text{on the axes of }\mathcal Z.
\end{equation}
These identities must hold at every tensor phase.
For representatives of the signed data put
\[
          E_0=\langle DA,A\rangle,\qquad
          \sigma_i=p_i^2+x_i^2 .
\]
The number $E_0$ is intrinsic. Under the common phase change
$(p,x)\mapsto(e^{i\gamma}p,e^{i\gamma}x)$ one has
$\sigma_i\mapsto e^{2i\gamma}\sigma_i$. Thus $|\sigma_i|^2$
is a global function. On $\mathcal Z$ the values of $E_0$ and
$\sigma_i$ in the frame of~\eqref{eq:37} are $\sum\lambda_l n_l^2$ and
$e^{2i\theta_i}(1-n_i^2)$. For each $l$ choose a smooth cutoff $\chi_l(E_0)$
equal to one near $\lambda_l$ and supported on $|E_0-\lambda_l|\le1/4$. The
supports are disjoint. On this part of $\mathcal Z$ and for $i\ne l$,
\[
  \tfrac34\le|E_0-\lambda_i|
          \le 2(1-n_i^2)=2|\sigma_i|.
\]
For the two indices $i,j$ different from $l$ use additional smooth cutoffs in
$|\sigma_i|^2,|\sigma_j|^2$, equal to one for modulus at least $3/8$ and zero
for modulus at most $1/4$. On the support of those cutoffs form
\[
   c_{ij}p_{ij}^* e^{ik\phi}
       (\sigma_i/|\sigma_i|)^{m/2}(\sigma_j/|\sigma_j|)^{n_{\mathrm{exp}}/2}.
\]
All powers are integral, with ordinary inverse powers on
the unit circle. Under the common phase change the two normalized
factors contribute $e^{i(m+n_{\mathrm{exp}})\gamma}$, canceled by
$e^{-3ik\gamma}$ from the phase. The same calculation with
$md_i+n_{\mathrm{exp}}d_j=0$ gives $H$-invariance. Multiply by the cutoffs
including $\chi_l$, sum over the three rows, and take the negative real part.
Extending by zero where appropriate gives $m_0$. The quantities $\sigma_i$ are
unchanged by real frame
rotation or reversal and are independent of $t$. This gives the
remaining symmetries. On $\mathcal Z$ the extra cutoffs are redundant on the
support of $\chi_l$, and the phases and energy are fixed along~\eqref{eq:38}.
This proves~\eqref{eq:40}. In particular $W^2m_0=0$ there by invariance of the
locus. On an axis the single surviving term has real part
$p_{ij}^*\cos\Theta_{ij}$. Thus $\dot f=0$ forces its real part
to vanish, and $|\dot g_1|=k_{ij}p_{ij}^*>0$. Differentiating
$m_0=-g_1$ in the phase variable along this axis gives
\[
                      -\dot g_1\dot m_0=(\dot g_1)^2>0.
\]

\subsection{Averaging along the moment flow}\label{sub:7.4}

Set $b_0=\dot f^2$, $b_*=-\dot g_1\dot m_0$, and denote the flow by $\Phi_t^W$.
There exist $S_*>0$ and $\beta>0$ such that on $\mathcal Z$
\begin{equation}\label{eq:41}
       \bar b_0+\beta b_*>0,\qquad
       \bar b_0=\int_{-S_*}^{S_*}\frac{S_*-|t|}{S_*^2}\,
                              b_0\circ\Phi_t^W\,dt .
\end{equation}
We can take $S_*=1$. Indeed $b_*>0$ on a neighborhood of the compact set of
axes where $b_0=0$. Lemma~\ref{lem:motion} gives $b_0>0$ somewhere in $(-1,1)$
along every nonstationary trajectory. At the remaining axes $b_0>0$ already at
time zero. By continuity the average is strictly positive in both cases. It has
a positive minimum on the compact complement of the first neighborhood. Choose
$\beta>0$ so small that $\beta\sup_{\mathcal Z}|b_*|$ is below half this
minimum, ignoring this bound when the complement is empty. On the first
neighborhood the average is nonnegative and $\beta b_*$ is positive.

Use the same flow on the entire signed marked space and put
\[
 m_1=-\int_{-S_*}^{S_*}\frac{S_*-|t|}{S_*^2}
            \int_0^t(t-v)b_0\circ\Phi_v^W\,dv\,dt .
\]
This is smooth, $H,Z,Y$-invariant and even under reversal, since reversal
conjugates $W$ to $-W$ and the weight is even. To compute $W^2m_1$, write
$B(v)=b_0\circ\Phi_v^W$.
The two integrations by parts in the inner integral give
\[
 \int_0^t(t-v)B''(v)\,dv=B(t)-B(0)-tB'(0),
\]
also for negative $t$. The outer weight has integral one and
first moment zero. We obtain
\begin{equation}\label{eq:42}
                            -W^2m_1=\bar b_0-b_0.
\end{equation}

\section{Smooth tensors with prescribed angular entries}\label{sec:8}

We adapt the extension and moment matching arguments of~\cite[\S7]{LXFin}, with the new functions~\eqref{eq:35}, the sign
condition needed only on $\mathcal Z$, and the time normalization
of~\eqref{eq:25}. The point of the construction is to turn the integrated
inequality
\eqref{eq:41} into a pointwise curvature inequality. At the endpoints a
smooth function of the mark need not be a smooth function of the
underlying point. We explain which angular entries extend and then
solve the correction equation subject to this restriction.

\subsection{Extension at the two endpoints}\label{sub:8.1}

An \emph{angular array} is a symmetric real $2\times2$ matrix of functions
giving the values of a tensor on $X,Y$. It must be even under simultaneous
reversal. On $0<c<1$ the common plane is a section. Thus every smooth array
there extends to a horizontal tensor at $E=I$ by projection to the two
projective directions in the source. We subsequently apply~\eqref{eq:9}.
Explicitly the two source columns are $(U+V)/6,(-U+V)/2$, so an invertible
constant change of basis first gives the array on $U,V$. For a vector $V'$ let
$(u,v)=(C_I^B)^{-1}d\pi V'$.
The desired projection has components
$\operatorname{Re}(x^*u)$ and $\operatorname{Re}(y^*v)$ on the
two source lines. Reversal negates both components. Thus an even
array defines a tensor on the regular region independent of the
chosen sign.

At an endpoint $t_*\in(\pi/2)\mathbb Z$, use signed $Y$-time $s=t-t_*$ from
that endpoint, with the endpoint data fixed. The representatives evolve by
\[
          p(s)=e^{-sA/2}p_*,\qquad q(s)=e^{sA/2}q_* .
\]
The signed direction at a fixed physical endpoint is a unit vector $\omega\in
S^3$ at coincidence and a unit complex number $\omega\in S^1$ at orthogonality.
At coincidence take $p_*=q_*$ and $x_*=\omega\in p_*^\perp$. At orthogonality
choose local representatives $p_*,q_0$ and write $x_*=q_*=\omega q_0$. In the
latter case the phase of $p_*q_*^2$ is compensated by
$e^{i\phi_*}=e^{i\phi_0}\omega^{-2}$. At the fixed representatives the two
split directions then are $\omega q_0,-\bar\omega p_*$. Replacing $(s,\omega)$
by $(-s,-\omega)$ represents the same physical point with both directions
reversed. At orthogonality this uses also the shift $t\mapsto t+\pi$.

For either endpoint the two split directions are real linear injections
$J_1\omega,J_2\omega$ in the respective factors. The product normal coordinate
to the endpoint locus is
\[
              \nu=sJ\omega,\qquad J\omega=(-J_1\omega,J_2\omega)/2 .
\]
At the diagonal this is the anti-diagonal normal. At orthogonality it is normal
to the tangent space
$v^*q_0+p_*^*w=0$ for a tangent pair $v,w$. Indeed the inner
product of $(-\omega q_0,-\bar\omega p_*)/2$ with $(v,w)$
is $-\tfrac12\operatorname{Re}(\omega(v^*q_0+p_*^*w))$. These are linear
isomorphisms onto the normal spaces. The product exponential along this normal
is exactly the displayed pair of representatives. They are Hopf-horizontal, so
the tensor point is obtained by parallel transport for $\theta$ from the
physical endpoint. The split directions are parallel translates along their
projective geodesics. Normal exponential coordinates on the base,
together with this parallel transport in the circle bundle, give a
tubular coordinate system on $M$ near either physical endpoint
submanifold.

It follows that an entry of the form
\begin{equation}\label{eq:43}
                  s^j P_{j+2}(\omega),\qquad j\geq0,
\end{equation}
extends smoothly whenever $P_{j+2}$ is homogeneous real polynomial of degree
$j+2$ in $\omega$, with smooth physical endpoint coefficients. Lower degrees of
the same parity are allowed by multiplying by $|\omega|^2$. For clarity, write
$\mathcal T$ for the symmetric
$(j+2)$-linear polarization of $P_{j+2}$. For a split block $(a,b)$,
let $L_a,L_b$ be real left inverses of $J_a,J_b$ on the corresponding
projective tangent spaces. They can be chosen smoothly as
$(J_a^*J_a)^{-1}J_a^*$ and likewise for $b$. If $\widehat u,\widehat v$ are the
corresponding input
components transported back along the normal geodesic, use
\[
   \mathcal T\bigl(\underbrace{J^{-1}\nu,\ldots,J^{-1}\nu}_{j},
                  L_a\widehat u,L_b\widehat v\bigr).
\]
On the two split directions the last two arguments are both
$\omega$, and $J^{-1}\nu=s\omega$. This gives exactly~\eqref{eq:43}. For a
mixed block add its transpose, with the input components interchanged. This
construction is smooth even for $\nu=0$.

The three split blocks are independent. Use the constant change of basis above, local partitions of unity
on physical endpoints and the horizontal lift rule. These constructions are
independent of $\tau$. Finally average any extension over $H$ when the
prescribed array is invariant. The entries are unchanged under this averaging.

\subsection{The first angular array}\label{sub:8.2}

Choose a smooth nonnegative function $\zeta(t)$ of period $l=\pi/2$, symmetric
about each arc midpoint, of mean one on each arc, supported away from the
endpoints. Use a small fixed $\kappa>0$ and define
\begin{equation}\label{eq:44}
 \begin{gathered}
                m=(\beta/\kappa)m_0+m_1,\\
 h_{11}=\kappa g_1+Z^2v,\qquad h_{12}=f+ZYv,\\
 h_{22}=\zeta m+Y^2v,\qquad \mathcal P v=0 .
 \end{gathered}
\end{equation}
For any such $v$ these entries satisfy the two identities
\begin{equation}\label{eq:45}
                 Zh_{2j}=Yh_{1j}\qquad(j=1,2).
\end{equation}
Indeed $Z,Y$ commute and $f,g_1,m$ are invariant under both, while $Z\zeta=0$.

To choose $v$, near each endpoint use $v=v_0+s v_1$, with the coefficients kept
constant along the signed $Y$-arcs and specified on the endpoint by
\[
 Z^2v_0=\kappa(\psi-g_1),\qquad Zv_1=\varphi-f,\qquad
               \mathcal P v_0=\mathcal P v_1=0.
\]
The right sides have zero mean by Lemma~\ref{lem:lifts}. For any such mean-zero
$u$ a smooth inverse of $Z_0$ is
\[
       \mathcal I u=\frac1{2\pi}\int_0^{2\pi}
                 (s-\pi)\,u\circ\Phi_s^{Z_0}\,ds .
\]
Indeed integration by parts gives $Z_0\mathcal Iu=u$, and its average is zero.
Thus use $2\mathcal I$ for $Z^{-1}$. The resulting local $v$ is even under
reversal since $Z$ reverses sign and $s$ does too. Use even cutoffs equal to
one near the endpoints with disjoint supports away from the support of $\zeta$,
and extend by zero elsewhere. Since $Y,Z$ commute, the mean-zero requirement is
preserved. All these constructions preserve $H$-invariance.

Near an endpoint the entries in~\eqref{eq:44} become exactly
\begin{equation}\label{eq:46}
                       (\kappa\psi+s Z\varphi,\ \varphi,\ 0).
\end{equation}
In deriving this formula we have used that $Yv=v_1$,
$Y^2v=0$ and $Z^2v_1=Z(\varphi-f)=Z\varphi$ near the endpoint,
with the endpoint data extended constantly along $Y$.
At the endpoint the velocity of the $Z$-motion in the two factors
is $(J_1\omega,J_2\omega)/2$. Its Hopf lift has zero phase speed
for $\theta$. Since $\varphi$ is a function on the endpoint
submanifold, $Z\varphi$ is real linear in $\omega$. In~\eqref{eq:43} the constant terms can be
represented by polynomials
of degree two after multiplication by $|\omega|^2$. The term
$sZ\varphi$ is represented by $s$ times a polynomial of degree
three after the same multiplication. We therefore obtain an
extension near each endpoint. Patching it to the regular extension
by a partition of unity preserves the angular entries, since both
extensions realize the same entries on the overlap. Let $H_c$ be any resulting
$H$-invariant horizontal tensor at $E=I$. Its entries after~\eqref{eq:9} are
always~\eqref{eq:44}.

Because $Z$ and $Y$ commute, differentiating the two
identities in~\eqref{eq:45} gives
$Z^2 h_{22}=ZYh_{12}=Y^2h_{11}$. Thus $\mathcal G_{Z,Y}h=0$.
Expanding the first argument of $\mathcal G$ now gives
\begin{equation}\label{eq:47}
                \mathcal G_{Z+\epsilon W,Y}h
                           =-\tfrac12\epsilon^2 W^2 h_{22}.
\end{equation}
In fact the linear coefficient is $W(Yh_{12}-Zh_{22})=0$. This cancellation
permits the choice of scale at the end.

\subsection{The second angular array and a pointwise inequality}\label{sub:8.3}

For an angular array define
\[
                 \mathcal F(h)=\dot h_{12}^{\,2}-\dot h_{11}\dot h_{22}.
\]
\begin{proposition}\label{prop:angular}
For sufficiently small fixed $\kappa>0$ there is an
$H$-invariant smooth horizontal tensor $K_c$ at $E=I$ whose angular
array $k$ satisfies
\begin{equation}\label{eq:48}
       P_c=\mathcal F(h)-W^2h_{22}+\mathcal G_{Z,Y} k
                             >0\quad\text{on }\mathcal Z .
\end{equation}
The left side defines a smooth function on the entire marked family.
\end{proposition}

\begin{proof}
Let $B_c=\mathcal F(h)-W^2h_{22}$. Averaging in $Z$ and integrating by parts gives
\begin{equation}\label{eq:49}
 \mathcal P B_c=b_0-\kappa\zeta\,\dot g_1\dot m
             -\zeta W^2m+\tfrac12Y^2 A_c,\qquad
 A_c=\mathcal P[(Z\dot v)^2].
\end{equation}
Indeed $\mathcal P v=0$ and the averaging operator commutes with
$Z,Y,W,\partial_\phi$. Thus every term linear in a derivative of $v$ averages
to zero, since its coefficient is $Z$-invariant. For $u=\dot v$,
\[
  \mathcal P[(ZYu)^2-(Z^2u)(Y^2u)]
       =\mathcal P[(YZu)^2+(Zu)Y^2(Zu)]
       =\tfrac12Y^2\mathcal P[(Zu)^2].
\]
At either endpoint $Z\dot v=Z\dot v_0=O(\kappa)$, whereas $YZ\dot v=Z\dot
v_1=O(1)$. Hence $A_c=O(\kappa^2)$ and $YA_c=2\mathcal P[(Z\dot v)(YZ\dot
v)]=O(\kappa)$ there. For either affine weight $w(s)=1$ or $w(s)=s-l/2$ the
last term in~\eqref{eq:49} contributes
\[
 \tfrac12\int_0^l w(s)\,Y^2 A_c\,ds
       =\tfrac12[w\,YA_c-w' A_c]_0^l=O(\kappa)
\]
on each $Y$-arc. This bound uses only endpoint values, even if the second
derivative in the interior is large.

On $\mathcal Z$, and only there as needed,~\eqref{eq:40}--\eqref{eq:42} give
\[
       -\kappa\dot g_1\dot m-W^2m
          =\beta b_*-\kappa\dot g_1\dot m_1+\bar b_0-b_0 .
\]
These quantities are constant on each $Y$-arc. Since $\zeta$ has mean one and
is symmetric, the mean of $\mathcal P B_c$ on such an arc is $\bar b_0+\beta
b_*+O(\kappa)$ and the centered first moment is $O(\kappa)$, uniformly on
$\mathcal Z$. The constants implicit in these estimates are independent of
$\kappa$ as $\kappa\downarrow0$. In particular $m_1$ is fixed and
the apparent $1/\kappa$ term disappears from $W^2m$ on $\mathcal Z$.

Choose a positive constant $h_*$ below one quarter of the minimum
in~\eqref{eq:41}, and choose $\kappa>0$ sufficiently small so that all means on
$\mathcal Z$ exceed $2h_*$. On every arc, including those outside $\mathcal Z$,
form
\[
                  P_c=h_*+\big(A_*+B_*(s-l/2)\big)\zeta(s) .
\]
Here $s$ measures time from the beginning of the arc. More explicitly,
\[
 A_*=\frac1l\int_0^l\mathcal P B_c\,ds-h_*,
 \qquad
 B_*=\frac{\int_0^l(s-l/2)\mathcal P B_c\,ds}
            {\int_0^l(s-l/2)^2\zeta(s)\,ds}.
\]
The denominator is positive. The coefficients are held constant along the arc.
The two moments of $P_c$ agree exactly with those of $\mathcal P B_c$. On
$\mathcal Z$, $A_*$ is bounded below by a positive constant and
$B_*=O(\kappa)$. After decreasing $\kappa$ once more we have
$|B_*|l/2<h_*$ there. Since $A_*>h_*$ and $\zeta\geq0$, this gives
$P_c\geq h_*$ on $\mathcal Z$. The integrals defining the two
coefficients depend smoothly on the initial mark, and $\zeta$
vanishes near the endpoints. Thus $P_c$ is globally smooth. It is invariant
under $Z,H$, and compatible with reversal since the centered moment changes
sign. It is constant near both endpoints.

It remains to solve $\mathcal G_{Z,Y}k=P_c-B_c$. By~\eqref{eq:46}, near each
endpoint $B_c=\dot\varphi^2$ with $s$ measured in signed time from that
endpoint. Set $k_{11}^{(0)}=s^2(\dot\varphi^2-h_*)$ times an even cutoff equal
to one near zero. The coefficient is a smooth scalar on the endpoint bundle
since phase rotation acts there. This entry extends by~\eqref{eq:43}. The
remainder
\[
             r=P_c-B_c+\tfrac12Y^2 k_{11}^{(0)}
\]
vanishes near each endpoint. Moreover $\mathcal P r$ has zero mean and zero
first moment on each arc, because $k_{11}^{(0)}$ and its first derivative
vanish at both ends. With $s\in[0,l]$ measured from the initial endpoint, put
\[
        k_{11}^{(1)}(s)=-2\int_0^s(s-v)\,\mathcal P r(v)\,dv.
\]
Near the beginning of the arc the integrand is zero throughout the interval of
integration. Near the end we can replace the upper limit by $l$, since the
integrand vanishes there. The result is a linear combination of the two
vanishing moments. Thus the function is zero in neighborhoods of both
endpoints. Use
\[
         k_{11}=k_{11}^{(0)}+k_{11}^{(1)},\qquad
         k_{12}=0,\qquad k_{22}=-2Z^{-2}(r-\mathcal P r).
\]
The last entry uses $Z^{-2}=(2\mathcal I)^2$ on the
mean-zero functions. It is supported away from the endpoints,
since $Z$ preserves the value of $t$ and $r$ vanishes for all
marks sufficiently close to either endpoint. Indeed $-\tfrac12Y^2k_{11}^{(1)}=\mathcal P r$ and
$-\tfrac12 Z^2k_{22}=r-\mathcal P r$. Adding the term from
$k_{11}^{(0)}$ gives precisely $P_c-B_c$. All entries extend
smoothly. If necessary average over reversal on the signed cover.
Both $Z$ and $Y$ change sign, so $\mathcal G_{Z,Y}$ commutes
with this averaging and the right side is unchanged. Extend them as in
Section~\ref{sub:8.1} to an $H$-invariant horizontal tensor $K_c$. This
proves~\eqref{eq:48}.
\end{proof}

\section{The short circle and the minimum over all planes}\label{sec:9}

\subsection{Estimate for an angular variation}\label{sub:9.1}

The following estimate is an adaptation of the small-fiber estimate
in~\cite[\S3.3]{LXFin}, in our normalization. We include the proof to check the
large vertical velocities in~\eqref{eq:12}.

\begin{lemma}\label{lem:small}
 On the common family for $2g_{\tau,I}$, let $H_1$ be a horizontal tensor whose
components in fixed base coordinates with the phase variable are smoothly
bounded independently of $\tau$. Suppose that its entries $h'$ on $X,Y$
satisfy~\eqref{eq:45}. Write $A_\tau(H_1)$ for the coefficient in~\eqref{eq:13}
for the variation $sH_1$ alone. Then
\begin{equation}\label{eq:50}
                        A_\tau(H_1)=\frac{\mathcal F(h')}{8\tau}+O(1)
\end{equation}
uniformly on the marked family. The bound is uniform for smoothly bounded
families of such tensors.
\end{lemma}

\begin{proof}
 Use a local basic horizontal frame given by~\eqref{eq:8}.
As in Section~\ref{sub:3.1}, $V_\phi$ denotes the generator of
phase rotation at unit angular speed. The horizontal metric is basic and independent of $\tau$. The horizontal fields
commute with $V_\phi$. On fixed vertical velocities
\[
                  (2g_{\tau,I})(V_\phi,V_\phi)=2\tau+O(\tau^2)
\]
with all derivatives. Indeed, inverting~\eqref{eq:7} gives
\[
 g_{\tau,I}(U,W')=g_\tau(U,W')
             -\langle(I+\mu\rho)^{-1}\mu U,\mu W'\rangle.
\]
The two vertical moments are $O(\tau)$ and the inverse stays smooth. Indeed
$\mu\rho$ is positive semidefinite and extends smoothly to $\tau=0$ on the
fixed Lie algebra, so $I+\mu\rho$ is still invertible there. Thus the only
unbounded inverse entry is the vertical one. The connection and its spatial
derivatives in this frame are bounded. In the Koszul formula for a horizontal
pair with last argument $V_\phi$ the vertical derivative of the horizontal metric is
zero, and the vertical bracket pairing has size $O(\tau)$. Raising its index
costs only $O(1/\tau)$. For example, $\nabla_{V_\phi}V_\phi
=-\tfrac12\operatorname{grad}|V_\phi|^2$ is horizontal and
$O(\tau^2)$. For a basic horizontal $B$ one also has
$\nabla_B V_\phi=O(\tau)$ in the fixed frame. Its horizontal pairings use a vertical
bracket pairing, and its vertical pairing is $B|V_\phi|^2/2=O(\tau^2)$. These
estimates hold with derivatives.

Choose a local parametrized common flat with its parallel columns
$X_1=X,X_2=Y$. Let $L_{ij}$ denote the derivative of its second fundamental
form under addition of $sH_1$. Rotating the phase gives a family of such flats
with columns commuting with $V_\phi$. The field $V_\phi$ remains normal to the fixed
surface since $H_1$ is horizontal. The dependence of the marked flat on the
phase gives a local three-dimensional immersion, because $X,Y$ project to
independent base vectors and $V_\phi$ is vertical. Thus the commutations with $V_\phi$
used here remain valid at both endpoints, where the common plane need not
extend as a section over the base. The lowered Koszul formula then gives
\[
                    (2g_{\tau,I})(L_{ij},V_\phi)=-\dot h'_{ij}/2.
\]
The terms with the brackets of $V_\phi$ and the angular fields vanish, and the
derivative of the initially zero second fundamental form introduces no extra
projection term. All lowered components of $L_{ij}$ are bounded. This follows
from the lowered connection variation formula
\[
  2g(S(B,C),D)=(\nabla_BH_1)(C,D)+(\nabla_CH_1)(B,D)
                                      -(\nabla_DH_1)(B,C),
\]
where $g=2g_{\tau,I}$ and $S$ is the derivative of the connection. The tangential projection uses a uniformly invertible
angular Gram matrix. In fact \eqref{eq:7} and the moments $A/3,0$ of
the source columns give the matrix $\operatorname{diag}(1/3,1)$
after doubling, at all marks including both endpoints. The
induced metric on the flat and its first two angular derivatives give a bounded
intrinsic second-order numerator. By the Gauss equation the remaining quadratic
term is
\[
        |L_{12}|^2-\langle L_{11},L_{22}\rangle
                  =\frac{\mathcal F(h')}{4g(V_\phi,V_\phi)}+O(1)
                  =\frac{\mathcal F(h')}{8\tau}+O(1).
\]

\smallskip
\noindent\textbf{Effect of transverse minimization.}
For the loss in~\eqref{eq:13} the only possible unbounded argument in a
transverse derivative is the vertical velocity $V_\phi/\tau$ of a unit momentum. In
fact $C_I(V_\phi/\tau)=V_\phi/\tau+O(1)$. On fixed smooth velocities the metric
derivative of the covariant curvature tensor, together with its spatial
derivatives, is bounded. Indeed put $S^\flat(A,B,C)=g(S(A,B),C)$. By the
lowered connection formula $S^\flat$ and its spatial derivatives are bounded.
Differentiating the definition of curvature and using $\nabla g=0$ gives
\[
 \begin{aligned}
 \mathcal R'(A,B,C,D)
    ={}&H_1(R(A,B)C,D)\\
       &+(\nabla_A S^\flat)(B,C,D)-(\nabla_B S^\flat)(A,C,D).
 \end{aligned}
\]
Every term here is bounded in the fixed frame. When taking one transverse derivative at a central flag,
all source momenta are initially zero. A derivative with respect
to the point or an ordinary horizontal component differentiates
smooth bounded columns. Differentiating a momentum inserts just
one copy of $V_\phi/\tau+O(1)$. It remains to estimate this
one vertical argument.

For one vertical argument differentiate Codazzi on the fixed flat. Put
$\ell_{ij}=g(L_{ij},\cdot)$. The background second fundamental form and the
curvature vector on three tangent inputs vanish. For the covariant curvature
derivative $\mathcal R'$ the result is
\[
 \begin{aligned}
 \mathcal R'(X_i,X_j,X_k,V_\phi)
     &= Z_i(\ell_{jk}(V_\phi))-Z_j(\ell_{ik}(V_\phi))
            -\ell_{jk}(\nabla_{X_i}V_\phi)+\ell_{ik}(\nabla_{X_j}V_\phi)\\
     &=-\tfrac12\partial_\phi(Z_i h'_{jk}-Z_j h'_{ik})+O(\tau)
       =O(\tau),
 \end{aligned}
\]
where $(Z_1,Z_2)=(Z,Y)$. The terms containing $\nabla_{X_i}V_\phi$ are $O(\tau)$
by the preceding estimates for the connection and the lowered
forms $\ell_{jk}$. The term with $\partial_\phi$ vanishes by
\eqref{eq:45}. Curvature symmetries cover any placement of the
vertical argument. Thus even $V_\phi/\tau$
contributes a bounded mixed derivative. The covector $b$ in~\eqref{eq:13} is
bounded, and~\eqref{eq:12} supplies a uniformly bounded inverse transverse
Hessian. In applying~\eqref{eq:12}, the change from $C_IU,C_IV$ to $X,Y$ has
determinant $1/6$ and the metric is doubled. This multiplies the numerator and
its transverse quadratic form by the constant $2/36$, independent of $\tau$.
Thus the minimization loss is $O(1)$, proving~\eqref{eq:50}.
\end{proof}

We need the cross term with $H_o$. Its angular block is identically zero,
so~\eqref{eq:45} holds and the polarization of $\mathcal F$ between $H_o$ and
$H_c$ vanishes. Apply~\eqref{eq:50} to $H_o+H_c$ and $H_o-H_c$. The cross term
in the quadratic form $A_\tau$ is $O(1)$. Lemma~\ref{lem:diagonal} computes the
full term for $H_o,K_o$, including its bounded part.

\subsection{Choice of the parameters and proof of the theorems}\label{sub:9.2}

\begin{proof}[Proof of Theorem~\ref{invariant}]
For positive parameters $\gamma,\tau,b,\epsilon$ put
\begin{equation}\label{eq:51}
 \begin{gathered}
       E=I+\epsilon D,\qquad s=\frac{\epsilon^2\sqrt{8\tau}}{2\gamma},\\
       g=\widehat g_{\epsilon,b}
          +s\big(H_o+\gamma\sqrt{8\tau}\,H_c\big)^E
          +s^2\big(K_o+\gamma^2 K_c\big)^E .
 \end{gathered}
\end{equation}
All the transported tensors use~\eqref{eq:9}. We first choose $\gamma$, then
$\tau$, then $b$, and finally $\epsilon$. They are fixed before passing to the
other manifolds.

On the signed common marks the linear curvature term of the first variation,
including its amplitude, is exactly
\begin{equation}\label{eq:52}
     -\frac{s\gamma\sqrt{8\tau}\,\epsilon^2}{2}\,W^2h_{22}
                        =-s^2\gamma^2 W^2 h_{22}.
\end{equation}
Indeed the common columns remain parallel for~\eqref{eq:27}, the angular block
of $H_o$ vanishes, and~\eqref{eq:47} applies. Consider minimization on the
common transverse disks for the background~\eqref{eq:27}. At every fixed
$\tau,b$ in the indicated range their center is a critical zero of the
background and the transverse Hessian stays positive as $\epsilon\to0$. We
spell out the uniform minimization, since the first-order term in $s$ is small
but can be nonzero when $\epsilon\ne0$.

For a moment regard $s$ and $\epsilon$ as independent. In each source chart let
$\zeta$ be the transverse coordinate of Section~\ref{sub:3.3}, using the
constant basis change of Section~\ref{sec:5} at the center. For fixed
$\gamma,\tau$ write the numerator as $N(\zeta,s)$, retaining its smooth
dependence on $\epsilon,b$ and the central mark. Its Taylor expansion in
$\zeta,s$ at zero is
\[
 N(\zeta,s)=sL+\zeta^t Q\zeta+2s d^t\zeta+s^2 c_2
                      +O\big((|\zeta|+|s|)^3\big),
\]
where $L$ is the linear coefficient in~\eqref{eq:52} before multiplication by
$s$. The terms of degrees zero and one in $\zeta$ at $s=0$ vanish by
Section~\ref{sub:5.2}. The matrix $Q$, vector $d$ and scalar $c_2$ vary
smoothly with $\epsilon,b$ and the mark. On finitely many relatively compact
charts covering the signed marks, $Q$ has a common positive lower bound for
sufficiently small $b,\epsilon$. On smaller disks and for small $s$ the Hessian
in $\zeta$ therefore remains positive. The implicit function theorem, or
differentiating the critical point equation at $s=0$, gives the unique minimum
at
\[
                  \zeta_*=-sQ^{-1}d+O(s^2).
\]
Its value is $sL+s^2(c_2-d^t Q^{-1}d)+O(s^3)$. The remainders are uniform for
the parameters in these compact chart ranges at fixed $\gamma,\tau$. In
particular there is no division by a quantity that degenerates as
$b,\epsilon\to0$.

Now impose~\eqref{eq:51}. The term $sL$ is exactly~\eqref{eq:52}, and
$O(s^3)/s^2$ tends uniformly to zero. The expression $c_2-d^tQ^{-1}d$ first
tends to its value at $\epsilon=0$ for fixed $b$, then to its value at
$\epsilon=b=0$. At the latter parameters the linear coefficient vanishes
identically on the common family. We can therefore use~\eqref{eq:13} with any
of the complements in Sections~\ref{sec:6} and~\ref{sub:9.1}.

At $\epsilon=b=0$ the two second-order tensors contribute
through~\eqref{eq:14}. More explicitly, the $H_o,K_o$ terms give~\eqref{eq:30}.
By~\eqref{eq:50} the $H_c$ term gives $\gamma^2\mathcal F(h)+O_\gamma(\tau)$,
and $K_c$ gives $\gamma^2\mathcal G_{Z,Y}k$. The mixed term is
$O_\gamma(\sqrt\tau)$. Combining these terms with~\eqref{eq:52} gives the
expression
$P_c$ of Proposition~\ref{prop:angular} multiplied by $\gamma^2$. On each disk the result is
\begin{equation}\label{eq:53}
 \begin{aligned}
 \frac{\min N_g}{s^2}
    ={}&(a^2+b_1^2)\,\mathcal R(\tan(t/2))+\gamma^2P_c\\
       &+R_\tau+R_b+R_\epsilon .
 \end{aligned}
\end{equation}
The three remainders satisfy
\[
  \begin{aligned}
   \|R_\tau\|_\infty&=O_\gamma(\sqrt{\tau})
       &&\text{as }\tau\downarrow0,\\
   \|R_b\|_\infty&=o_{\gamma,\tau}(1)
       &&\text{as }b\downarrow0,\\
   \|R_\epsilon\|_\infty&=o_{\gamma,\tau,b}(1)
       &&\text{as }\epsilon\downarrow0.
  \end{aligned}
\]
The suprema are taken over the finitely many compact parts of the
mark charts. More explicitly, put
$J_{\epsilon,b}=c_2-d^t Q^{-1}d$ at fixed $\gamma,\tau$.
Then $R_b=J_{0,b}-J_{0,0}$ and
$R_\epsilon=J_{\epsilon,b}-J_{0,b}+O(s)$. The $O(s)$ term comes
from the cubic Taylor remainder divided by $s^2$.
The bound for $R_\tau$ follows from Lemma~\ref{lem:small}
and polarization at $\epsilon=b=0$.
In~\eqref{eq:53} use the representative $0\leq t\leq\pi/2$ of each common arc.
The minimum refers to the transverse variables, with the central mark fixed.

It remains to choose the parameters in the indicated order.
\begin{enumerate}
\item The first term in~\eqref{eq:53} is at least
$(853/19200)|\operatorname{diag}A|^2$ and vanishes exactly on $\mathcal Z$,
by~\eqref{eq:34}. On a neighborhood of $\mathcal Z$ the smooth function $P_c$
is strictly positive. On the compact complement the first term has a positive
lower bound and $P_c$ is bounded. If the first term has lower bound $\mu>0$
on this complement, choose $\gamma>0$ so that
$\gamma^2\|P_c\|_\infty<\mu/2$. When the complement is empty any
$\gamma>0$ will do. In either case the sum of the two main terms
has a strictly positive minimum $\rho$.
\item With this $\gamma$ fixed, take $0<\tau\leq1/100$ small enough
that $\|R_\tau\|_\infty<\rho/4$. Section~\ref{sub:positive-fiber}
ensures positivity of both corrected coefficients at $\mathcal D$.
\item Fix $b>0$ small enough that $\|R_b\|_\infty<\rho/4$, the
transverse Hessian at $\mathcal C$ is positive, and $\widehat g_{0,b}$ has
strictly positive curvature off $\mathcal C$ as proved in
Section~\ref{sub:5.2}.
\item With these choices fixed, take $\epsilon>0$ sufficiently small. Require $\|R_\epsilon\|_\infty<\rho/4$. The metric remains positive definite by convergence to
$\widehat g_{0,b}$. The interiors of the small source disks, as their centers
vary, cover a fixed open neighborhood of $\mathcal C$ by the coordinate
description of Section~\ref{sub:3.3}. We can fix this neighborhood before the
final choice of $\epsilon$. Every plane in it now has strictly positive
numerator since even the minimum on its transverse disk is at least
$s^2\rho/4$. On the compact complement positivity persists by smooth
convergence, using the positivity in step 3. The identifications by $C_E$ vary
smoothly and cover every plane.
\end{enumerate}

The operators $I+\epsilon D$ commute with the adjoint action of the
circle~\eqref{eq:2}. The tensors of Section~\ref{sec:4} are
$\mathrm{SU}(3)$-invariant, those of Section~\ref{sec:6} are invariant
under~\eqref{eq:2}, and the tensors of Section~\ref{sec:8} have invariant
extensions. Thus~\eqref{eq:51} is $H$-invariant and has strictly positive
sectional curvature on every two-plane.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Fix this metric $g$ on $X_{1,2}$. Proposition~\ref{prop:quotients}
gives the same $\delta=m_g/(4M_g)$ for all sufficiently large
$r$ in~\eqref{eq:1}. Proposition~\ref{prop:topology} identifies their
homotopy type and separates their homeomorphism types. All the
choices made in constructing $g$ precede the choice of $r$.
\end{proof}

\section{Numerical bounds for the pinching and the index}\label{sec:effective}

\begin{proposition}\label{prop:numerical}
In Theorem~\ref{main} one may take
\[
             \boxed{\delta=10^{-10^{14}},\qquad r_0=10^{10^{14}}.}
\]
The first integer $r>r_0$ in the progression~\eqref{eq:1} is
$10^{10^{14}}+81$.
\end{proposition}

These bounds are sufficient for the construction. We have made no
attempt to optimize the pinching or the threshold. Put
\begin{equation}\label{num:scale}
 \mathsf B=10^{10^7},\qquad \mathsf T=\mathsf B^{10000},
 \qquad \Delta=\mathsf T^{-1000}=10^{-10^{14}}.
\end{equation}
To explain the exponents, recall from Section~\ref{sub:2.1} that the
quotient slope is $6/r$. For the metric constructed below we will show
\[
 m_g\ge\mathsf T^{-400},\qquad M_g\le\mathsf T^{10},\qquad
 L_g\le 10^7\mathsf T^{30}\quad\text{on }[-1/4,1/4].
\]
Thus $r>\Delta^{-1}$ ensures that the curvature changes by at most
$m_g/2$, and rescaling gives a lower bound of at least $\Delta$.
Sections~\ref{sub:num-average}--\ref{sub:num-all} establish the first
two estimates, starting with the phase average on $\mathcal Z$ and
ending with a bound on all two-planes. Section~\ref{sub:num-quotient}
proves the slope estimate and gives the rescaling explicitly.

We choose the parameters as follows.
\begin{equation}\label{num:choices}
 \begin{aligned}
  S_*&=1,& \beta&=10^{-3000},& h_*&=10^{-3100},& \kappa&=10^{-4000},\\
  \gamma&=\mathsf B^{-6},&\tau&=\mathsf B^{-100},&
  b&=\mathsf T^{-30},&\epsilon&=\mathsf T^{-90}.
 \end{aligned}
\end{equation}
All these choices precede the choice of $r$. In the next two
subsections $s$ denotes time along a $Y$-arc, as in Section~\ref{sec:8}.
From Section~\ref{sub:num-taylor} onward $s$ denotes the metric
amplitude in~\eqref{eq:51}.

\subsection{A lower bound for the phase average}\label{sub:num-average}

In Section~\ref{sub:7.3} take the energy cutoffs equal to one for
$|E_0-\lambda_l|\le 1/8$. Use the other plateau and support conditions
there. All cutoffs between two plateaus take values in $[0,1]$.
For the three rows in their original order the numbers $p_{ij}^*$ are
\[
          \frac9{2048},\qquad\frac{143}{65536},\qquad
          \frac{273}{4194304}.
\]
These follow from the even trigonometric moments in
Lemma~\ref{lem:lifts}. In particular $k_{ij}p_{ij}^*>10^{-4}$ in each row.
We claim that
\begin{equation}\label{num:average}
              \bar b_0+\beta b_*\ \ge\ 10^{-3010}
                         \quad\text{on }\mathcal Z .
\end{equation}

Along~\eqref{eq:38} the real frame has angular speed at most one.
The three monomials in~\eqref{eq:39} have degree at most $24$, with
each coordinate of modulus at most one. By differentiating the products
and averaging we have
\[
  |\dot f|,|\dot g_1|\le16,\qquad |W\dot f|\le 24\cdot16<10^3,
        \qquad |b_*|\le 10^3 .
\]
For the last inequality use the disjoint energy supports in $m_0$.

Suppose first that the second largest of the $|n_j|$ is less than
$10^{-12}$. The distance to some $\pm e_l$ is at most $3\cdot10^{-12}$.
The shortest rotation carrying that axis to $n$ moves each vector of
the corresponding unit circle by at most this distance. Keeping the
phases in~\eqref{eq:39} fixed, the errors in $\dot f,\dot g_1$ relative
to the axis are therefore less than $10^{-8}$. For the row omitting
$l$ write $a_*=k_{ij}p_{ij}^*$ and $\Theta=\Theta_{ij}$. The energy
cutoff is one, so $\dot m_0=a_*\sin\Theta$ exactly. If
$|\sin\Theta|\ge1/2$, then
\[
        b_*\ge |a_*\sin\Theta|(|a_*\sin\Theta|-10^{-8})>10^{-9}.
\]
Otherwise $|\dot f|>10^{-5}$ at time zero. It stays above
$10^{-5}/2$ for $0\le t\le10^{-9}$, so $\bar b_0>10^{-22}$.
These estimates give~\eqref{num:average} in both cases.

Now suppose the second largest modulus is at least $10^{-12}$.
During $0\le t\le10^{-14}$ the two initially largest moduli stay
above $1/2$ and $10^{-12}/2$, respectively, since $|n'|\le1$.
By~\eqref{eq:38} the remaining coordinate has derivative of fixed
sign and absolute value at least $10^{-14}$. Its range has length
at least $10^{-28}$. Squaring an interval of length $d$ gives an
interval of length at least $d^2/4$. The direction $(1,-2,1)$ for
the squared coordinates therefore shows that $u=n_1^2$ traverses
an interval of length at least $10^{-56}/8>10^{-60}$.

Write the squared coordinates as $a_j+h_j u$, where
$h=(1,-2,1)$ and $|a_j|\le3$. For a polynomial let $\|\cdot\|_1$
be the sum of the absolute values of its coefficients.
The polynomials $P_{ij}$ of~\eqref{eq:39}, now viewed as functions
of $u$, have degrees $d=7,9,12$ and satisfy
\[
          \|P_{ij}\|_1\le 6^{12}<10^{10},\qquad
          |[u^d]P_{ij}|\ge\binom{2d}{d}4^{-d}\ge 1/25 .
\]
Indeed each pairing in the Gaussian calculation of
Lemma~\ref{lem:motion} has diagonal factors $1-n_i^2$ and an even
number of factors $-n_i n_j$. After pairing the latter factors,
the coefficient norm is at most $6^d$. The number of pairings
divided by the radial moment is $\binom{2d}{d}4^{-d}\le1$.
The leading term computed there gives the other inequality.

Let $F(u)=\sum k_{ij}\cos\Theta_{ij}\,P_{ij}(u)=\dot f$.
If $|F|<10^{-900}$ throughout this interval, interpolate at thirteen
equally spaced points in a subinterval of length $10^{-60}$.
The separation is at least $10^{-62}$ and the points lie in $[0,1]$.
Each Lagrange numerator has coefficient norm at most $2^{12}$.
Consequently
\[
       \|F\|_1\le 13\cdot 2^{12}10^{62\cdot12}10^{-900}<10^{-150}.
\]
Removing the leading polynomial multiplies the remaining norm by
at most $1+25\cdot10^{10}$. In descending order of degree this
gives $|k_{ij}\cos\Theta_{ij}|\le
25(1+25\cdot10^{10})^2\,10^{-150}<10^{-2}$ for all three rows.
Each angle would be within $1/50$ of $\pi/2$ modulo $\pi$. The
combination $7\Theta_{12}-5\Theta_{13}+2\Theta_{23}$ would be within
$14/50$ of zero modulo $\pi$, whereas it is $\pi/2$ modulo $\pi$.
This contradiction gives a time with $|\dot f|\ge10^{-900}$.
For the next $10^{-904}$ units of time the modulus is at least
$10^{-900}/2$ and the triangular weight exceeds $1/2$. Thus
$\bar b_0>10^{-2800}$, completing the proof of~\eqref{num:average}.

On each arc $[0,l]$, $l=\pi/2$, take a symmetric cutoff vanishing
within $1/4$ of either endpoint and equal to one at distance at least
$3/8$ from both. Divide by its mean to obtain $\zeta$. Then
$0\le\zeta\le2$ and
$\int_0^l(s-l/2)^2\zeta(s)\,ds>1/100$ by integration on the middle
interval. For $v$ and $k_{11}^{(0)}$ take even cutoffs equal to one
for $|s|\le1/16$ and zero for $|s|\ge1/8$, in signed endpoint time.
Use the same radii about $t=\pi/3$ for the two tensors of
Section~\ref{sub:4.1}.

Here are numerical bounds for the errors in~\eqref{eq:49}.
The endpoint lifts satisfy $|\dot\varphi|,|\dot\psi|<10^5$.
Indeed polarization averages products of unit components, the
two divisors have reciprocals $221,7429/5$, and the sum of the
absolute coefficients in~\eqref{eq:36} is less than $80$.
Also $|\dot m_1|<10^4$, by differentiating its integral and using
$|\ddot f|\le 2^2+6^2+8^2$. The operator $2\mathcal I$ has
supremum norm at most $\pi$ on functions of mean zero. Thus at
each endpoint
\[
  |Z\dot v|\le10^7\kappa,\qquad |YZ\dot v|\le10^7,\qquad
  |A_c|\le10^{14}\kappa^2,\qquad |YA_c|\le2\cdot10^{14}\kappa .
\]
The boundary term in Section~\ref{sub:8.3} and
$\kappa|\dot g_1\dot m_1|$ together cost at most $10^{20}\kappa$
in either the mean or the centered first moment. Hence on
$\mathcal Z$ the coefficients there satisfy $A_*>h_*$ and
$|B_*|\le10^{22}\kappa<h_*$. With the choices in~\eqref{num:choices}
this proves
\begin{equation}\label{num:Pc}
                         P_c\ge 10^{-3100}\quad\text{on }\mathcal Z .
\end{equation}

\subsection{Bounds for the tensors and the leading coefficient}\label{sub:num-tensors}

We give details of the differentiability estimates used below. They
allow very large margins in the exponents. Set
\[
                     J=10^{50000},\qquad \mathsf B=J^{200}.
\]
On each sphere use the centered coordinates
\[
             p(\mathbf u)=\frac{p_0+\mathbf u}{(1+|\mathbf u|^2)^{1/2}},
     \qquad \mathbf u\perp_{\mathbb C}p_0,
\]
and similarly $q(\mathbf v)$, in unitary frames. On $M$ use these eight real
coordinates and $\theta_0$ in the tensor $e^{i\theta_0}p(\mathbf u)q(\mathbf v)^2$.
On $P$ use the same coordinates and the two separate phases.
Take $|\mathbf u|,|\mathbf v|<1/10$ and use local real lifts of phases.
For components of maps and tensors, bounds through order $j$ include
the value and all partial derivatives of orders at most $j$.
For functions on marks we use the ambient real coordinates of $p,x$
and the two angles in~\eqref{eq:24}, using the formulas themselves as
local extensions. Bounds on derivatives in these coordinates also
bound derivatives along curves by the chain rule.

We choose the tensors so that
\begin{equation}\label{num:bounds}
 \begin{aligned}
  &|P_c|,\ |dP_c|<J &&\text{on the signed marks},\\
  &\|H_o\|_{C^5},\ \|K_o\|_{C^5},\
    \|H_D\|_{C^5},\ \|K_D\|_{C^5},\
    \|H_c\|_{C^5},\ \|K_c\|_{C^5}<J
                         &&\text{in the centered charts}.
 \end{aligned}
\end{equation}
Here the estimates for the tensors in Section~\ref{sec:4} hold for
$0\le\tau\le1/100$ and the remaining tensors are independent of $\tau$.
The norm of the differential on the marks uses the product Euclidean
metric of the representatives.

\smallskip
\noindent\textbf{Cutoffs and elementary estimates.}
For each transition across an interval of length $w\ge1/100$ we
can arrange bounds $10^{60}$ through order twelve. To do so, convolve
a step function with thirteen probability densities uniform on
$[-w/32,w/32]$ and a smooth even probability density supported on
$[-w/32,w/32]$, centering the step at the midpoint. For instance use
a normalized rescaling of $\exp(-1/(1-u^2))$ on $|u|<1$, extended by
zero. A derivative can be assigned to each of twelve different uniform
densities, at cost $32/w$ in total variation per derivative.
Products on disjoint transition intervals require only one such
derivative estimate at each point. Use the transition variable
$|\sigma_i|^2$ for the modulus cutoffs of Section~\ref{sub:7.3}.
For patching the tensors below use the radii $1/32,1/16$ in $|s|$.

We record two rules for checking the bounds. For order at most twelve
a product of at most $50$ scalar factors with bounds $D_i\ge1$ has
bound $50^{12}\prod D_i$, by Leibniz's rule. If $F$ has bound $D$
and its inner map has at most $100$ real components with positive-order
derivatives bounded by $L\ge1$, their composition has bound
$10^{40}D L^j$ through order $j\le12$. Indeed partition the
differentiating indices, with at most $12^{12}$ partitions and at most
$100^{12}$ component choices. For scalar analytic operations we will
also use Cauchy's inequality. A bound $A$ on a complex polydisk of
radius $r\le1$ gives $j! A r^{-j}$ for each derivative of order $j$
at its center. In complexifying a real formula, conjugated coordinates
are extended by replacing $u-iv$ by the same linear expression in
the complexified real variables $u,v$.

\smallskip
\noindent\textbf{Estimates on the marks.}
Here is a list of upper bounds. The powers in the last column are
exponents of $10$. In particular no derivative of order greater
than twelve is required.
\[
 \begin{array}{lrr}\toprule
   \text{quantities}&\text{order}&\text{exponent}\\ \midrule
  f,g_1,\varphi,\psi\ \text{on endpoint marks where applicable}&12&100\\
  m_0,\ m_1 &10&8000\\
  v,\ k_{11}^{(0)} &10&1000\\
  m,\ h &8&10000\\
  B_c,\ \mathcal P B_c,\ P_c &6&22000\\
  k &5&24000\\ \bottomrule
 \end{array}
\]
We justify the entries to make the large constants reproducible.
The functions in the first row are sums or averages of products of
at most $24$ unit components, rotated by real angles, times a phase
of frequency at most eight. Before expanding the rotated components, the sum of the coefficient
moduli, including the two polarization factors, is below $10^5$.
For the $p,x$ derivatives each hit has at most $24$ choices and
differentiation of phases costs at most eight. The bounds apply also
before averaging. For the polynomial $E_0$ and the $|\sigma_i|^2$
one can use $10^{20}$ through order twelve, since the degree is
four and the sum of absolute coefficients is below $10^5$.
The cutoff composition bound is thus $10^{340}$ per factor.
The normalized phases $\sigma_i/|\sigma_i|$ and their conjugates
have bound $10^{250}$ through order ten where $|\sigma_i|\ge1/4$.
For example on a polydisk of radius $10^{-10}$ the change in
$\sigma_i\overline{\sigma_i}$ is less than $1/32$, so the square
root has a single branch there with inverse of modulus below ten.
There are at most twelve such normalized factors and three cutoffs in
each summand of $m_0$.

For $m_1$ one may bound derivatives of the flow for $|t|\le1$ on
the actual trajectories. In the Euclidean norm on the pair $(p,x)$
the polynomial field $W$ has first differential of norm at most
$20$ there and second and third differentials of norm at most $100$.
Indeed $A=xp^*-px^*$ is bilinear in the two vectors, the Frobenius
operator norm of $D/3$ is one or less, and each trajectory is a
unitary motion. More explicitly, on the orthonormal pairs the
Frobenius norms of $A,dA,d^2A$ are at most $2,4,4$, respectively,
on unit inputs. Multiplication by the pair has norm at most $\sqrt2$.
For derivatives of order $j$ of the flow, a bound
$10^{60(2j-1)}$ suffices for $1\le j\le10$.
The first variational equation gives the upper bound $e^{20}$. For $j>1$ the
inhomogeneous terms in the variational equation use partitions into
two or three blocks, at most $3^j$ choices up to a factor two.
The product of the induction bounds over the blocks
is at most $10^{60(2j-2)}$.
Integration costs at most $e^{20}$ times the supremum of the
inhomogeneous term. This proves the claimed bound by induction.
For the composition with $b_0$ a partition into $k$ blocks costs
$10^{60(2j-k)}$ for the flow factors. The extra angles are unchanged.
Differentiating the integral for $m_1$ now gives the second row.

For $v$ and $k_{11}^{(0)}$ the endpoint arguments are obtained by
rotating $(p,x)$ by $s/2$ and then by the averaging angles. The
positive-order derivatives of these substitutions are at most ten.
The inverses of $Z$ cost at most $\pi$ each in integral norm.
Products with the signed time and the cutoffs, and differentiation
of the endpoint scalar once in $\phi$, give the third row.
Since $\beta/\kappa=10^{1000}$, the fourth row follows from
\eqref{eq:44}, using the linear fields $Z,Y$ and the bound on $\zeta$.
In $B_c$, two derivatives along the cubic field $W$ have coefficients
and derivatives bounded by $10^{50}$ through order six, by the
product rule. The other terms use products of two entries
differentiated in $\phi$. To pass to $P_c$, the averaging in $Z$
and the integration on a $Y$-arc just rotate the input pair by
angles affine in the original and integration variables. The
two moment integrals have length less than two and the reciprocal
of the second-moment denominator is below $100$. These estimates
give the fifth row with room to spare. For $k$ the same argument
applies to $r$ in Section~\ref{sub:8.3} and its integrals. In
$k_{11}^{(1)}$ one can put $v=su$ and integrate on $[0,1]$ to
differentiate at fixed limits. This proves the table. The bounds
also apply across arc boundaries because the entries have the
explicit smooth endpoint expressions there.

\smallskip
\noindent\textbf{Passage to the manifold.}
We describe bounds for the coordinate maps used in the extension.
On the regular part at distance at least $1/32$ in $t$ from both
endpoints, take $p=p(\mathbf u)$ and replace $q(\mathbf v)$ by
$q=q(\mathbf v)\overline{p^*q(\mathbf v)}/|p^*q(\mathbf v)|$. Adjust the tensor phase
accordingly. Then $x=(q-\cos t\,p)/\sin t$ and
$t=\arccos |p^*q(\mathbf v)|$. The tensor phase can be used as a unit complex
number or lifted locally. The map to these signed data has derivatives
through order six bounded by $10^{600}$. The same bound applies to
the regular frame of Section~\ref{sub:4.1}. Multiply both representatives
by the local cube root of the adjusted phase, normalize their sum
and difference, and complete the frame by the conjugate cross product.
For the dual coframe one takes the entries of the frame inverse
times its differential and $dt/\sqrt3$. All these estimates follow
also on a complex polydisk of radius $10^{-60}$ about a real chart
point by Cauchy's inequality. Indeed the unit representatives change
by less than $10^{-55}$, $\sin t,\cos t>1/40$ at the center,
and the lengths of their sum and difference after alignment exceed
$1/40$. The square roots of the squared lengths and the local phase
roots can be continued from the center. For the inverse cosine use
its derivative $-(1-z^2)^{-1/2}$. The moduli of the resulting
components before differentiation are below $10^{10}$.
For the projection in Section~\ref{sub:8.1} the base inverse
$(C_I^B)^{-1}$ can be evaluated by subtracting
$\rho_B(I+\mu_B\rho_B)^{-1}\mu_B$ from the identity. The middle
inverse has norm at most one at real points and at most two on
the same polydisk, since $\rho_B,\mu_B$ are given by the projective
projections and the first two moments of Section~\ref{sub:3.1}.
Thus the bounds of the table apply in regular charts by composition.

For precision about the endpoint extension, we give nonsingular
formulas on the whole region $|s|\le1/16$. Near coincidence align the
representatives as above, put $a_0=|p^*q(\mathbf v)|$ and take
\[
        p_*=q_*=\frac{p+q}{\sqrt{2+2a_0}},\qquad
        s\omega=(q-p)\frac{\arcsin u}{u},\qquad
        u^2=(1-a_0)/2 .
\]
The ratio is interpreted by its power series in $u^2$. The
endpoint tensor has the adjusted phase. Near orthogonality keep
the unaligned representatives and put
\[
 \begin{aligned}
   R&=(p(\mathbf u),q(\mathbf v)), & (p_*,q_0)&=R(R^*R)^{-1/2},\\
   s\omega&=-\overline{p(\mathbf u)^*q(\mathbf v)}\,\frac{\arcsin u}{u},
        & u^2&=|p(\mathbf u)^*q(\mathbf v)|^2 .
 \end{aligned}
\]
In fact the two moving representatives in these phases are
$\cos(s/2)p_*-\sin(s/2)\omega q_0$ and
$\cos(s/2)q_0-\sin(s/2)\bar\omega p_*$. Their Gram matrix has
positive square root with diagonal $\cos(s/2)$ and lower left
entry $-\sin(s/2)\omega$. Their tensor phase in these representatives
is the endpoint phase. These identities verify the two inverse
coordinate formulas including the sign at orthogonality.

Parallel transport of a projective input back to the endpoint is
given in horizontal representatives by the inverse of the unitary
rotation along the great circle. Indeed the unit geodesic velocity
and its multiple by $i$ are parallel in the projective metric, as
are the constant horizontal vectors perpendicular to their complex
two-plane. The rotations are exponentials of $\pm sA/2$, using
the endpoint moment. Here $sA$ is real linear in $s\omega$ in the indicated
phases. The left inverses in Section~\ref{sub:8.1} are the real adjoints
since the $J_i$ are isometric injections. Equivalently a constant
coefficient on a split block can be multiplied by the inner product
of the two recovered inputs. For the $sZ\varphi$ term multiply that
inner product by the linear functional $Z\varphi$ evaluated at
$s\omega$, and for $s^2(\dot\varphi^2-h_*)$ multiply it by
$|s\omega|^2(\dot\varphi^2-h_*)$. These formulas realize the required
entries and avoid any division by $|s|$.

These maps again admit the $10^{600}$ bound through order six.
On the same complex polydisk as before, the arguments $u^2$ have
modulus below $1/4$, $\|R^*R-I\|<1/4$ in the orthogonality chart,
and the power series for the indicated ratios and inverse square
root are bounded by two. The exponential has argument of norm below
one. The endpoint fields in $Z\varphi$ are computed by differentiating
the physical polynomial of Lemma~\ref{lem:lifts} along the horizontal
pair $(J_1\omega,J_2\omega)/2$. This uses only first derivatives of
that polynomial. Thus no local choice of $\omega$ at $s=0$ is needed.

For example, composing an entry from the last row of the table
with the regular coordinate map costs at most a factor
$10^{40+5\cdot600}$. Each of its two projection factors uses the
split directions and the projected base inverse, bounded through
order five by $10^{1500}$ per factor by the formulas above.
The patching cutoff, composed with the distance variable on the transition
region, costs less than $10^{3200}$. These bounds, the constant
changes of basis, and the product rule give~\eqref{num:bounds}.
The endpoint formulas use only the first row of the table and
the indicated rotations and projections. The same estimates
apply to~\eqref{eq:15}, \eqref{eq:16} and~\eqref{eq:29} by their
explicit expressions. The constructions in representatives are
equivariant for $H$ and agree under changes of the representative
phases. One may also average over $H$ as in Section~\ref{sub:8.1},
using charts carried along by the unitary action, without increasing
the bounds.

\smallskip
\noindent\textbf{From the zero-diagonal set to every mark.}
Let $\eta_0=|\operatorname{diag}A|$. If $\eta_0\le \mathsf B^{-1}$,
the mark can be joined to $\mathcal Z$ by a curve of length at most
$20\sqrt{\eta_0}$ in the representatives. To see this, rotate each
row of $(p,x)$ by a unit scalar so its real and imaginary parts are
orthogonal in $\mathbb R^2$ and the real part is the longer. Such a
rotation diagonalizes their real Gram matrix. If the lengths are
$a_i,b_i$ then $2a_i b_i=|A_{ii}|$, so $b_i^2\le |A_{ii}|/2$.
Writing the adjusted matrix as $P_0+iQ_0$, we have
$\|Q_0\|_{\mathrm F}^2\le 2\eta_0$ in Frobenius norm. The path
\[
  \big(P_0+ivQ_0\big)\big(I-(1-v^2)Q_0^tQ_0\big)^{-1/2},
                          \qquad 0\le v\le1,
\]
has orthonormal columns since $P_0^tQ_0=Q_0^tP_0$. The inverse
square root has norm at most two and derivative at most $8\eta_0$,
by diagonalizing $Q_0^tQ_0$. This gives the length bound. Undo the
row phases along the whole path and leave $t,\phi$ fixed. The real
end has zero diagonal even after the phases are restored.
By~\eqref{num:bounds} and~\eqref{num:Pc}, for
$\eta_0\le\mathsf B^{-1}$ we have
$P_c\ge h_*-20J\mathsf B^{-1/2}\ge h_*/2$.
For $\eta_0>\mathsf B^{-1}$ use
$\mathcal R\ge853/19200$ and $|P_c|<J$. The lower bounds for the two
cases have minimum
\[
 \min\left\{\tfrac12\mathsf B^{-12}h_*,
    \tfrac{853}{19200}\mathsf B^{-2}-\mathsf B^{-12}J\right\}
       >\mathsf B^{-13},
\]
since $\gamma^2=\mathsf B^{-12}$ and $\mathsf B=J^{200}$.
Thus at every mark
\begin{equation}\label{num:leading}
     (a^2+b_1^2)\mathcal R(\tan(t/2))+\gamma^2P_c
                                  \ \ge\ \mathsf B^{-13}.
\end{equation}
As in~\eqref{eq:30} use $0\le t\le\pi/2$ in this formula.

\subsection{Uniform Taylor bounds in source coordinates}\label{sub:num-taylor}

We use the fixed source norm
\[
               |(x,y,z)|_\#^2=|x|^2+|y|^2+5z^2 .
\]
It is the sum of the two squared round norms in~\eqref{eq:6}.
The parameter $z$ is momentum, so the vertical speed is $z/\tau$.

At any split commuting mark $(p,q,x,y)$ take $u\perp_{\mathbb R}x$
in $p^\perp$, $v\perp_{\mathbb R}y$ in $q^\perp$, and a skew-Hermitian
matrix $L$. Move the second pair to $(e^Lq,e^Ly)$, keeping the
tensor phase in these representatives fixed. Take the two sources
\begin{equation}\label{num:sources}
       (x,e^L v,z_1),\qquad (u,e^L y,z_2),\qquad
       \zeta=(u,v,z_1,z_2,L).
\end{equation}
Here $\zeta$ denotes the tuple of source variables. Use the Euclidean
product norm with the Frobenius norm on $L$. Allowing also the diagonal
of $L$ in the eigenbasis of $A$ adds tangent directions to the
coordinates in Section~\ref{sub:3.3}. We use the lower estimates
only for
\begin{equation}\label{num:cone}
       |\zeta|\le \mathsf T^{-9},\qquad
       \|L_{\rm off}\|_{\mathrm F}\ge\|L\|_{\mathrm F}/2 .
\end{equation}
In the family $\mathcal C$ use the combinations $(U+V)/6,(-U+V)/2$
of the two sources in~\eqref{num:sources}. In $\mathcal D$ keep
the sources as written. In both cases apply $C_E$ to obtain the
actual basis. Denote by $N$ its numerator in~\eqref{eq:51}, regarding
$b,\epsilon,s$ for now as independent parameters. At $b=\epsilon=s=0$
write $Q$ for the matrix of the transverse quadratic term for this
basis and the doubled metric.

\begin{lemma}\label{lem:num-Q}
For the directions in~\eqref{num:cone} we have
$\zeta^t Q\zeta\ge10^{-9}|\zeta|^2$.
The same bound holds on the full fourteen-dimensional transverse
space with $L$ off diagonal.
\end{lemma}
\begin{proof}
Use first the original columns and undoubled metric.
With $m'=(u,v,z_1,z_2)$ the differential of the bracket in
\eqref{eq:12} differs from $[A,[L,B']]$ by at most $100|m'|$
in Lie algebra norm. Indeed the vertical matrix in the moment has
norm at most six per unit momentum, each horizontal moment is an
isometry on one factor, and bracketing with either unit moment
costs at most two. The eigenvalue gaps give
$\|L_{\rm off}\|_{\mathrm F}\le\sqrt2\,|[A,[L,B']]|$.
Hence if $q_0$ denotes the quadratic form before the basis change,
\[
  |m'|\le\sqrt{q_0},\qquad
  \|L\|_{\mathrm F}\le 2\sqrt2\,(2+100)\sqrt{q_0}.
\]
Doubling and the possible change of basis multiply $q_0$ by $2$
or by $2(1/6)^2=1/18$. Hence the lower bound for either basis is
$|\zeta|^2/(18(1+8\cdot102^2))>10^{-9}|\zeta|^2$ for $\zeta\ne0$.
\end{proof}

We next specify the sizes of the Taylor coefficients used below.
On $|\zeta|\le 10^{-3}$, $|b|,|\epsilon|,|s|\le \mathsf T^{-1}$
and with $\tau$ as in~\eqref{num:choices}, all the metrics in
\eqref{eq:51} are positive definite. The absolute values of $N$
and of its derivatives through order three in $(\zeta,b,\epsilon,s)$
are at most $\mathsf T/10^{20}$. The same bounds hold for the
numerator on any fixed pair of sources of $\#$-norm at most two,
without $\zeta$-derivatives. We give details, including bounds for
a complex fiber parameter that will be used to estimate the remainder
in Lemma~\ref{lem:small}.

Write $L_\tau$ for the coordinate matrix of $g_\tau$ and $R$ for
the matrix of $\rho$ in an orthonormal Lie algebra basis. Then
\begin{equation}\label{num:inverse}
 \begin{aligned}
 L_\tau&=L_0+\tau\theta\theta^t,\qquad \mu=R^tL_\tau,\\
 C_E^{-1}&=I-R(E^{-1}+R^tL_\tau R)^{-1}R^tL_\tau,\\
 g_{\tau,E}&=L_\tau C_E^{-1},\qquad
 g_{\tau,E}^{-1}=L_\tau^{-1}+RER^t .
 \end{aligned}
\end{equation}
We use the same symbol for a metric and its coordinate matrix here,
and write the coefficients of $\theta$ as a column. The base matrix
of $L_0$ has eigenvalues in $[1/2,2]$, by the affine Fubini--Study
formula
\[
          \frac{|d\mathbf u|^2}{1+|\mathbf u|^2}
                      -\frac{|\mathbf u^*d\mathbf u|^2}{(1+|\mathbf u|^2)^2}
\]
and its counterpart on the other factor. The phase coefficient of
$\theta$ is one, with base part given by
\[
 \frac{\operatorname{Im}(\mathbf u^*d\mathbf u)}{1+|\mathbf u|^2}
 +2\frac{\operatorname{Im}(\mathbf v^*d\mathbf v)}{1+|\mathbf v|^2}.
\]
In particular $\|\theta\|\le 4$.
An infinitesimal matrix $A'$ acts on an affine coordinate by
\[
 (I-p_0p_0^*)A'(p_0+\mathbf u)-\mathbf u\,p_0^*A'(p_0+\mathbf u).
\]
Its phase velocity for the first representative is
$\operatorname{Im}p_0^*A'(p_0+\mathbf u)$, with the analogous second
velocity counted twice for the tensor. Thus $\|R\|\le100$.

For $|\tau|\le10^{-12}$, including complex $\tau$, and real
$|\epsilon|\le 10^{-3}$ the middle inverse in~\eqref{num:inverse}
has norm at most two. At $\tau=0$ its matrix has least eigenvalue
above $0.99$ and the added term has norm at most
$10^{-12}\cdot 100^2\cdot 4^2$. The matrices $C_E,C_E^{-1}$ and
$g_{\tau,E}$ and their derivatives through order five in the chart
and $\epsilon$ have norm at most $J$. Indeed the displayed formulas
for $R,\theta,L_0$ have derivatives below $10^{50}$ through order
five by the product rule, and the identity
$\partial D^{-1}=-D^{-1}(\partial D)D^{-1}$ uses at most six inverse
factors and five differentiated factors for a fifth derivative.
For $0<|\tau|\le10^{-12}$ we have
$\|g_{\tau,E}^{-1}\|\le10^6/|\tau|$, by the triangular change from
phase velocity to the value of $\theta$. These assertions use
ordinary transpose throughout the continuation in $\tau$.

With $U_*=J/|\tau|$ we use the bounds in the table below.
\[
\begin{array}{lr}\toprule
 \text{components and partial derivatives}&\text{bound}\\ \midrule
 \text{metric in \eqref{eq:51}, through order five}&J^8\\
 \text{inverse of this metric, order zero}&U_*\\
 \text{actual columns as functions of the source variables, through order three}
               &U_*^3\\
 \text{numerator and derivatives through order three}&U_*^{80}\\
 \bottomrule
\end{array}
\]
For the complex circle $|\tau|=10^{-12}$ the last row will only
be used at $b=\epsilon=s=0$ for additive variations by
$H_o,H_c,H_o+H_c,H_o-H_c$. For these variations the same bounds
apply. For real $\tau$ the first row follows from~\eqref{num:bounds}
and transport by $C_I C_E^{-1}$ in each argument, a product of five
matrix or tensor factors. Differentiating also with respect to the
amplitudes does not introduce large coefficients since
$\gamma,\sqrt{8\tau}\le1$. The sum of the perturbations in matrix
norm is at most $10J^8/\mathsf T$, much smaller than
$|\tau|/10^6$. The inverse bound and positive definiteness follow
by comparison with $2g_{\tau,E}$.

For the third row, converting the horizontal representatives of
a source to affine velocities differentiates the quotient
$p\mapsto (I-p_0p_0^*)p/(p_0^*p)$, and the phase velocity is recovered
from $\theta=z/\tau$. The only negative power needed in the columns
is $1/\tau$. Along~\eqref{num:sources} the point coordinates and
changes of phase have derivatives through order three bounded by
$10^{50}$, by the exponential series for $e^L$, the same affine
quotient and the argument of $q_0^*e^Lq_0$, whose modulus before
taking the argument exceeds $1/2$ in a centered chart. This also
bounds the derivatives needed to compose the metric coefficients
with the moving point.

Finally the coordinate covariant curvature tensor is a sum of
second derivatives of the metric and products of two first derivatives
with one inverse matrix. After at most three further derivatives,
a term in the latter expression has at most five differentiated
metric factors, four inverse factors and, in the numerator, four
column factors. These cost at most $U_*^{40+4+12}$ before the
chain rule for the point. The latter uses at most three derivatives
of the point as factors. Even allowing $10^{100}$ for all sums
and integer coefficients gives the last row. For example, before
differentiation there are at most $10^9$ scalar terms for the
numerator, by summing the four column indices and the two inverse
indices in the Christoffel products. Each further derivative can
be expanded with fewer than $10^5$ terms per term, including the
inverse differentiation and the moving point. The bound also
holds for multilinear derivatives of order at most three in the
Euclidean parameter norms by summing over the coordinate indices.
Since
\[
 (J/\tau)^{80}<\mathsf T/10^{20}
       \quad\text{at }\tau=\mathsf B^{-100},\qquad
 (10^{12}J)^{80}<\mathsf B/10^{20},
\]
this proves the required Taylor bounds.

\subsection{Quantitative control of the two minima}\label{sub:num-minima}

\noindent\textbf{The small-fiber remainder.}
At a common mark with $b=\epsilon=0$ first use the off-diagonal
complement and vary $2g_{\tau,I}$ by $wH_1$ for
$H_1=H_o,H_c,H_o+H_c,H_o-H_c$. Denote by $d_\tau$ the coefficient
of the mixed term $2w d_\tau^t\zeta$, and by $c_\tau$ the coefficient
of $w^2$ at $\zeta=0$, before minimization. If $h'$ is the angular
array of $H_1$, the proof of Lemma~\ref{lem:small} gives, separately,
\[
            d_\tau=O(1),\qquad
            c_\tau-\frac{\mathcal F(h')}{8\tau}=O(1)
                          \quad(\tau\downarrow0).
\]
The first estimate is the one-vertical-argument Codazzi estimate,
and the second is the Gauss equation before the loss from tilts.
We use only boundedness for each fixed mark in these two statements.

Both expressions are meromorphic in $\tau$ on $|\tau|\le10^{-12}$
with possible poles only at zero. Indeed one differentiates the
coordinate curvature expression at $w=0$ using~\eqref{num:inverse}.
The metric jets and the source columns are rational in $\tau$, and
the tensor jets are independent of $\tau$. The only divisions are
by powers of $\tau$ and by determinants already shown to be nonzero
in~\eqref{num:inverse}. Smoothness in the point variables suffices.
No complex continuation in the point variables is used for this
argument. Boundedness on the positive real ray excludes every pole.
On $|\tau|=10^{-12}$ the last Taylor bound of
Section~\ref{sub:num-taylor} and the table of
Section~\ref{sub:num-tensors} bound both expressions by $\mathsf B$
in norm, including the subtracted term. The maximum modulus principle,
applied also to scalar pairings of the vector with unit vectors,
gives these same bounds at the real value in~\eqref{num:choices}.
Since $\|Q^{-1}\|\le10^9$ on the off-diagonal complement,
\begin{equation}\label{num:small}
       \left|A_\tau(H_1)-\frac{\mathcal F(h')}{8\tau}\right|
                     \le \mathsf B+10^9\mathsf B^2<\mathsf B^3 .
\end{equation}
This argument avoids having to continue the inverse transverse Hessian
to complex $\tau$.

\smallskip
\noindent\textbf{The quadratic form at a common mark.}
Let $d,c_2$ denote the mixed and pure coefficients in
Section~\ref{sub:9.2} at $b=\epsilon=0$ for the full additive
variation in~\eqref{eq:51}. Define
\[
                   c^\sharp=c_2-\gamma^2 W^2 h_{22}.
\]
The subtraction incorporates exactly the linear term at the
\emph{actual} parameter $\epsilon$ by~\eqref{eq:52}.
Put $\lambda=\gamma\sqrt{8\tau}$. The angular block of $H_o$ is
zero. By polarization of~\eqref{num:small} for $H_o\pm H_c$ the
mixed contribution in $A_\tau(H_o+\lambda H_c)$ has modulus at
most $\lambda\mathsf B^3$. The error in the pure $H_c$ contribution
is at most $\lambda^2\mathsf B^3$. The two second-order tensors
contribute exactly their linear variations on the flat.
Lemma~\ref{lem:diagonal} and~\eqref{eq:48} therefore give
\begin{equation}\label{num:common}
 \begin{aligned}
  c^\sharp-d^tQ^{-1}d
      &\ge (a^2+b_1^2)\mathcal R(\tan(t/2))+\gamma^2P_c
                                  -(\lambda+\lambda^2)\mathsf B^3\\
      &\ge \tfrac12\mathsf B^{-13}.
 \end{aligned}
\end{equation}
Here $\lambda=\sqrt8\,\mathsf B^{-56}$ and the last line uses
\eqref{num:leading}.

\smallskip
\noindent\textbf{The two families.}
At a distinct mark take the expansion in $(\zeta,b)$ with
$s=\epsilon=0$, and write $d,c^\sharp$ for its mixed and pure
coefficients, including $K_D$. The Schur complement is at least
$6$ by Section~\ref{sub:positive-fiber}, since the metric is doubled
and the central columns are unchanged. Section~\ref{sub:3.3} allows
us to use~\eqref{num:sources} for both families. In particular, at
either family the quadratic polynomial
\[
        q(\zeta,w)=\zeta^t Q\zeta+2w d^t\zeta+w^2 c^\sharp
\]
is at least $\tfrac12\mathsf B^{-13}w^2$ for all $\zeta$.
Here $w=s$ in $\mathcal C$ and $w=b$ in $\mathcal D$.
This includes diagonal $L$. Its first-order effect at the center
is tangent to the zero family since it commutes with the two
moments. The background Hessian and the differential of the first
variation kill this tangent by Section~\ref{sub:3.3}. Thus removing
the diagonal part of $L$ does not change $q$.

In the cone~\eqref{num:cone} we have the stronger joint estimate
\begin{equation}\label{num:joint}
                q(\zeta,w)\ge \mathsf T^{-5}(|\zeta|^2+w^2).
\end{equation}
Indeed if $|\zeta|\le\mathsf T^2|w|$ this follows from
$\mathsf B^{-13}/2>2\mathsf T^{-1}$. Otherwise use
Lemma~\ref{lem:num-Q}, $\|d\|\le\mathsf T$ and $c^\sharp\ge0$.
The mixed term then costs at most $2\mathsf T^{-1}|\zeta|^2$.

At a common mark expand at $(\zeta,s)=(0,0)$ with the actual
$(b,\epsilon)$. The constant and the linear term in $\zeta$ vanish
by Proposition~\ref{prop:preserve}, whose preservation argument is
exact whenever the metrics are positive definite. The linear term
in $s$ has already been included in $c^\sharp s^2$. The change in
the quadratic part and the Taylor remainder are bounded together by
\[
      \mathsf T\big((b+\epsilon)(|\zeta|+s)^2+(|\zeta|+s)^3\big).
\]
This follows by the mean value theorem on the second derivatives
and Taylor's theorem with the bounds of Section~\ref{sub:num-taylor}.
Since $|\zeta|\le\mathsf T^{-9}$, $b=\mathsf T^{-30}$ and
\[
           s=\sqrt2\,\mathsf T^{-180}\mathsf B^{-44},
              \qquad \mathsf T^{-181}<s<\mathsf T^{-180},
\]
the error is at most $\mathsf T^{-5}(|\zeta|^2+s^2)/2$.
At a distinct mark first keep $\epsilon=s=0$. The cubic error is
at most $\mathsf T(|\zeta|+b)^3$ and hence below
$\mathsf T^{-5}(|\zeta|^2+b^2)/2$. Restoring $\epsilon,s$ changes
the numerator by at most $\mathsf T(\epsilon+s)<\mathsf T^{-88}$.
We conclude that the actual numerator satisfies
\begin{equation}\label{num:local}
       N\ \ge\
        \begin{cases}
        \mathsf T^{-5}s^2/2>\mathsf T^{-368}
                     &\text{in the common family coordinates},\\
        \mathsf T^{-5}b^2/4>\mathsf T^{-66}
                     &\text{in the distinct family coordinates}.
        \end{cases}
\end{equation}

\subsection{Covering all planes and bounding the curvature}\label{sub:num-all}

We show directly that the preceding estimates suffice, without an
unspecified radius for a tubular neighborhood of the zero flags.
Take any two-plane in the source space with a $\#$-orthonormal
basis. Denote by $N_0$ the numerator of its $C_I$-image for
$2g_{\tau,I}$. If $N_0\ge\mathsf T^{-24}$, the numerator of the
$C_E$-image for~\eqref{eq:51} is at least
\[
       \mathsf T^{-24}-\mathsf T(b+\epsilon+s)>
                                    \tfrac12\mathsf T^{-24}.
\]
Suppose then that $N_0<\mathsf T^{-24}$ and put $e=\mathsf T^{-12}$.

\smallskip
\noindent\textbf{Reduction to split sources.}
The Gram matrices of the two round projections~\eqref{eq:6} sum to
the identity of order two. Their determinants are both less than
$e^2$, by O'Neill's formula. If the first has eigenvalues
$\lambda_1\ge\lambda_2$, then
$\lambda_1\lambda_2<e^2$ and
$(1-\lambda_1)(1-\lambda_2)<e^2$. Hence
$\lambda_2<2e^2$ and $1-\lambda_1<2e^2$.
In an orthonormal eigenbasis the first column thus has second round
component of norm less than $2e$ and the second has first component
of norm less than $2e$. In particular the momentum functional $z$
on the source plane has norm at most $3e$.

The sum of the two projective Gram matrices on this plane is
$I-5z^tz$, writing $z$ as a row. Its eigenvalues lie between
$1-45e^2$ and one. Orthonormalize for this sum, then diagonalize
the first projective Gram matrix. Both projective determinants
are now less than $4e^2$, since orthogonal projection does not
increase a two-dimensional area and the basis change has determinant
of modulus less than two. Repeating the two-eigenvalue argument
gives a basis in which each main projective component has norm
at least $\sqrt{1-8e^2}$ and each other component has norm at most
$3e$. Divide each column by the length of its main component. The
total basis change has determinant of modulus less than four.
The columns are now $(x,v',z_1),(u,y',z_2)$, where the two main
directions $x,y'$ are unit, the minor directions are real orthogonal
to the corresponding main directions, and
\[
                 |u|,|v'|,|z_1|,|z_2|\le10e .
\]

\smallskip
\noindent\textbf{Reduction to commuting moments.}
Put $A=\mu_p x$, $B'=\mu_q y'$. The group contribution in
O'Neill's formula bounds the bracket of the two full moments by
$10e$ after this basis change, since the numerator changes by
the square of the determinant. Each full moment differs from its
main moment by at most $70e$. The bracket estimate
$|[F,G]|\le 3|F||G|$ in the Lie algebra norm gives
$|[A,B']|\le10^4 e$. In the eigenbasis of $A$ the off-diagonal
part of $-iB'$ therefore has Frobenius norm at most $10^5 e$.
The eigenvalues of $-iB'$ are $1,0,-1$. By the variational characterization
of ordered eigenvalues, the three diagonal entries differ from these
three numbers, in some order, by at most $10^5e$.

Choose a unit eigenvector for each eigenvalue, making its matching
component real and positive. In the two other rows the diagonal gaps
from this eigenvalue exceed $1/2$, so the norm of the other two
components is at most $2\cdot10^5 e$ by the eigenvector equation.
The unitary matrix $V$ of these vectors in matching order satisfies
$\|V-I\|_{\mathrm F}\le10^6 e$. Its principal logarithm $L$ is
skew-Hermitian and $\|L\|_{\mathrm F}\le2\cdot10^6 e$. Moreover
$\|\operatorname{diag}L\|_{\mathrm F}\le 2\|L\|_{\mathrm F}^2$.
Indeed the diagonal of $V$ is real and the diagonal of $L$ is purely
imaginary, so take imaginary parts in $V=I+L+O(L^2)$, bounding
the series tail by $2\|L\|_{\mathrm F}^2$.

Replace the second data $(q,y',v')$ by $(V^{-1}q,V^{-1}y',V^{-1}v')$.
The two main moments now commute. Use the same phase in these
representatives, and choose the signs of the two columns as in
Section~\ref{sub:3.2}. Restoring $V=e^L$ realizes the given plane
in~\eqref{num:sources}, with
$|\zeta|\le10^7 e<\mathsf T^{-9}$ and
$\|L_{\rm off}\|_{\mathrm F}\ge\|L\|_{\mathrm F}/2$.
A change of column signs merely changes the corresponding minor
directions and momenta by signs. In the common case use the fixed
basis change of determinant $1/6$ already included in~\eqref{num:local}.
This proves the required coverage.

\smallskip
\noindent\textbf{Area and sectional curvature.}
In every basis used for the final numerator the squared area is at
most $\mathsf T^{10}$. Indeed each column has coordinate norm at
most $\mathsf T$ by the bounds for the columns above, and the
metric matrix has norm at most $\mathsf T$. The determinant of
the Gram matrix is at most the product of its diagonal entries.
In every case the numerator exceeds $\mathsf T^{-368}$, by
\eqref{num:local} and the estimate for $N_0\ge\mathsf T^{-24}$.
Division by the area bound gives $\sec_g>\mathsf T^{-378}$.
Rounding down the lower bound, we obtain the first of the estimates
\begin{equation}\label{num:curv}
             m_g\ge\mathsf T^{-400},\qquad M_g\le\mathsf T^{10}.
\end{equation}
For the second, the metric and its first two derivatives and inverse
are bounded by $\mathsf T$ in the centered charts. The covariant
curvature tensor has components bounded by $\mathsf T^4$ by the
coordinate formula used above. A $g$-unit vector has coordinate
norm at most $\sqrt{\mathsf T}$, which gives the asserted upper bound.

\subsection{The change of quotient direction}\label{sub:num-quotient}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:numerical}]
We first give a bound that can be used with any choice of $g$ in
Theorem~\ref{invariant}. Use slope $v_0$ for the real parameter
called $s$ in Section~\ref{sub:2.1}, to distinguish it from the
metric amplitude. For the round connection there one has
\[
       \omega(\eta)=
        \frac{2\sum d_i|p_i|^2-\sum d_i|q_i|^2}{5},
             \qquad -19/5\le\omega(\eta)\le17/5 .
\]
Since $|\xi|_G=1$ and $G(\xi,\cdot)=\omega$, for $|v_0|\le1/4$
we have
\[
         |\xi+v_0\eta|_G\ge G(\xi,\xi+v_0\eta)\ge1/20 .
\]
Thus one can take $s_0=1/4$. Let $D_G\ge1$ bound the four quantities
\[
         |\eta|_G,\qquad \|\nabla^G\xi\|,\qquad
         \|\nabla^G\eta\|,\qquad \|\mathrm{Rm}_G\|
\]
on $P$, using operator norms with respect to $G$. We claim that
$L_g\le10^7D_G^3$ in Section~\ref{sub:2.1}.

Indeed write $U=U_{v_0}$, $l_0=|\xi+v_0\eta|_G$ and let a prime
denote a slope derivative. With $\Pi=I-U\otimes U^\flat$ we have
$U'=\Pi\eta/l_0$ and $\nabla^G U=\Pi\nabla^G(\xi+v_0\eta)/l_0$.
It follows that
\[
  |U'|\le20D_G,\qquad \|\nabla^G U\|\le40D_G,\qquad
  \|\nabla^G U'\|\le2500D_G^2 .
\]
For the last inequality differentiate $U'$ in a unit spatial
direction, using $\|\nabla^G\Pi\|\le2\|\nabla^G U\|$ and
$|dl_0|\le2D_G$. The frame isometry in Section~\ref{sub:2.1}
has derivative of norm at most $5|U'|\le100D_G$ because its
denominator is at least one. Now
$\|d\lambda_{v_0}\|\le80D_G$ and
$\|\partial_{v_0}d\lambda_{v_0}\|\le5000D_G^2$ in bilinear norm.
On a fixed orthonormal pair $v,w\perp\xi$ the slope derivative of
$d\lambda_{v_0}(T_{v_0}v,T_{v_0}w)$ is therefore bounded by
$(5000+2\cdot80\cdot100)D_G^2$. The derivative of the curvature term
has four frame contributions, each bounded by $100D_G^2$.
Differentiating~\eqref{eq:3} proves the claim, since
\[
      400D_G^2+\tfrac32\cdot80\cdot21000D_G^3<10^7D_G^3 .
\]
Thus a more flexible pair of sufficient bounds is
\begin{equation}\label{num:flexible}
 \delta=\frac{m_g}{4M_g},\qquad
       r_0=\max\left\{24,\frac{12\cdot10^7D_G^3}{m_g}\right\}.
\end{equation}

For the numerical choice~\eqref{num:choices} we can use
$D_G=\mathsf T^{10}$. To check this, use the two affine coordinates
and the two separate phases $\alpha,\alpha'$ on $P$. The map to
$M$ retains the affine coordinates and uses phase $\alpha+2\alpha'$.
The second phase covector for $G$ is
$\omega=(2\alpha_p-\alpha_q)/5$. The linear change from the two
phase velocities to the tensor phase velocity and $\omega$ has
matrix
\[
       \begin{pmatrix}1&2\\ 2/5&-1/5\end{pmatrix}
\]
on the phase block. The remaining terms of $\omega$ are bounded
affine-chart connection coefficients with bounded first and second
derivatives, by the formulas in Section~\ref{sub:num-taylor}.
This change and its inverse have norms below $100$.
Thus the components of $G$, their first two derivatives and the
inverse matrix have norm at most $\mathsf T$. The previous bounds
are $J^8$ for the metric jets and $J/\tau$ for the inverse, and even
a factor $10^{100}$ is absorbed here. The components of $\eta,\xi$
and their first derivatives are below $10^{10}$ by the affine
action formula, using the given weights. The Christoffel symbols
are bounded by $\mathsf T^3$ and the covariant curvature components
by $\mathsf T^4$. A $G$-unit input has coordinate norm at most
$\sqrt{\mathsf T}$, and a coordinate unit output has $G$-norm at
most $\sqrt{\mathsf T}$. This proves the bound for $D_G$.

By~\eqref{num:curv} the second entry of the maximum
in~\eqref{num:flexible} is at most
$12\cdot10^7\mathsf T^{430}<\mathsf T^{1000}$. Also
$m_g/(4M_g)\ge\mathsf T^{-410}/4>\mathsf T^{-1000}$.
In particular, if $r>\mathsf T^{1000}$ satisfies~\eqref{eq:1},
we can even use the explicit rescaling $g_r=2\mathsf T^{10}\bar g_r$.
The unscaled curvature lies in
$[\mathsf T^{-400}/2,2\mathsf T^{10}]$ by the slope estimate.
After rescaling it lies in $[\Delta,1]$, as required.
Bonnet--Myers gives $\operatorname{diam}(M_r,g_r)\le \pi/\sqrt{\Delta}$.

For the last assertion of the proposition, the positive powers of ten
modulo $210$ repeat with period six, starting with
$10,100,160,130,40,190$. Since $10^{14}\equiv4\pmod6$, we have
$r_0\equiv130\pmod{210}$. Thus $81$ is the least positive increment
giving residue one. Freeness holds on the entire progression by
Section~\ref{sub:2.1}. The threshold comes only from the curvature
estimates.
\end{proof}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Chongqing University of Technology}\par
\smallskip
\begin{tabular}{@{}ll@{}}
Kefeng Liu & \href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}\\[2pt]
Hao Xu & \href{mailto:haoxu@cqut.edu.cn}{\texttt{haoxu@cqut.edu.cn}}
\end{tabular}
\end{minipage}
\end{document}